\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{needspace}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\newcommand{\versiondate}{December 22, 2026}
\hypersetup{
  pdftitle={Unlikely intersections for Drinfeld modules: Andr\'e--Oort, uniform Bogomolov, and Zilber--Pink in special characteristic},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 3, \versiondate},
  pdfkeywords={Drinfeld modules, Andre-Oort, Bogomolov, Zilber-Pink, unlikely intersections}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introthm}{Theorem}
\newtheorem{citedthm}[theorem]{Theorem}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{remark*}{Remark}
\numberwithin{equation}{section}
\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Fbar}{\mathbb{F}}
\newcommand{\Ci}{\mathbb{C}_\infty}
\newcommand{\Ga}{\mathbb{G}_a}
\newcommand{\Aff}{\mathbb{A}}
\newcommand{\Af}{\mathbb{A}_f}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\hh}{\widehat{h}}
\newcommand{\Om}{\Omega}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\lc}{lc}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Det}{Det}

\title[Unlikely intersections for Drinfeld modules]{Unlikely intersections
for Drinfeld modules: Andr\'e--Oort, uniform Bogomolov, and Zilber--Pink
in special characteristic}

\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}
\date{Version 3 (\versiondate)}


\begin{document}

\begin{abstract}
We prove three groups of results on unlikely intersections for Drinfeld modules
and give conditional results in generic characteristic.  First, for a Drinfeld
modular variety over a global function field,
the Zariski closure of any set of complex multiplication (CM) points is a
finite union of special subvarieties, also when the CM fields are
inseparable over the base.  The
separable case is a theorem of Hubschmid, and the case in which the
Zariski closure is a curve is a theorem of Breuer, which also admits
inseparable CM fields.  In dimension at least two our theorem also
covers inseparable CM fields outside Breuer's fixed-prime hypotheses.
The proof rests on a fixed finite place at which inseparability forces a non-central Hecke
displacement of bounded size, whatever the conductor of the CM order.
Second, we prove a uniform Bogomolov theorem for Drinfeld
$\Fq[T]$-modules in generic characteristic: given $q$, the rank $r$, an
ambient dimension $g$ and a degree bound $\Delta$, there are $\varepsilon_0>0$
and $N_0$ such that, for every product-formula field $K$ (including a
global function field), every Drinfeld module $\phi$ of rank $r$ over
$\overline K$ for which the image of $T$ under the characteristic map lies
in $K$ and has positive height, and every geometrically irreducible
subvariety $X\subseteq\Ga^g$ of degree at most $\Delta$, the
Zariski closure of the points of $X$ of canonical height at most
$\varepsilon_0H(\phi)$ is a union of translates of connected
$\phi$-submodules of total degree at most $N_0$.  Here $H(\phi)$ is an
explicit coefficient height of $\phi$, and the translating points cannot in
general be taken to be torsion points.  Third, in special characteristic the
standard formulation of the Zilber--Pink conjecture fails for every product of
Drinfeld modules with two isotrivial factors, already in the square of the
rank-one module on which $T$ acts by the $q$th-power Frobenius, and also,
over a base field of transcendence degree at least two over
$\overline{\mathbb F}_q$, for a variety with no torsion points.
For products with at most one non-isotrivial factor it holds if and only if
there is at most one isotrivial factor.  Finally, we consider products of
powers of pairwise non-isogenous Drinfeld modules in generic characteristic
over an algebraically closed field, with a common characteristic map and
equal $p$-adic valuations of their ranks, where $p$ is the characteristic.
The special subvarieties are the torsion translates of connected submodules.
Under the two strict ranks hypothesis (H2) and the relative finiteness
hypothesis (H3), every irreducible curve has only finitely many optimal
points of special dimension at most two.  If the reduction to points
hypothesis (H1) also holds and at most four coordinates belong to repeated
isogeny classes, every irreducible subvariety has only finitely many
optimal subvarieties and, in particular, only finitely many maximal
atypical subvarieties.  Among products with at most four coordinates in
repeated isogeny classes, the second hypothesis already gives finiteness
of optimal points for each repetition profile other than $\{4\}$ and
$\{2,2\}$.
\end{abstract}

\maketitle

\begin{center}\small Version 3 (\versiondate)\end{center}

\section{Introduction}
\label{sec:intro}

\subsection{Unlikely intersections}

Let $G$ be a commutative algebraic group, or a Shimura variety, or a mixed
Shimura variety, together with its collection of special subvarieties.  An
irreducible component $W$ of $X\cap S$, for a subvariety $X$ and a special
subvariety $S$ of $G$, is \emph{atypical} if
\[
  \dim W>\dim X+\dim S-\dim G .
\]
The Zilber--Pink conjecture, formulated by Zilber \cite{Zil02} for
semiabelian varieties and by Pink \cite{Pin05a,Pin05b} for mixed Shimura
varieties, and in the multiplicative setting by Bombieri, Masser and Zannier
\cite{BMZ99,BMZ07}, predicts that every $X$ has only finitely many maximal
atypical subvarieties.  The Manin--Mumford, Mordell--Lang, André--Oort
and Bogomolov conjectures are related problems that motivate the study
of unlikely intersections.

Drinfeld modules provide a positive-characteristic setting in which every one
of these statements has a natural analogue.  Torsion points of a Drinfeld
module play the role of torsion points of an abelian variety, and CM points
of Drinfeld modular varieties play the role of CM points of Shimura varieties.
The analogues of Manin--Mumford and Mordell--Lang were treated by Denis
\cite{Den92b}, Scanlon \cite{Sca02} and Ghioca \cite{Ghi05}, with dynamical
and family versions by Ghioca and Tucker \cite{GT08} and Ghioca and Hsia
\cite{GH13}, and corrected formulations for $T$-modules by Demangos
\cite{Dem16}.  André--Oort for Drinfeld modular varieties was proved by Breuer
for products of Drinfeld modular curves over $A=\Fq[T]$ in odd
characteristic \cite{Bre05}, and for Drinfeld modular varieties in
the curve case and under a fixed-prime condition on a dense set of
CM points \cite[Theorems~3.7 and~3.8]{Bre12}.  Hubschmid proved
the assertion when all the reflex fields are separable over $F$
\cite[Introduction, Theorem~2, and Theorem~8.1.2]{Hub13}.
For CM points these are the CM fields, as explained after
Theorem~\ref{thm:HS}.

\subsection{André--Oort with inseparable CM fields}

Let $F$ be a global function field with finite field of constants $\Fq$, let
$\infty$ be a place of $F$ and let $A\subset F$ be the ring of elements
regular away from $\infty$.  For $r\ge1$ and a compact open subgroup
$\cK\subseteq\GL_r(\Af)$ let $M^r_\cK$ be the Drinfeld modular variety of
rank $r$ and level $\cK$ (Section~\ref{subsec:modular}).  A point of
$M^r_\cK$ is a CM point if the endomorphism algebra of its Drinfeld module is
a field $E$ of degree $r$ over $F$, its \emph{CM field}.  Such a field is
imaginary, but it need not be separable over $F$.

\begin{introthm}[André--Oort, inseparable CM fields allowed]
\label{thm:intro-ao}
Let $\Sigma$ be a set of CM points of $M^r_\cK$, whose CM fields may be
separable or inseparable over $F$.  Then the Zariski closure of $\Sigma$ is a
finite union of special subvarieties of $M^r_\cK$.
\end{introthm}

The special subvarieties in the sense of Breuer and Pink are the
irreducible components over $\Ci$ of the images obtained by restriction
of coefficients and Hecke correspondences from Drinfeld modular varieties
attached to imaginary extensions $F'/F$ of degree dividing $r$
(Definition~\ref{def:special} and \cite[Definition~3.3.1]{Hub13}).
Such extensions may be inseparable.  Since the CM fields have degree
$r$ over $F$, they are all separable if $p=\operatorname{char} F$ does
not divide $r$.  In that case Theorem~\ref{thm:intro-ao} follows from
\cite[Theorem~8.1.2 and Corollary~8.1.3]{Hub13}.
If the closure of $\Sigma$ has dimension one, each of its curve
components contains infinitely many CM points.  Breuer's curve
theorem \cite[Theorem~3.8]{Bre12} applies to each such component,
and any isolated points belong to $\Sigma$.  Here one may conjugate
the level into $\GL_r(\widehat A)$, which preserves CM fields
\cite[proof of Theorem~2.1.2, Step~(v), and Definition~2.1.4]{Hub13}.
Breuer's fixed-prime theorem \cite[Theorem~3.7]{Bre12}
also covers some higher-dimensional inseparable
cases.  Theorem~\ref{thm:intro-ao} treats higher-dimensional closures with
inseparable CM fields without a condition on the CM points at any fixed
prime.  For $r=p\ge5$ the remark after Theorem~\ref{thm:ao} gives sets of
CM points with CM field $F^{1/p}$, Zariski dense in subvarieties of
dimension $p-1$, that satisfy Breuer's fixed-prime hypotheses, and sets that do not.
The proof uses, besides Hubschmid's theorem, only the
uniformization, the modular description of Hecke correspondences and of
restriction of coefficients, the adelic openness theorem of Pink and Rütsche,
and CM reciprocity (Theorems~\ref{thm:U}--\ref{thm:CM}), together with
the Chebotarev density and strong approximation theorems for $F$.  The proof of the
inseparable case uses no estimate for class numbers or
Galois orbits.  It rests on one local observation: an inseparable extension
is ramified at every place, so at a fixed finite place $v$ the CM field
always supplies an element whose multiplication operator moves the CM lattice
by a non-central Hecke operator with elementary divisors in $[-1,r-1]$, for
every order and every conductor (Lemmas~\ref{lem:displacement}
and~\ref{lem:insep-local}).  Combined with the openness of the adelic Galois
image of Pink and Rütsche \cite{PR09}, this forces a Zariski-dense set of such
points to lie on a full component (Theorem~\ref{thm:ao-hodge}).
Lemma~\ref{lem:displacement} needs a place above $v$ of residue degree
less than $r$, which a separable CM field in which $v$ is inert does not
have; for separable CM fields we use Hubschmid's theorem.
Along the way we show that an irreducible subvariety of $M^r_\cK$ whose
endomorphism field is $F'$ lies in the image of a Drinfeld modular variety
attached to $F'$, also when $F'$ is inseparable over $F$
(Theorem~\ref{thm:MI}\,(iv), proved after Theorem~\ref{thm:HS}); this is
what lets the induction on the rank reach inseparable endomorphism fields.

\subsection{A uniform Bogomolov theorem}
\label{subsec:intro-bog}

Let now $A=\Fq[T]$, let $K$ be a field with a family of non-archimedean
absolute values satisfying the product formula (for instance a global
function field), with absolute height $h$ on $\overline K$, let $\theta\in K$ with
$h(\theta)>0$, and let $\phi$ be a Drinfeld $A$-module of rank $r$ over
$\overline K$ with $\phi_T=\theta+g_1\tau+\cdots+g_r\tau^r$; it has generic
characteristic.  Let $\hh_\phi$ be its canonical height.  On $\Ga^g$ we put
$\hh_\phi(x)=\max_{1\le i\le g}\hh_\phi(x_i)$ for $g\ge1$ and
$\hh_\phi(())=0$ for $g=0$ (Section~\ref{subsec:heights}).
The module acts diagonally on $\Ga^g$; a
\emph{connected $\phi$-submodule} is a connected algebraic subgroup of $\Ga^g$
stable under this action.  For $X\subseteq\Ga^g$ and $\eta\ge0$ put
$S_\eta(X)=\{x\in X:\hh_\phi(x)\le\eta\}$.  Let $H(\phi)>0$ be the coefficient
height defined in~\eqref{eq:Hphi}; it satisfies $H(\phi)\ge h(\theta)/(q^r-1)$.

\begin{introthm}[Uniform Bogomolov]
\label{thm:intro-bog}
Fix $q$, $r$, $g$ and $\Delta$.  There are $\varepsilon_0>0$ and $N_0$,
depending only on $q,r,g,\Delta$, with the following property.  For every
such $K$ and every Drinfeld $\Fq[T]$-module $\phi$ of rank $r$ over $\overline K$
with $\phi_T'(0)=\theta$, $h(\theta)>0$, and every geometrically irreducible
subvariety $X\subseteq\Ga^g$ of degree at most $\Delta$,
\[
  \overline{S_{\varepsilon_0H(\phi)}(X)}=\bigcup_{\nu=1}^{m}(z_\nu+V_\nu),
  \qquad \sum_{\nu=1}^m\deg V_\nu\le N_0,
\]
where each $V_\nu$ is a connected $\phi$-submodule (possibly zero), each
$z_\nu+V_\nu$ is contained in $X$, and each $z_\nu$ lies in
$S_{\varepsilon_0H(\phi)}(X)$.
\end{introthm}

If $h(\theta)=1$, the same holds with the absolute threshold
$\varepsilon_0/(q^r-1)$ in place of $\varepsilon_0H(\phi)$
(Corollary~\ref{cor:bog-absolute}).

In particular, if $X$ is not a translate of a connected $\phi$-submodule by
any point, the points of $X$ of height at most $\varepsilon_0H(\phi)$ are not
Zariski dense in $X$, and the number of such points lying on no
positive-dimensional translate of a connected submodule contained in $X$ is
at most $N_0$ (Corollary~\ref{cor:bog-consequences}).  The translates in
Theorem~\ref{thm:intro-bog} cannot in general be torsion translates: a line
through a deep division point of a fixed non-torsion point gives, for every
$\varepsilon>0$, a degree-one counterexample to the uniform statement with
torsion translates (Example~\ref{ex:translate}).  If $K$ has the Northcott
property, then for a fixed module and a fixed variety the translates can be
taken to be torsion after lowering the threshold
(Corollary~\ref{cor:fixed}\,(iii)), and one recovers the fixed-module
statement (Corollary~\ref{cor:fixed}\,(ii)).

The proof has two halves.  For a variety that is not a translate of an
algebraic subgroup, the difference variety $\overline{X-X}$ has larger
dimension than $X$, and a determinant estimate on finite quotients of the
local filled Julia sets, summed over all places by the product formula, makes
collisions of small points in a fixed Julia cell too frequent to be
compatible with that dimension (Proposition~\ref{prop:nonadditive}).  For a
translate of an algebraic subgroup that is not a $\phi$-submodule, the
equations of the subgroup generate, in the skew field of the Frobenius
operator, operators of non-zero Frobenius order that preserve smallness; their
products with powers of $\phi_T$ span a space of dimension $(n+1)^2$, while a
leading-coefficient interpolation argument at a single place bounds the
dimension of that space linearly in $n$ (Proposition~\ref{prop:additive}).
Besides the positivity of $H(\phi)$, which comes from $h(\theta)>0$, generic
characteristic enters exactly once, through the transcendence of $\theta$
(Lemma~\ref{lem:quadratic}).

\subsection{Zilber--Pink in special characteristic}

For a product $G$ of Drinfeld modules over an algebraically closed field the
\emph{standard} special subvarieties are the translates of connected algebraic
submodules by torsion points.  In special characteristic the finite field of
constants produces many torsion points: for the rank-one module $\psi_T=\tau$
every element of $\overline{\mathbb F}_q$ is a torsion point.  The following
makes the resulting obstruction explicit in the Zilber--Pink setting.  For $q=p$,
Brownawell and Masser \cite[p.~4619, after~(1.2)]{BM17} gave the
Frobenius hyperbola $xy=1$ of part~(a), with infinitely many points satisfying
two independent relations.  Proposition~\ref{prop:hyperbola}
checks maximality and treats the cylinder.  Parts~(b) and~(c) respectively
extend the obstruction to two arbitrary isotrivial factors and give a
separate torsion-free construction.  For the Manin--Mumford context see
\cite{Sca02,Ghi05,Dem16}.

\begin{introthm}
\label{thm:intro-fail}
Let $\psi_T=\tau$, an isotrivial Drinfeld module of rank one and special
characteristic $(T)$, over an algebraically closed field of characteristic
$p$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The hyperbola $xy=1$ in $\psi^2$ has infinitely many maximal atypical
points (of expected dimension $-1$), and $V(xy-1)\times\Ga\subseteq\psi^3$
has infinitely many maximal atypical curves, each of expected dimension zero.
\item In special characteristic, every product of Drinfeld modules containing
two isotrivial factors contains a hypersurface with infinitely many maximal
atypical subvarieties.
\item If the base field has transcendence degree at least $2$ over
$\overline{\mathbb F}_q$, there is a smooth irreducible threefold
$X\subseteq\psi^5$ with no torsion points, contained in no proper subvariety
defined over $\overline{\mathbb F}_q$, with infinitely many maximal atypical
curves, each of expected dimension zero.
\end{enumerate}
\end{introthm}

A Drinfeld module is isotrivial if it becomes isomorphic, over an algebraic
closure, to one with coefficients in $\overline{\mathbb F}_q$; this happens only
in special characteristic.  With one non-isotrivial factor the dichotomy is
sharp.

\begin{introthm}
\label{thm:intro-criterion}
Let $K$ be an algebraically closed field of special characteristic, let
$I_1,\dots,I_s$ be isotrivial Drinfeld $\Fq[T]$-modules over $K$, and let
$G$ be either $I_1\times\cdots\times I_s$ or $N\times I_1\times\cdots\times
I_s$ for a non-isotrivial Drinfeld module $N$ over $K$.  Every irreducible
subvariety of $G$ has finitely many maximal atypical subvarieties for the
standard special subvarieties if and only if $s\le1$.
\end{introthm}

The positive direction rests on a finiteness statement for torsion points of
bounded degree of a non-isotrivial module over a field finitely generated
over $\overline{\mathbb F}_q$ (Lemma~\ref{lem:packing} and
Corollary~\ref{cor:bounded-degree}), proved by a packing argument at a
place of bad reduction that does not count constants.  It can also be
deduced from Ghioca's torsion bound
\cite[author's version, Theorem~4.15(b) and proof, pp.~13--15]{Ghi07}.
See the remark after Corollary~\ref{cor:bounded-degree}.

\subsection{Fixed products in generic characteristic}

In generic characteristic there are no isotrivial modules.  Let
$G=\prod_i\phi_i^{n_i}$ be a product of pairwise non-isogenous Drinfeld
$\Fq[T]$-modules over an algebraically closed field, with a common
characteristic map $T\mapsto\theta$, $\theta$ transcendental, and with the $p$-adic
valuations of their ranks all equal; we call such a product
\emph{normalized}.  Let $n_{\rm rep}=\sum_{n_i\ge2}n_i$ be the number of
coordinates in repeated isogeny classes.  In Section~\ref{sec:generic} we
state three hypotheses (H1)--(H3) on such products, concerning optimal
subvarieties, a pair of strict rank inequalities, and a relative finiteness
statement for points of bounded projected height.  We do not prove them here.

\begin{introthm}
\label{thm:intro-cond}
Let $G$ be a normalized product in generic characteristic, with special
subvarieties the torsion translates of connected submodules, and with
$n_{\rm rep}\le4$.  If (H1), (H2) and (H3) hold for $G$, then every irreducible
subvariety of $G$ has only finitely many maximal atypical subvarieties.
\end{introthm}

The proof (Theorem~\ref{thm:nrep-cond}) shows that in the two profiles
$\{4\}$ and $\{2,2\}$ that are not settled by the rank inequalities alone,
those inequalities force both extremal ranks, which puts the relative
finiteness hypothesis in force.  For a product with $n_{\rm rep}\le4$ in
any other profile, hypothesis (H2) by itself already says that each of its irreducible
subvarieties has only finitely many optimal points
(see the remark at the end of Section~\ref{subsec:hypotheses}).  Under (H2) and (H3) alone,
every curve in a
normalized product has only finitely many optimal points of special dimension
at most two (Theorem~\ref{thm:curves-cond}).

\subsection{Related work}
\label{subsec:related}

The conjectures are those of Zilber \cite{Zil02}, Pink \cite{Pin05a,Pin05b}
and Bombieri, Masser and Zannier \cite{BMZ99,BMZ07}.  For Drinfeld modules,
the torsion and finitely generated cases go back to Denis \cite{Den92b},
Scanlon \cite{Sca02} and Ghioca \cite{Ghi05}, with the dynamical and family
versions of Ghioca and Tucker \cite{GT08} and Ghioca and Hsia \cite{GH13}.
Demangos \cite[Proposition~2.12, pp.~183--184]{Dem16} records an example
suggested by Denis showing that the naive Manin--Mumford statement for
$T$-modules needs correction, and formulates corrected conjectures
\cite[Conjectures~2.17--2.19, pp.~188--189]{Dem16}.  Breuer \cite{Bre05,Bre12}
and Hubschmid \cite{Hub13} proved the cases of André--Oort for Drinfeld
modular varieties recalled above; the
strategies of Edixhoven and Yafaev \cite{EY03} and of Pila and Zannier
\cite{PZ08} underlie the classical theory.  Anglès, Armana, Bosser and Pazuki
\cite{AABP24} treat effective questions for singular moduli of rank-two
Drinfeld modules.  Binyamini and Kato \cite{BK25} proved a Pila--Wilkie type
counting theorem over $\Fq((t))$, and Binyamini, Novikov and Saettone
\cite{BNS26} an Ax--Schanuel theorem for the Drinfeld $j$-function in odd
characteristic.  In a separate preprint, Binyamini, Novikov and Saettone
\cite[v2, Theorem~A]{BNSS26} prove a Manin--Mumford-type statement for
products of two Drinfeld modules of equal rank and an André--Oort-type
statement for products of two Drinfeld modular curves (the latter for odd
$q$, where it is a theorem of Breuer \cite{Bre05}), in generic
characteristic, using the counting theorem of \cite{BK25} and an
Ax--Lindemann analogue \cite[v2, Theorem~B]{BNSS26}; the present paper
uses none of these inputs and works in both generic and special
characteristic.
Canonical heights of Drinfeld modules are due to Denis \cite{Den92a}; lower
bounds for them were obtained by Ghioca \cite{Ghi07}, Bosser and Galateau
\cite{BG19} and Ingram \cite{Ing14}.  For a power of a fixed Drinfeld
module in generic characteristic, Ghioca
\cite[author's version, Theorem~4.9 and the following paragraph,
p.~15]{Ghi06} attributes the qualitative Bogomolov result without
the restriction on the endomorphism ring to Bosser's thesis.
Ghioca's own deduction uses Conjecture~4.7.  In
\cite[arXiv:math/0512549v1, p.~13]{Ghi06}, 4.9 is labelled a conjecture.
Bosser \cite[Theorem~8.1]{Bos02} treats vanishing
normalized variety height in the isogenous-factor case under
Lang--Manin--Mumford.  See also Scanlon \cite[Theorem~1 and Remark~19]{Sca02}
for torsion density in a power and Ghioca \cite[Theorem~2.2]{Ghi09} for a
Weil-height cutoff depending on the variety.  In the abelian setting,
Ullmo \cite{Ull98} and Zhang \cite{Zha98} proved the Bogomolov conjecture.
Uniform versions over number fields were proved by Dimitrov, Gao and Habegger
\cite{DGH21}, Kühne \cite{Kuh21}, Gao, Ge and Kühne \cite{GGK21} and Yuan
\cite{Yua21}.

For a fixed tuple in generic characteristic over a global function
field, Goel
\cite[Theorem~1.2(2)]{Goe26Bog} claims a height gap depending on
$X$ outside the union of the torsion translates in $X$ of the
connected reduced subgroups stable under his action.
Coverdale \cite[\S12 and Corollary~12.4]{Cov26} fixes a finitely
generated field, a tuple of modules, a bound on the degrees of the
defining equations and a bound on the degree of a common field of
definition of the generators over the base.  For each such division
hull he claims a positive radius for which the trace of its height
neighbourhood on every such $X$ admits a cover by translates contained in $X$ of connected
reduced subgroups stable under his action.
The radius may depend on the generators.  In
Theorems~\ref{thm:intro-bog} and~\ref{thm:bog} both constants depend
only on $q,r,g,\Delta$, while the field, module and variety vary,
and the height threshold scales with $H(\phi)$.
At the levels considered by Breuer, an irreducible curve is special
if and only if it contains infinitely many CM points
\cite[arXiv:math/0503452v3, Theorem~3.8]{Bre12}.
There is no separability hypothesis.  For an irreducible subvariety,
Breuer's fixed-prime theorem
\cite[Definition~3.6 and Theorem~3.7]{Bre12} assumes a Zariski-dense
set of CM points, one nonzero prime $\mathfrak p$ of $A$ and one
integer $m\geq1$ such that, at every point of the set, there is a
prime of residue degree one over $\mathfrak p$ in its CM field and
$\mathfrak p^m$ does not divide the conductor of its endomorphism
order.  Under these assumptions the subvariety is special.
Hubschmid assumes separability of every reflex field
\cite[Theorem~8.1.2]{Hub13}.  He explains that ramification at
every prime in an inseparable extension obstructs his choice of
Hecke operators \cite[Introduction, p.~5]{Hub13}.
Theorem~\ref{thm:intro-ao} includes higher-dimensional closures with
inseparable CM fields beyond Breuer's fixed-prime theorem and Hubschmid's
separability hypothesis; the remark after Theorem~\ref{thm:ao} gives an
example.

For the special-characteristic criterion, the positive direction in
Theorem~\ref{thm:intro-criterion} can also be obtained from Ghioca's
bounded-degree torsion argument in the author's version of
\cite[Theorem~4.15(b)]{Ghi07}, which gives
Corollary~\ref{cor:bounded-degree} (see the remark after it), used in
the degree bound in the proof of Proposition~\ref{prop:classification}.
Lemma~\ref{lem:packing} gives the packing argument used here.

In generic characteristic Brownawell and Masser
\cite[\S1, Theorem, p.~4]{BM22} prove finiteness for curves in the
Carlitz cube with $q=p$ when no nonzero form over the Carlitz operator
ring vanishes identically on the curve: only finitely many points of such
a curve satisfy two linearly independent homogeneous relations over that
ring.  This gives the corresponding case of Theorem~\ref{thm:curves-cond}
without (H2) and (H3), as we show in the remark after that theorem.  In a
concurrent preprint, Goel
\cite[Theorems~A--B]{Goe26MM} claims dense-torsion and finite-rank results
for curves or translates of algebraic groups in equal-rank products.
His separate bounded-height preprint \cite[Theorems~1.1--1.2 and
Corollary~4.2]{Goe26BH} treats curves over the algebraic closure of a
global function field lying in no translate of a proper connected
submodule.  Its finiteness result there requires a field-degree bound.
For products in generic characteristic, Coverdale
\cite[\S10, Theorem~7]{Cov26} claims that if each coordinate
projection of an additive subgroup $\Gamma$ lies in a module of
finite rank, then $X\cap\Gamma$ is a finite union of cosets of
$H_j\cap\Gamma$ for connected reduced subgroups $H_j$ stable under
his twisted action, for every closed subvariety $X$.  The proof of
Theorem~\ref{thm:curves-cond} here uses (H3).
In Theorem~\ref{thm:nrep-cond}, the projected points in the two remaining
profiles can vary, while the finite-rank assertion concerns a fixed
group.

\subsection{Changes from Version 2}

Version~3 writes out several arguments in full and adds exact locators; no
result changes.  The arguments written out are the equivalence of the two
conditions on endomorphisms in Theorem~\ref{thm:O}, after its statement;
the deduction from the theorem of Brownawell and Masser on curves in the
Carlitz cube, mentioned in Section~\ref{subsec:related}, which is now a
remark after Theorem~\ref{thm:curves-cond}; and, in the proof of
Theorem~\ref{thm:ao-hodge}, the field of definition of $Z$, which no longer
refers to Lemma~\ref{lem:F-defined}.  In Section~\ref{sec:bog} the proof of
Theorem~\ref{thm:bog} now treats an empty set of small points, the
representations of Section~\ref{subsec:skew} cover the zero operator, and
the place constants of the interpolation estimate, the degree bound in
Lemma~\ref{lem:branch}, the choice of torsion points in
Lemma~\ref{lem:plateau} and of the operator in
Lemma~\ref{lem:non-invariant}, and the absence of torsion points in
Corollary~\ref{cor:fixed}\,(ii) are stated.  In Step~3 of the proof of
Theorem~\ref{thm:nrep-cond} the bound for heights of values of polynomials
is written out.  A remark after Theorem~\ref{thm:ao} now gives examples for
the comparison with Breuer's fixed-prime theorem in the abstract and the
introduction: sets of CM points with inseparable CM fields, Zariski dense
in subvarieties of dimension at least two, that do not satisfy its
hypotheses, and sets that do.  Locators are added for the example and the conjectures of
Demangos, for the Frobenius hyperbola and the theorem of Brownawell and
Masser, and for level structures in Drinfeld's paper.  In
Section~\ref{subsec:related}, the description of the preprint of
Binyamini, Novikov and Saettone on the Pila--Zannier strategy now names
its methods and its Ax--Lindemann theorem, and the sentence on earlier
cases of André--Oort says which cases Breuer and Hubschmid proved.

\subsection{Changes from Version 1.1}

In the introduction, Theorem~\ref{thm:intro-fail}\,(c) now states the
hypothesis of Theorem~\ref{thm:no-torsion} that the base field has
transcendence degree at least two over $\overline{\mathbb F}_q$; Version~1.1
omitted it there and in the abstract, although the body assumed it.  Part
(a) of the same theorem now records that the atypical points have expected
dimension $-1$, as in the proof of Proposition~\ref{prop:hyperbola}.
Corollary~\ref{cor:fixed} has a new part (iii), with its proof, and the
sentence of Section~\ref{subsec:intro-bog} on torsion translates now refers to it and names the
Northcott hypothesis.  Theorem~\ref{thm:HS} is stated in the form in which
Hubschmid proves it, with the identification of his special points and
reflex fields with CM points and CM fields.  The remarks after
Corollary~\ref{cor:bounded-degree} and at the end of
Section~\ref{subsec:hypotheses} are new, and the numbering of all results is
unchanged.  The cited results of Section~\ref{sec:ao} are given locators.
Theorem~\ref{thm:blocks}, which Version~1.1 cited, is now proved, and its
statement adds that the factors are $H_i=H\cap\phi_i^{n_i}$ and that the
entries of $\pi_H$ are algebraic over any field of definition of the
$\phi_i$.  Several proofs are written out in more detail, the
description of earlier André--Oort results is expanded, and the bibliography
is completed.  In Section~\ref{sec:ao} the lifting assertion of Theorem~\ref{thm:MI}\,(iv)
is now stated for the endomorphism field $E_Z$ of a subvariety, at every
level and for $F'/F$ separable or not, and it is proved after
Theorem~\ref{thm:HS}; the non-Hodge-generic case of the proof of
Theorem~\ref{thm:ao} is rewritten accordingly.  The description of the
earlier André--Oort results now credits Breuer's theorem on curves, and
Theorem~\ref{thm:no-torsion}\,(iii) is reworded to say that the maximal
atypical subvarieties it exhibits are curves.  Theorem~\ref{thm:O} states
its hypothesis on endomorphisms as in \cite{PR09}, and Hodge-generic
subvarieties are defined at fine level, where they are used.  We correct the
coordinate assertion of Theorem~\ref{thm:CM} in Version~1.
Lemma~\ref{lem:three-conditions} now fixes the field of definition and its height in the statement.
The title is new in Version~2; Versions~1 and~1.1 of this preprint appeared
under the title ``Unlikely Intersections for Drinfeld Modules in Positive
Characteristic''.

\section{Conventions}
\label{sec:conv}

\subsection{Drinfeld modules}

Let $A$ be the ring of functions regular away from a fixed place $\infty$ of
a global function field with constant field $\Fq$; in
Sections~\ref{sec:bog} and~\ref{sec:zp}, $A=\Fq[T]$.  An \emph{$A$-field} is a
field $K$ with a ring homomorphism $\iota\colon A\to K$; the ideal $\ker\iota$ is the
\emph{characteristic}, which is \emph{generic} if it is $0$ and \emph{special}
otherwise.  We write $K\{\tau\}$ for the ring of additive polynomials
$\sum_i c_i\tau^i$, $\tau(x)=x^q$, with multiplication by composition.  A
\emph{Drinfeld module} over $K$ is a ring homomorphism $\phi\colon A\to
K\{\tau\}$, $a\mapsto\phi_a$, such that the constant term of $\phi_a$ is
$\iota(a)$ and $\phi\neq\iota$.  For $A=\Fq[T]$, $\phi$ is determined by
$\phi_T=\iota(T)+g_1\tau+\cdots+g_r\tau^r$ with $g_r\neq0$, and $r$ is the
\emph{rank}.  The \emph{torsion} of $\phi$ is the set $\phi_{\rm tor}$ of
$x\in\overline K$ with $\phi_a(x)=0$ for some $a\neq0$.  A Drinfeld module is
\emph{isotrivial} if it is isomorphic over $\overline K$ to a Drinfeld module
with coefficients in $\overline{\mathbb F}_q$; this forces $\iota(A)$ to be
finite, so isotrivial modules exist only in special characteristic.

For Drinfeld modules $\phi_1,\dots,\phi_n$ over $K$ the product
$G=\phi_1\times\cdots\times\phi_n$ is $\Ga^n$ with the diagonal action
$a\cdot(x_i)=(\phi_{i,a}(x_i))$.  A \emph{connected submodule} of $G$ is a
connected reduced algebraic subgroup $H\subseteq\Ga^n$ with $a\cdot H\subseteq
H$ for all $a\in A$; the zero subgroup is allowed.  A point of $G$ is torsion
if all its coordinates are.

\begin{definition}
\label{def:atypical}
Let $G$ be a product of Drinfeld modules over an algebraically closed field.
A \emph{standard special subvariety} of $G$ is a set $x+H$ with $x$ torsion and
$H$ a connected submodule.  For an irreducible closed subvariety $X\subseteq G$,
an irreducible closed $W\subseteq X$ is \emph{atypical} if it is an irreducible
component of $X\cap S$ for a standard special $S$ with
\[
  \dim W>\dim X+\dim S-\dim G .
\]
It is \emph{maximal atypical} if no atypical subvariety of $X$ strictly
contains it.  We say that \emph{standard Zilber--Pink holds for $G$} if every
irreducible closed subvariety of $G$ has only finitely many maximal atypical
subvarieties.
\end{definition}

Dimensions are those of varieties over the algebraically closed base field;
a variety is irreducible if it is geometrically irreducible.  The degree of a
subvariety of $\Aff^g$ is its degree as a subvariety of $\mathbb P^g$ after
the standard embedding.

\section{André--Oort with inseparable CM fields}
\label{sec:ao}

\subsection{Setting}
\label{subsec:ao-setting}

Let $F$ be a global function field whose field of constants is the finite
field $\Fq$, of characteristic $p$.  Fix a place $\infty$ of $F$, let
$A\subset F$ be the ring of elements regular away from $\infty$, let
$F_\infty$ be the completion and let $\Ci$ be the completion of an algebraic
closure of $F_\infty$.  We regard $F$, and every finite extension of $F$ that
we use, as a subfield of $\Ci$.  For a finite place $v$ of $F$ let $F_v$ be
the completion, $O_v$ its valuation ring, $\pi_v$ a uniformizer and $Q_v$ the
cardinality of the residue field.  Let $\Af$ be the ring of finite adeles of
$F$ and $\widehat A=\prod_vO_v$.

A finite extension $E/F$ is \emph{imaginary} if $E\otimes_FF_\infty$ is a
field, that is, if exactly one place of $E$ lies above $\infty$; since
$F_\infty/F$ is separable, $E\otimes_FF_\infty$ is always reduced.
Separability of $E$ over $F$ is not assumed.

Here and in Lemma~\ref{lem:insep-local} we use that the completion $F_w$ of
$F$ at any place $w$ is separable over $F$.  Indeed, $[F:F^p]=p$, and a
uniformizer $\pi_w\in F$ at $w$ is not a $p$-th power in $F$, since $p$-th
powers have valuations divisible by $p$; hence $F^{1/p}=F(\pi_w^{1/p})$.  For
the same reason $\pi_w$ is not a $p$-th power in $F_w$, so $X^p-\pi_w$ is
irreducible over $F_w$, and $F_w$ and $F^{1/p}$ are linearly disjoint over
$F$.  Thus $F_w\otimes_F F^{1/p}$ is a field, hence reduced.
It follows that $F_w/F$ is separable
\cite[Tag 030W, Lemma~10.44.2, (3)$\Rightarrow$(1)]{Stacks}.

All Drinfeld $A$-modules in this section are over $\Ci$, of generic
characteristic, with $\iota$ the inclusion $A\subset\Ci$.  An \emph{$A$-lattice}
of rank $r$ is a discrete finitely generated $A$-submodule $\Lambda\subset\Ci$
of rank $r$.  For a full $O_v$-lattice $\Lambda_v$ in an $r$-dimensional
$F_v$-vector space $V$ and $g\in\GL(V)$ there is a basis $e_1,\dots,e_r$ of
$\Lambda_v$ and integers $d_1\le\cdots\le d_r$ with $g\Lambda_v=\bigoplus_i
\pi_v^{d_i}O_ve_i$.  The vector $d_{\Lambda_v}(g)=(d_1,\dots,d_r)$ is the
\emph{type} of $g$ relative to $\Lambda_v$; it is \emph{central} if all $d_i$
are equal, and $\sum_id_i=v(\det g)$.  For $d=(d_1,\dots,d_r)$ put
$d^*=(-d_r,\dots,-d_1)$, the type of $g^{-1}$.  Let
\[
  \mathsf D_r=\{d\in\mathbb Z^r:\ d_1\le\cdots\le d_r,\ d\text{ non-central},\
  |d_i|\le r-1\text{ for all }i\},
\]
a finite set stable under $d\mapsto d^*$.

\subsection{Drinfeld modular varieties}
\label{subsec:modular}

\begin{citedthm}[Uniformization, Drinfeld \cite{Dri74}]
\label{thm:U}
Drinfeld $A$-modules of rank $r$ over $\Ci$, up to isomorphism, correspond to
$A$-lattices of rank $r$ in $\Ci$, up to homothety by $\Ci^\times$.  If
$\phi\leftrightarrow\Lambda$, then $\End(\phi)$ is the ring $\{c\in\Ci:
c\Lambda\subseteq\Lambda\}$; $E_\phi=\End(\phi)\otimes_AF$ is an imaginary
field extension of $F$ of degree dividing $r$; and isogenies $\phi\to\phi'$
correspond to inclusions $c\Lambda\subseteq\Lambda'$ with $c\in\Ci^\times$.
\end{citedthm}

For the uniformization with morphisms see \cite[\S3]{Dri74} and
\cite[Definitions~3.8 and 3.10 and Theorem~3.11]{PooIntro}.
Choose a principal level structure on $\phi$.  This leaves the
$F$-span of its lattice unchanged.  The remark following
\cite[Definition~2.1.4]{Hub13} identifies $\End(\phi)\otimes_A F$
with the endomorphism field of the resulting point.  By
\cite[Lemma~2.1.5, p.~14]{Hub13} this field has degree dividing $r$
and a unique place above $\infty$, with no separability hypothesis.

A point is a \emph{CM point} if $[E_\phi:F]=r$; then $E_\phi$ is its
\emph{CM field}, and after a homothety $\Lambda\subset E_\phi$.

For a compact open subgroup $\cK\subseteq\GL_r(\Af)$ let $M^r_\cK$ be the
Drinfeld modular variety of rank $r$ and level $\cK$
(\cite[\S5 and Proposition~6.6]{Dri74} for principal congruence levels,
\cite[Theorem~2.1.2]{Hub13} for arbitrary $\cK$; see also \cite{Pin13}): a
variety over $F$ whose $\Ci$-points classify rank-$r$
Drinfeld $A$-modules with a level-$\cK$ structure, with
\begin{equation}
\label{eq:adelic-unif}
  M^r_\cK(\Ci)=\GL_r(F)\backslash\bigl(\Om^r\times\GL_r(\Af)/\cK\bigr),
\end{equation}
where $\Om^r\subset\mathbb P^{r-1}(\Ci)$ is the complement of the
$F_\infty$-rational hyperplanes.  We call a level $\cK$ \emph{fine}
if its moduli problem is representable.  Every compact open $\cK$
contains a principal congruence subgroup of finite index
\[
 K(I)=\{k\in\GL_r(\widehat A): k\equiv1\bmod I\widehat A\},
 \qquad 0\ne I\subsetneq A.
\]
Over $F$ the principal level is representable
\cite[\S5B, proof of Proposition~5.3]{Dri74}.
An open subgroup of $K(I)$ has trivial reduction at any prime
dividing $I$.  The free quotient and descent of the universal family
at a sufficiently deep principal level give the fine moduli description
for such a subgroup
\cite[Definition~1.4, Proposition~1.5 and the following paragraph]{Pin13}.
All fine levels used below are of this kind and are amply small
in the sense of \cite[Definition~3.1.2]{Hub13}.
For $g\in\GL_r(\Af)$ the Hecke correspondence is
\[
  T_g([z,h])=\{[z,hug]:\ u\in\cK\}.
\]
For a finite place $v$ with $\cK=\cK^{(v)}\times\GL_r(O_v)$ and a type $d$ we
write $T_{v,d}=T_g$ with $g=\diag(\pi_v^{d_1},\dots,\pi_v^{d_r})$ at $v$ and
$1$ elsewhere.

\begin{citedthm}[The modular description]
\label{thm:MI}
See \cite{Dri74,Bre12,Hub13,Pin13}, and the locators given below.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The Hecke correspondences $T_g$ are finite correspondences defined over
$F$; images of closed subvarieties are closed, and $y\in T_g(x)$ if and only
if $x\in T_{g^{-1}}(y)$.
\item Let $v$ be as above and let $x$ be the point of a lattice $\Lambda$ with
a level structure.  The points of $T_{v,d}(x)$ are those of the lattices
$\Lambda'\subset\Lambda\otimes_AF$ that agree with $\Lambda$ at every finite
place $w\neq v$, with the induced level structure, and whose completion
$\Lambda'_v$ is $g\Lambda_v$ for some $g$ of type $d$ or $d^*$ relative to
$\Lambda_v$, the choice between $d$ and $d^*$ depending only on the
normalization of~\eqref{eq:adelic-unif}.
\item For fine $\cK$, the fibre of the correspondence space of $T_g$ over the
generic point of an irreducible subvariety $Z$ defined over a field $L$ is
the set $\cK/(\cK\cap g\cK g^{-1})$, on which $\Gal(L(Z)^{\rm sep}/L(Z))$ acts
through the image of its adelic Galois representation on the generic Drinfeld
module, by left multiplication.
\item Let $F'\subset\Ci$ be an imaginary extension of $F$ of degree
$e\mid r$, separable or not, let $A'$ be the integral closure of $A$ in $F'$,
and put $r'=r/e$ and $\Af^{F'}=F'\otimes_F\Af$.  For every $\Af$-linear
isomorphism $b\colon\Af^r\to(\Af^{F'})^{r'}$, restriction of coefficients
from $A'$ to $A$ composed with a Hecke translation defines a finite morphism
\[
  \iota_b\colon M^{r'}_{F',\cK'_b}\longrightarrow M^r_\cK,\qquad
  \cK'_b=b\cK b^{-1}\cap\GL_{r'}(\Af^{F'}),
\]
defined over $F'$, from a Drinfeld modular variety of rank $r'$ for $A'$.  It
is injective on $\Ci$-points and given there by
$[z',h']\mapsto[z'\circ\varphi,\varphi^{-1}\circ h'\circ b]$ for any
$F$-linear isomorphism $\varphi\colon F^r\to F'^{r'}$, extended to $F_\infty$
and to $\Af$.  If an irreducible $Z\subseteq M^r_\cK$ has endomorphism field
$F'$ (the field $E_Z$ defined after Theorem~\ref{thm:HS}; for fine $\cK$ this
is the endomorphism field of the generic Drinfeld module over $Z$, over an
algebraic closure of its function field, read in $\Ci$ through any
embedding over a field of definition of $Z$), then for some $b$ there is an
irreducible subvariety $Z'\subseteq M^{r'}_{F',\cK'_b}$ with $\iota_b(Z')=Z$
whose endomorphism field is $F'$;
if $\cK'_b$ is fine, the generic Drinfeld module over $Z'$ has endomorphism
ring $A'$ over the algebraic closure, and in general this holds after
replacing $\cK'_b$ by a fine open subgroup of finite index and $Z'$ by an
irreducible component of its inverse image that maps onto $Z'$.  The
points of $Z'$ over CM points of $Z$ are CM points with the same CM fields,
and they are dense in $Z'$ if the CM points of $Z$ are dense in $Z$.
\end{enumerate}
\end{citedthm}

\emph{Locators.}  For (i) see
\cite[(3.1.1), Theorem~3.1.1 and Definition~3.1.5]{Hub13}.
Hubschmid's $\pi_g$ sends $[z,h]$ to $[z,hg^{-1}]$.
Our $T_g$ is therefore his $T_{g^{-1}}$, with source level
$\cK\cap g\cK g^{-1}$.  Both projections are finite over $F$.
For (ii), fix a representative $(z,h)$ of the point and use
the principal-level lift given by that representative.  Its lattice
is $z(F^r\cap h\widehat A^r)$
\cite[proof of Theorem~2.1.2, Step~(i), after (2.1.4)]{Hub13}.
In the formula for $T_g$ we may take $u$ supported at $v$, since
$\cK=\cK^{(v)}\times\GL_r(O_v)$ and $g$ is trivial away from $v$.
For (iii), at the fine levels used here the
projections of the correspondence space are finite étale,
and Galois with group $\cK/\cK'$ when $\cK'\subseteq\cK$ is normal, the
automorphism attached to $k\in\cK$ being $[z,h]\mapsto[z,hk^{-1}]$
\cite[Proposition~3.1.3]{Hub13}; on the tower of all levels below $\cK$ the
monodromy of the generic point is the action of Galois on the level
structures of the generic Drinfeld module, that is, its adelic Galois
representation \cite[\S5B, structures of level~$I$, and \S5D]{Dri74}.  For comparison, the tower at
one prime for an amply small product level and normal sublevels
is described in \cite[proof of Theorem~6.1.3, Step~(i),
pp.~44--45]{Hub13}.
In terms of level structures: for $\cK'=\cK\cap g\cK g^{-1}$ the points of
the fibre of the correspondence space of $T_g$ over the generic point of $Z$
are the $\cK'$-orbits contained in
the given $\cK$-orbit of isomorphisms $\alpha\colon(F/A)^r\to\phi_\eta[{\rm
tors}]$, where $\phi_\eta$ is the generic Drinfeld module over $Z$, the
orbit of $\alpha\circ u$ corresponding to $u\cK'$, and
$\sigma\in\Gal(L(Z)^{\rm sep}/L(Z))$ sends it to the orbit of $\sigma\circ\alpha\circ
u=\alpha\circ\rho(\sigma)u$, where $\rho(\sigma)=\alpha^{-1}\circ\sigma\circ
\alpha\in\cK$.  Lemma~\ref{lem:hecke-rigid} uses only that the image of
$\rho$ acts on $\cK/\cK'$ by left multiplication.
For the construction in (iv), the source level and the injective
map on $\Ci$-points, see \cite[\S3.2, Lemma~3.2.1,
Theorem~3.2.2 and (3.2.1)]{Hub13}.  The morphism is finite over
$F'$ and the extension $F'/F$ of degree $r/r'$ has a unique
place above $\infty$.  The endomorphism field of a point
is preserved under these morphisms \cite[Lemma~3.3.3]{Hub13}
and under Hecke correspondences, since it depends only on the
$F$-span of the lattice up to homothety
\cite[Definition~2.1.4]{Hub13}.
We prove the assertions of (iv) about $Z$ and $Z'$ after
Theorem~\ref{thm:HS}, using the construction above, the fine-level
moduli description, Theorem~\ref{thm:U} and
\cite[Proposition~2.1.1 and Lemmas~2.1.5 and~3.3.3]{Hub13}.
This argument requires no separability of $F'/F$.

\begin{definition}[Special subvarieties, after Breuer and Pink]
\label{def:special}
A \emph{special subvariety} of $M^r_\cK$ is an irreducible component of the
image under a Hecke correspondence $T_g$ of the image of a Drinfeld modular
variety of rank $r/e$ attached to an imaginary extension $F'/F$ of degree
$e\mid r$, under restriction of coefficients as in
Theorem~\ref{thm:MI}\,(iv).  The extension $F'/F$ may be inseparable.  Its
dimension is $r/e-1$; the special points are the CM points, and the irreducible
components of $M^r_\cK$ are special.
\end{definition}

These are the special subvarieties of \cite[Definition~3.3.1]{Hub13}: the
irreducible components over $\Ci$ of the images of the morphisms
of \cite[Theorem~3.2.2]{Hub13}, whose datum includes the Hecke translation;
compare \cite{Bre12}.  The two descriptions agree.  By \cite[(3.2.1)]{Hub13} and the formula for
$T_g$, the image under $T_g$ of the image of the morphism with datum $(F',b)$
is the union of the images of the morphisms with data $(F',b\circ u\circ g)$,
$u\in\cK/(\cK\cap g\cK g^{-1})$; these images are all equidimensional of
dimension $r/e-1$, so the irreducible components of the union are those of
its members.  Conversely, every datum $b$ is $b_0\circ g'$ with
$b_0(\widehat A^r)=\widehat{A'}^{\,r/e}$ and $g'\in\GL_r(\Af)$, and the
morphism with datum $b_0$ is restriction of coefficients
\cite[proof of Theorem~3.2.2]{Hub13}.
That the special points are exactly the CM points is
shown after Theorem~\ref{thm:HS}.

Let $\cK$ be fine.  An irreducible subvariety $Z\subseteq M^r_\cK$ is \emph{Hodge-generic} if the
generic Drinfeld module over $Z$ has endomorphism ring $A$ over an algebraic
closure of the function field of $Z$.
This holds if and only if $E_Z=F$, and
if and only if $Z$ lies in no proper Drinfeld modular subvariety
\cite[Definition~3.3.1]{Hub13}, which for $Z$ defined over $\overline F$ is
Hodge-genericity in the sense of \cite[Definition~6.1.2]{Hub13}
(see the paragraph after
Theorem~\ref{thm:HS}).

\begin{citedthm}[Adelic openness; Pink and Rütsche {\cite[Theorem~0.1]{PR09}}]
\label{thm:O}
Let $\phi$ be a Drinfeld $A$-module of rank $r$ in generic characteristic over
a finitely generated field $K$ with $\End_{K^{\rm sep}}(\phi)=A$ (in generic characteristic, equivalently $\End_{\overline K}(\phi)=A$).  Then the
image of $\Gal(K^{\rm sep}/K)$ in $\GL_r(\Af)$ is open.
\end{citedthm}

\emph{The equivalence in Theorem~\ref{thm:O}.}  As
$A\subseteq\End_{K^{\rm sep}}(\phi)\subseteq\End_{\overline K}(\phi)$, the
condition $\End_{\overline K}(\phi)=A$ implies $\End_{K^{\rm sep}}(\phi)=A$.
For the converse we show that every endomorphism over $\overline K$ is
defined over $K^{\rm sep}$.  Let $0\neq u\in\End_{\overline K}(\phi)$ and fix
a non-constant $a\in A$; then $a^{q^k}\neq a$ for $k\ge1$, because $\Fq$ is
the field of constants of $F$, so $\iota(a)^{q^k}\neq\iota(a)$, as $\iota$ is
injective.  If $c\tau^k$ is the lowest term of $u$, comparing lowest terms in
$u\phi_a=\phi_au$ gives $c\,\iota(a)^{q^k}=\iota(a)\,c$, so $k=0$ and $u$,
whose derivative is $c\neq0$, is a separable polynomial.  Its set of zeros
$W$ in $\overline K$ is a finite $A$-submodule, hence killed by some
$0\neq b\in A$, and $\phi[b]\subseteq K^{\rm sep}$ because $\phi_b$ has
coefficients in $K$ and derivative $\iota(b)\neq0$.  So
$u=\lambda\prod_{w\in W}(X-w)$, where $\lambda$ is the leading coefficient
of $u$ and $\prod_{w\in W}(X-w)\in K^{\rm sep}[X]$.  If $\phi_a$ has degree
$q^n$ and leading coefficient $\gamma\in K$, then $n\ge1$, since otherwise
$\phi_a=\iota(a)$ and comparing the coefficients of $\tau^i$ in
$\phi_b\phi_a=\phi_a\phi_b$ as above would give $\phi_b=\iota(b)$ for every
$b\in A$, contrary to $\phi\neq\iota$; and comparing leading coefficients
in $u\phi_a=\phi_au$ gives $\lambda\gamma^{|W|}=\gamma\lambda^{q^n}$, that is,
$\lambda^{q^n-1}=\gamma^{|W|-1}$, a separable equation over $K$ since
$p\nmid q^n-1$ and $\gamma\neq0$.  Hence $\lambda\in K^{\rm sep}$, and $u$ is
defined over $K^{\rm sep}$.

\begin{citedthm}[CM reciprocity {\cite[\S8, Theorem~1]{Dri74}},
  {\cite[Theorem~2.2.1]{Hub13}}]
\label{thm:CM}
Let $E\subset\Ci$ be imaginary of degree $r$ over $F$, let $B$ be
the integral closure of $A$ in $E$ and put $\Af^E=E\otimes_F\Af$.
For every nonzero fractional $B$-ideal $J$ choose a rank-one Drinfeld
$B$-module $D_J$ over $\overline F$ with period lattice $c_JJ$,
$c_J\in\Ci^\times$.  Such choices exist.  Write
\[
 e_J\colon\Ci/J\longrightarrow D_J(\Ci),\qquad
 z\longmapsto\exp_{c_JJ}(c_Jz),\qquad \phi^J=D_J|_A .
\]
Let $I$ be such an ideal, $a\in(\Af^E)^\times$ and
$\sigma\in\Aut(\overline F/E)$.  Suppose that on $E^{\rm ab}$
the automorphism $\sigma$ induces the Artin symbol of the idele
$(a,1_{\infty_E})$, with uniformizers giving arithmetic Frobenius.
Put $I'=a^{-1}I=E\cap a^{-1}\widehat I$.  There is a unique isomorphism
of Drinfeld $B$-modules over $\overline F$
$\xi\colon\sigma(D_I)\longrightarrow D_{I'}$ satisfying
\[
 \xi\bigl(\sigma(e_I(z))\bigr)=e_{I'}(a^{-1}z)
 \qquad (z\in E/I).
\]
Here multiplication by $a^{-1}$ acts from
$E/I\simeq\Af^E/\widehat I$ to $E/I'\simeq\Af^E/a^{-1}\widehat I$.
It suffices that the restrictions of $\sigma$ and this Artin symbol
agree on the maximal abelian extension of $E$ split at $\infty_E$.
The same isomorphism transports torsion after restriction to $A$.
\end{citedthm}

\begin{proof}
Apply rank-one uniformization and the moduli description over $E$,
with its full constant field and its unique place $\infty_E$ over
$\infty$.  At any nonzero proper principal level the fine moduli
scheme has dimension zero and is of finite type over $E$
\cite[proof of Theorem~2.1.2, Step~(i)]{Hub13}.
Give the module of $J$ such a level structure.  The resulting point
is defined over $\overline F$, and its universal fibre, in a
trivialization over $\overline F$, gives $D_J$.  Uniformization
identifies its lattice with $c_JJ$ for some $c_J$.  In particular
$e_J(E/J)$ consists of algebraic points, since each is killed by
a nonzero $B$-action defined over $\overline F$.

Choose $h\in(\Af^E)^\times$ with $\widehat I=h\widehat B$ by
taking local generators.  At level $0\ne\mathfrak n\subsetneq B$
the class $[h]$ represents $D_I$ with level map
\[
 \mathfrak n^{-1}B/B\longrightarrow D_I[\mathfrak n],
 \qquad t\longmapsto e_I(ht)
\]
by \cite[(2.1.4) and the following description]{Hub13}.
Multiplication here uses the finite adelic quotients.  In particular
it identifies the source with $\mathfrak n^{-1}I/I$ before applying
$e_I$.  By \cite[\S8, Theorem~1 and its proof]{Dri74} and
\cite[Theorem~2.2.1]{Hub13}, $\sigma$ sends $[h]$ to $[a^{-1}h]$.
Indeed the class field for this level is abelian over $E$ and split
at $\infty_E$, so the prescribed restriction of $\sigma$ suffices.
The latter class is represented by $D_{I'}$ with level map
$t\mapsto e_{I'}(a^{-1}ht)$.

Equality of the levelled classes therefore gives a $B$-isomorphism
$\xi_{\mathfrak n}$ with the stated identity on $\mathfrak n^{-1}I/I$.
It is multiplication by a scalar.  Its value at any one nonzero
source level point determines that scalar as the ratio of two
nonzero algebraic coordinates.  Such a point exists since
$|B/\mathfrak n|>1$.  For any two levels $\mathfrak n,\mathfrak m$
the isomorphism at $\mathfrak n\mathfrak m$ works at both, so all
these scalars coincide.  The subgroups $\mathfrak n^{-1}I/I$
exhaust $E/I$, proving existence and uniqueness.  As an $A$-lattice
$c_JJ$ has rank $[E:F]=r$ and $FJ=E$, so its $A$-torsion is also
parametrized by $E/J$.  No separability of $E/F$ enters.
\end{proof}

For comparison, the torsion diagram is stated in
\cite[\S5, Main Theorem]{DG20}.  In coordinates for the literal
lattices write $u_J(x)=c_Jx$, so $e_J=u_J\circ\exp_J$.
For any field automorphism $\widetilde\sigma$ of $\Ci$ extending
$\sigma$, the corresponding isomorphism is
$u_{I'}^{-1}\xi\,\widetilde\sigma(u_I)$, where the last factor
means multiplication by $\widetilde\sigma(c_I)$.  It carries
$\widetilde\sigma(\exp_I(z))$ to $\exp_{I'}(a^{-1}z)$ for $z\in E/I$.
This follows by substitution.  Such an extension exists by fixing
a transcendence basis over $\overline F$ and extending to the
algebraic closure.  No continuity is needed.  Reversing the Artin
convention interchanges $a$ and $a^{-1}$, hence interchanges the
two types $d,d^*$ allowed below.

\begin{citedthm}[Hubschmid {\cite[Conjecture~8.1.1 and Theorem~8.1.2]{Hub13}}]
\label{thm:HS}
Let $\Sigma$ be a set of special points of $M^r_\cK$ whose reflex fields are
all separable over $F$.  Then every irreducible component over $\Ci$ of the
Zariski closure of $\Sigma$ is a special subvariety.  This holds for every
global function field $F$ with finite field of constants, every place
$\infty$ and every compact open $\cK\subseteq\GL_r(\Af)$.
\end{citedthm}

A special point is a zero-dimensional special subvariety
\cite[Definition~3.3.1]{Hub13}.  Each special subvariety $V$ is an
irreducible component over $\Ci$ of a unique Drinfeld modular
subvariety \cite[Corollary~3.3.6]{Hub13}.  This is the image of a
morphism of \cite[Theorem~3.2.2]{Hub13}.  Its associated extension
$F'\subset\Ci$ is uniquely determined and is the reflex field of $V$
\cite[Corollary~3.3.7 and Definitions~3.3.8--3.3.9]{Hub13}.
These images are
equidimensional, of dimension one less than the rank of the source, because
the source is \cite[Theorem~2.1.2 and Proposition~2.1.3]{Hub13} and
the morphism is finite \cite[Theorem~3.2.2]{Hub13}.  A point $x\in M^r_\cK(\Ci)$ is a
special point if and only if it is a CM point, and then its reflex field is
its CM field $E_x\subset\Ci$.  To see this, write $z$ also for the injective
$F_\infty$-linear map $F_\infty^r\to\Ci$, $a\mapsto\sum_ia_iz_i$, determined
by $z\in\Om^r$ up to a scalar \cite[Proposition~2.1.1]{Hub13}.  For
$x=[z,h]$ the $F$-span of the lattice attached to this representative
is $z(F^r)$, and
$E_x=\{u\in\Ci:uz(F^r)\subseteq z(F^r)\}$ by Theorem~\ref{thm:U}; this is the
field $\End(x)$ of \cite[Definition~2.1.4]{Hub13}.  If $x$ is special with
reflex field $F'$, then the source of the corresponding morphism has
dimension zero, hence rank one, so $[F':F]=r$ and $x$ is the image of a point
$x'$ of a Drinfeld modular variety of rank one for $F'$; the corresponding subspace of
$\Ci$ is a one-dimensional $F'$-vector space, so $\End(x')=F'$, and
$E_x=\End(x)=\End(x')=F'$ by \cite[Lemma~3.3.3]{Hub13}.  Conversely, let
$x=[z,h]$ be a CM point with CM field $E$.  Then $z(F^r)$ is an $E$-vector
space of $F$-dimension $r$, hence equal to $cE$ for some $c\in\Ci^\times$.
Put $\varphi\colon F^r\to E$, $a\mapsto c^{-1}z(a)$, an isomorphism of
$F$-vector spaces, and let $z'\colon E\otimes_FF_\infty\to\Ci$ be $y\mapsto cy$, where the field
$E\otimes_FF_\infty$ (a field because $E$ is imaginary) is identified with the
closure of $E$ in $\Ci$.
Then $z'\circ\varphi=z$, and the formula of \cite[Theorem~3.2.2]{Hub13} on
$\Ci$-points, for the field $E$, the identification $\varphi$ and the datum
$b=\varphi\circ h$, maps the point $[z',1]$ of a Drinfeld modular variety of
rank one for $E$ to $[z'\circ\varphi,\varphi^{-1}\circ b]=[z,h]=x$.
Here $(E,b)$ is a datum as in \cite[\S3.2]{Hub13} with $r'=1$, since $E$ is
imaginary of degree $r$ (Theorem~\ref{thm:U}).  So $x$ lies in a Drinfeld
modular subvariety of dimension zero with reflex field $E$, and is one of its
irreducible components: a special point with reflex field $E$
\cite[Definitions~3.3.8 and~3.3.9]{Hub13}.  In
particular, an irreducible $Z\subseteq M^r_\cK$ that contains a Zariski-dense
set of CM points whose CM fields are separable over $F$ is special: apply
Theorem~\ref{thm:HS} to that set, whose Zariski closure is $Z$.

\medskip
\noindent\emph{The endomorphism field of a subvariety.}
For a point $x=[z,h]$ of $M^r_\cK(\Ci)$ the field
$E_x=\{u\in\Ci:uz(F^r)\subseteq z(F^r)\}$ is imaginary, of degree dividing $r$
over $F$ \cite[Lemma~2.1.5]{Hub13}.  For an irreducible closed subvariety
$Z\subseteq M^r_\cK$ we put
\[
  E_Z=\bigcap_{x\in Z(\Ci)}E_x
\]
and call it the \emph{endomorphism field} of $Z$.  Let $L\subset\Ci$ be a field
finitely generated over $F$ over which $Z$ is defined, say $Z=Z_{0,\Ci}$ for a
closed subscheme $Z_0$ of $M^r_\cK\otimes_FL$, and let $\overline L$ be the
algebraic closure of $L$ in $\Ci$.  Since $Z$ is irreducible, $Z_{0,L_1}$ is
irreducible for every finite extension $L_1\subset\Ci$ of $L$, being the image
of $Z$.  A point $x\in Z(\Ci)$ is \emph{$L$-generic} if it lies on no proper
closed subset of $Z$ defined over $\overline L$.

Every $L$-embedding $\sigma$ of the function field $L(Z_0)$ into $\Ci$ defines
an $L$-generic point $x_\sigma$, namely the composite
$\operatorname{Spec}\Ci\to\operatorname{Spec}L(Z_0)\to Z_0$, and such
embeddings exist.  Indeed, $L$ is countable and $\Ci$ is not, so $\Ci$ has
infinite transcendence degree over $L$; a transcendence basis of $L(Z_0)$ over
$L$ can therefore be sent to elements of $\Ci$ algebraically independent over
$L$, and the embedding extends to the finite extension $L(Z_0)$ of the field
they generate because $\Ci$ is algebraically closed.  If $W\subseteq Z$ is
closed and defined over a finite extension $L_1\subset\overline L$ of $L$, say
$W=W_{0,\Ci}$ with $W_0\subseteq Z_{0,L_1}$ closed, then $x_\sigma$, viewed as
a point of $Z_{0,L_1}$, lies over the generic point of $Z_0$.  Since
$Z_{0,L_1}\to Z_0$ is finite and $Z_{0,L_1}$ is irreducible, that point is the
generic point of $Z_{0,L_1}$, so $x_\sigma\in W$ forces $W=Z$.

\begin{proof}[Proof of Theorem~\ref{thm:MI}\,(iv), assertions about subvarieties]
Let $Z\subseteq M^r_\cK$ be irreducible, defined over $L$ as above, and write
$\iota_b$ and $\cK'_b$ as in Theorem~\ref{thm:MI}\,(iv).

\emph{Step 1: points with an $F'$-structure.}  Let $x=[z,h]\in M^r_\cK(\Ci)$
and let $F'\subseteq E_x$ be a subfield of degree $e$ over $F$.  Then $F'$ is
imaginary, since $F'\otimes_FF_\infty$ is a subring of the field
$E_x\otimes_FF_\infty$ of finite dimension over $F_\infty$.  The space
$V=z(F^r)$ is an $F'$-vector space, so $e\mid r$, and with $r'=r/e$ there is
$b$ with $x\in\iota_b(M^{r'}_{F',\cK'_b}(\Ci))$.  Indeed, choose an
$F'$-linear isomorphism $z'_0\colon F'^{r'}\to V$ and put
$\varphi=z_0'^{-1}\circ z|_{F^r}$, an $F$-linear isomorphism
$F^r\to F'^{r'}$.  Since $F'$ is imaginary and $F_\infty/F$ is separable,
$F'\otimes_FF_\infty$ is the completion $F'_{\infty'}$ of $F'$, and the
$F_\infty$-linear extension $z'$ of $z'_0$ to
$F'^{r'}\otimes_FF_\infty=F'^{r'}_{\infty'}$ is $F'_{\infty'}$-linear.  The
$F_\infty$-linear maps $z'\circ\varphi$ and $z$ agree on $F^r$, hence are
equal, so $z'$ is injective and defines a point of $\Om^{r'}_{F'}$
\cite[Proposition~2.1.1]{Hub13}.  With $b=\varphi\circ h$, the formula of
Theorem~\ref{thm:MI}\,(iv) for this $\varphi$ gives
$\iota_b([z',1])=[z'\circ\varphi,\varphi^{-1}\circ\varphi\circ h]=[z,h]=x$.
Conversely, every point $y=\iota_b(y')$ of such an image has
$E_y\supseteq F'$: by \cite[Lemma~3.3.3]{Hub13}, $E_y$ is the field
$\End(y')$ of $y'$, which contains $F'$ because $z'(F'^{r'})$ is an $F'$-vector space, for
$y'=[z',h']$.

\emph{Step 2: $Z$ lies in one image.}  Let $x$ be an $L$-generic point of $Z$
and put $F'=E_x$, of degree $e$.  By Step~1 there is $b$ with
$x\in X:=\iota_b(M^{r'}_{F',\cK'_b})$.  Since $\iota_b$ is finite and defined
over $F'$, $X$ is a closed subset of $M^r_\cK$ defined over $F'$, and $F'$
lies in $\overline L$ because it is finite over $F$.  So $Z\cap X$ is a closed
subset of $Z$ defined over $\overline L$ that contains $x$, and therefore
$Z\subseteq X$.  By the converse in Step~1, $E_y\supseteq F'$ for every
$y\in Z(\Ci)$, so $E_Z=F'=E_x$.  In particular $E_x=E_Z$ for every
$L$-generic point $x$ and every admissible $L$.

\emph{Step 3: fine level.}  Let $\cK$ be fine, let $\phi_\eta$ be the generic
Drinfeld module over $L(Z_0)$, and let $\sigma\colon\overline{L(Z_0)}\to\Ci$ be
an embedding over $L$.  By the moduli property, the Drinfeld module of the
$L$-generic point $x_\sigma$ is $\sigma(\phi_\eta)$ up to isomorphism over
$\Ci$.  Isomorphisms are scalars, so they do not change the image of the
endomorphism ring under the constant term $\partial$.  Every endomorphism
$u=\sum_iu_i\tau^i$ of $\sigma(\phi_\eta)$ over $\Ci$ is defined over the
algebraically closed field $K_1=\sigma(\overline{L(Z_0)})$.  Its constant term
$u_0$ is algebraic over $F$ by Theorem~\ref{thm:U}, hence lies in $K_1$.  For a
non-constant $a\in A$ we have $a^{q^k}\neq a$ for $k\ge1$, because $\Fq$ is the
field of constants of $F$, and comparing coefficients of $\tau^k$ in
$u\phi_a=\phi_au$ gives $u_k(a^{q^k}-a)\in K_1[u_0,\dots,u_{k-1}]$.  Hence
$\sigma\circ\partial$ maps $\End_{\overline{L(Z_0)}}(\phi_\eta)$ onto the ring
$\{c\in\Ci:c\Lambda\subseteq\Lambda\}$ for the lattice $\Lambda$ of $x_\sigma$,
whose $F$-span is $z(F^r)$.  The $F$-span of that ring is $E_{x_\sigma}$: if
$cz(F^r)\subseteq z(F^r)$, then $ac\Lambda\subseteq\Lambda$ for some non-zero
$a\in A$, because $c\Lambda$ is finitely generated.  By Step~2,
$E_{x_\sigma}=E_Z$.  Thus the endomorphism field of the generic Drinfeld module
over $Z$, read in $\Ci$ through any such $\sigma$, is $E_Z$.  The endomorphism
ring is integral over $A$, since it preserves the finitely generated faithful
$A$-module $\Lambda$, so it equals $A$ if and only if $E_Z=F$.  That is, $Z$ is
Hodge-generic if and only if $E_Z=F$.

\emph{Step 4: the subvariety $Z'$.}  Let $F'=E_Z$, take $b$ as in Step~2, and
write $\iota=\iota_b$ and $M'=M^{r'}_{F',\cK'_b}$.  Since $\iota$ is finite, the
irreducible components of $\iota^{-1}(Z)$ have closed irreducible images whose
union is $Z$.  So one of them, $Z'$, satisfies $\iota(Z')=Z$, and
$\dim Z'=\dim Z$.  Let $L'\supseteq LF'$ be finitely generated over $F$ with
$Z'$ defined over $L'$, and let $x'$ be an $L'$-generic point of $Z'$.  Then
$\iota(x')$ is $L$-generic in $Z$: if $W\subsetneq Z$ is closed and defined over
$\overline L$, then $Z'\cap\iota^{-1}(W)$ is closed in $Z'$, defined over
$\overline{L'}$, and of dimension at most $\dim W<\dim Z'$, so it does not
contain $x'$.  Hence $\End(x')=E_{\iota(x')}=E_Z=F'$ by
\cite[Lemma~3.3.3]{Hub13} and Step~2, and by Step~2 applied to $Z'$ the
endomorphism field of $Z'$ is $F'$.  If $\cK'_b$ is fine, Step~3 applied to
$Z'$ shows that the endomorphism ring of its generic Drinfeld module over the
algebraic closure is an order of $F'$ that contains $A'$ and is integral over
$A$, hence equal to $A'$.
In general, let $\cK'''\subseteq\cK'_b$ be a fine open subgroup of finite
index, let $\pi\colon M^{r'}_{F',\cK'''}\to M'$ be the projection, and let
$Z'''$ be an irreducible component of $\pi^{-1}(Z')$ with $\pi(Z''')=Z'$.  On
$\Ci$-points $\pi$ is $[z',h']\mapsto[z',h']$, so it preserves the fields
$E_x$; it is finite and surjective, so the argument above, with $\pi$ in place
of $\iota$, shows that $Z'''$ has endomorphism field $F'$, and Step~3 applied
to $Z'''$ gives the endomorphism ring $A'$.

\emph{Step 5: CM points.}  If $x'\in Z'(\Ci)$ and $\iota(x')$ is a CM point
with CM field $E$, then $\End(x')=E$ by \cite[Lemma~3.3.3]{Hub13}, and
$[E:F']=r/e=r'$, so $x'$ is a CM point of $M'$ with CM field $E$.  Let
$\Sigma\subseteq Z(\Ci)$ be a Zariski-dense set of CM points, and let $D$ be the
Zariski closure of $Z'\cap\iota^{-1}(\Sigma)$.  Then $\iota(D)$ is closed and
contains $\Sigma$, because $\iota(Z')=Z$.  So $\iota(D)=Z$ and
$\dim D=\dim Z=\dim Z'$, and since $Z'$ is irreducible, $D=Z'$.
\end{proof}

The same argument shows that, for fine $\cK$, an irreducible $Z$ is
Hodge-generic if and only if
it lies in no proper Drinfeld modular subvariety
\cite[Definition~3.3.1]{Hub13}.  For $Z$ defined over $\overline F$
this is Hodge-genericity in the sense of
\cite[Definition~6.1.2, p.~43]{Hub13}.  If $E_Z\neq F$, then $Z$ lies
in $\iota_b(M^{r'}_{F',\cK'_b})$, which has dimension $r'-1<r-1$.  Conversely,
an image $\iota_c(M^{r''}_{F'',\cK'_c})$ with $F''=F$ is all of
$M^r_\cK$, because with $\varphi=1$ the point $[z,hc^{-1}]$ maps to $[z,h]$;
and if $F''\neq F$, every point of it has $E_x\supseteq F''$, so an
irreducible $Z$ inside it has $E_Z\neq F$.

\subsection{Local lemmas}

\begin{lemma}[A bounded non-central displacement]
\label{lem:displacement}
Let $E/F$ be a finite extension of degree $r$, let $v$ be a finite place of
$F$ with $Q_v>2$, write $E\otimes_FF_v=\prod_{\lambda\mid v}E_\lambda$, and
let $\Lambda_v$ be any full $O_v$-lattice in $E\otimes_FF_v$.  Suppose that
some $\lambda\mid v$ has residue degree $f_\lambda$ over $F_v$ with
$0<f_\lambda<r$.  Then there is $a\in(E\otimes_FF_v)^\times$ whose
multiplication operator has a non-central type relative to $\Lambda_v$ with
all entries in $[-1,r-1]$.
\end{lemma}

The lattice $\Lambda_v$ need not be stable under the maximal order of
$E\otimes_FF_v$, and the bound does not depend on $E$, $\lambda$ or
$\Lambda_v$.

\begin{proof}
Let $\delta_\lambda$ be a uniformizer of $E_\lambda$ and let
$\delta\in\prod_\mu E_\mu$ have component $\delta_\lambda$ at $\lambda$ and $1$
at every other $\mu\mid v$.  The determinant of multiplication by $\delta$ is
$N_{E_\lambda/F_v}(\delta_\lambda)$, of valuation $f_\lambda$.

If $\delta\Lambda_v\subseteq\Lambda_v$, the type of $\delta$ has non-negative
entries with sum $f_\lambda$.  Since $0<f_\lambda<r$ they are not all equal,
and each is at most $f_\lambda\le r-1$; take $a=\delta$.

Otherwise let $m\ge0$ be the largest integer with
$\pi_v^m\delta\Lambda_v\not\subseteq\Lambda_v$; it exists because
$\pi_v^n\delta\Lambda_v\subseteq\Lambda_v$ for large $n$.  Then
$\pi_v^m\delta\Lambda_v\subseteq\pi_v^{-1}\Lambda_v$.  Choose $c\in O_v^\times$,
with residue different from $-1$ if $m=0$; this is possible because $Q_v>2$.
Put $a=1+c\pi_v^m\delta$.  At $\lambda$ the component of $a$ is
$1+c\pi_v^m\delta_\lambda$ with $\delta_\lambda$ of positive valuation; at
$\mu\neq\lambda$ it is $1+c\pi_v^m$, which is a unit if $m>0$ and has residue
$1+\bar c\neq0$ if $m=0$.  Hence $a$ is a unit of $\prod_\mu O_{E_\mu}$ and
$v(\det a)=0$.  Moreover $a\Lambda_v\subseteq\Lambda_v+\pi_v^m\delta\Lambda_v
\subseteq\pi_v^{-1}\Lambda_v$, and $a\Lambda_v\not\subseteq\Lambda_v$, since
otherwise $c\pi_v^m\delta\Lambda_v=(a-1)\Lambda_v\subseteq\Lambda_v$.  The type of
$a$ therefore has entries at least $-1$, at least one of them negative, with
sum $0$.  It is not central, and its largest entry is minus the sum of the
others, hence at most $r-1$.
\end{proof}

\begin{lemma}[Inseparability gives a short residue degree at every place]
\label{lem:insep-local}
If $E/F$ is finite of degree $r$ and inseparable, then for every finite place
$v$ of $F$ and every place $\lambda\mid v$ of $E$ the residue degree satisfies
$0<f_\lambda<r$.
\end{lemma}

\begin{proof}
Let $E_s$ be the separable closure of $F$ in $E$, so that $E/E_s$ is purely
inseparable of degree $p^b>1$.  The fields $E_s$ and $E$ are global function fields, so their degree of
imperfection is one, and $[E:E^{p^b}]=p^b$.  Every $y\in E$ has
$y^{p^b}\in E_s$, because $E/E_s$ is purely inseparable of degree $p^b$; so
$E^{p^b}\subseteq E_s$, and comparing degrees, $E^{p^b}=E_s$, that is,
$E=E_s^{1/p^b}$.  Hence $E=E_s(s_0^{1/p^b})$ for every $s_0\in E_s$ that is
not a $p$-th power.  Let $\lambda\mid v$
and let $\mu$ be the place of $E_s$ below $\lambda$.  Take for $s_0$ a uniformizer of $E_s$ at $\mu$.  Then
$E\otimes_{E_s}(E_s)_\mu=(E_s)_\mu[X]/(X^{p^b}-s_0)$, and $X^{p^b}-s_0$ is an
Eisenstein polynomial, so $\lambda$ is the only place of $E$ above $\mu$ and
$E_\lambda/(E_s)_\mu$ is totally ramified of degree $p^b$.  Ramification
indices are multiplicative, so $p$ divides the ramification index $e_\lambda$
of $E_\lambda/F_v$.  Since $F_v/F$ is separable, $E\otimes_FF_v=\prod_{\lambda\mid
v}E_\lambda$, and since $F_v$ is complete with finite residue field,
$[E_\lambda:F_v]=e_\lambda f_\lambda$; hence $\sum_{\lambda\mid
v}e_\lambda f_\lambda=r$.  Therefore $f_\lambda\le r/p<r$, and
$f_\lambda\ge1$.
\end{proof}

\begin{remark}
\label{rem:p-divides-r}
A CM field of degree $r$ is inseparable over $F$ only if $p$ divides
$[E:E_s]$, which divides $r$.  For $p\nmid r$ every CM field is separable over
$F$.
\end{remark}

\subsection{CM conjugates at a fixed place}

\begin{proposition}
\label{prop:cm-conj}
Let $L\subset\Ci$ be a finite extension of $F$, let $L_s$ be the separable
closure of $F$ in $L$, and let $v$ be a finite place of $F$ that splits
completely in the Galois closure of $L_s/F$ and satisfies
$\cK=\cK^{(v)}\times\GL_r(O_v)$.  Let $x\in M^r_\cK(\Ci)$ be a CM point with CM
field $E$ and lattice $\Lambda\subset E$, and let
$a\in(E\otimes_FF_v)^\times$, regarded as a finite idele of $E$ supported above
$v$.  Then there is $\sigma\in\Aut(\overline F/L)$ with $\sigma(x)\in
T_{v,d}(x)$ for some $d\in\{d_{\Lambda_v}(a^{-1}),d_{\Lambda_v}(a^{-1})^*\}$,
where $\Lambda_v=\Lambda\otimes_AO_v$.  The order $\{c\in E:c\Lambda\subseteq
\Lambda\}$ need not be maximal at $v$.
\end{proposition}

\begin{proof}
\emph{Step 1. The action of $a$.}
Let $\sigma\in\Aut(\overline F/E)$ induce the Artin symbol of
$(a,1_{\infty_E})$ on $E^{\rm ab}$, with the convention of
Theorem~\ref{thm:CM}.  Write $x=[z,h]$ for a chosen representative,
and take $\Lambda$ to be its lattice scaled into $E$.  Let $B$ be the
integral closure of $A$ in $E$ and put $\Af^E=E\otimes_F\Af$.
The full $A$-lattice $\Lambda\subset E$ contains $I=tB$ for some
$0\ne t\in A$, by clearing denominators in generators of $B$.
Put $I'=E\cap a^{-1}\widehat I$.  For $J=I,I'$ choose a rank-one
Drinfeld $B$-module $D_J$ over $\overline F$ with period lattice
$c_JJ$, $c_J\in\Ci^\times$.  Such a model comes from trivializing
the universal fibre at a zero-dimensional fine-level point over
$\overline F$ \cite[proof of Theorem~2.1.2, Step~(i)]{Hub13}.
Write $\phi^J=D_J|_A$ and $e_J(z)=\exp_{c_JJ}(c_Jz)$ for the torsion
coordinates, which are algebraic since they are killed by nonzero
$B$-actions over $\overline F$.

With $\widehat I=\beta\widehat B$ for a finite idele $\beta$ of $E$,
the principal-level class $[\beta]$ has level map $s\mapsto e_I(\beta s)$
on $\mathfrak n^{-1}B/B$.  Reciprocity sends $[\beta]$ to
$[a^{-1}\beta]$, with level map $s\mapsto e_{I'}(a^{-1}\beta s)$
\cite[\S8, Theorem~1 and its proof]{Dri74}
\cite[(2.1.4) and Theorem~2.2.1]{Hub13}.  Equality of the levelled
classes gives a scalar isomorphism $\xi_{\mathfrak n}$ carrying
$\sigma(e_I(z))$ to $e_{I'}(a^{-1}z)$ for $z\in\mathfrak n^{-1}I/I$.
At the product of two nonzero proper levels the scalar agrees
with both level scalars, since each acts on a nonzero level point.
Thus one isomorphism $\xi$ gives this identity on $E/I$.
Here the action of the ideles uses the finite adelic quotients.

Thus $\Lambda/I$ is finite.  Form over $\overline F$ the quotient
\[
 Q_{I,\Lambda}=\phi^I/e_I(\Lambda/I).
\]
Indeed the lattice inclusion $c_I I\subseteq c_I\Lambda$ gives
an isogeny with kernel $e_I(\Lambda/I)$ by
Theorem~\ref{thm:U}.  Its differential is nonzero, as the
inclusion is induced by the identity on $\Ci$.  Scaling the target
makes this isogeny $P(X)=\prod_{y\in e_I(\Lambda/I)}(X-y)$, with
coefficients in $\overline F$.  For each $s\in A$ the coefficients
of the target action are algebraic as well, by comparing highest
terms successively in $P\circ\phi^I_s=(Q_{I,\Lambda})_s\circ P$.
This gives the indicated quotient in the class of $\Lambda$.
Write $\Lambda'=E\cap a^{-1}\widehat\Lambda$.
Under $E/I\simeq\Af^E/\widehat I$, the subgroup $\Lambda/I$
corresponds to $\widehat\Lambda/\widehat I$, since completion
preserves the finite quotient.  Multiplication by $a^{-1}$ takes
this onto $a^{-1}\widehat\Lambda/a^{-1}\widehat I$, which corresponds
to $\Lambda'/I'$ by the definition of $\Lambda'$.
Thus $\xi$ carries the conjugate
kernel onto $e_{I'}(\Lambda'/I')$.  It descends to an isomorphism
$\sigma(Q_{I,\Lambda})\simeq Q_{I',\Lambda'}$, where $Q_{I',\Lambda'}$
is the corresponding monic quotient of $\phi^{I'}$ with quotient
polynomial $P'$.  The induced torsion maps are $P\circ e_I$ on
$E/\Lambda$ and $P'\circ e_{I'}$ on $E/\Lambda'$.  In these maps
the descended isomorphism transports torsion by $a^{-1}$.

To track the level for arbitrary $\cK$, use the same representative
and the rank-one presentation following Theorem~\ref{thm:HS}.
Thus $z=z'\circ\varphi$, with $\varphi\colon F^r\to E$ an
$F$-linear isomorphism, $b=\varphi\circ h$ and
$x=\iota_b([z',1])$.  The rank-one source at level
$b\cK b^{-1}\cap(\Af^E)^\times$ has dimension zero over $E$,
so its points and their images are algebraic over $F$.
The map $\iota_b$ is defined over $E$.  Applying the same rank-one
reciprocity law \cite[Theorem~2.2.1]{Hub13} at this level gives
\[
 \sigma(x)=\iota_b([z',a^{-1}])=[z,hg],
 \qquad g=b^{-1}m_{a^{-1}}b ,
\]
where $m$ denotes multiplication on $\Af^E$.  Away from $v$,
$g$ is the identity.  At $v$, $b_vO_v^r$ is $\Lambda_v$ up to
scaling by $E^\times$, which commutes with $m_{a^{-1}}$.
Indeed the lattice in $E$ from this representative is
$E\cap b\widehat A^r$, and two homothetic full lattices in $E$
differ by a scalar in $E^\times$.  A change of level representative
on the right preserves $b_vO_v^r$ since $\cK_v=\GL_r(O_v)$.
Thus $g_v$ is in the $\GL_r(O_v)$ double coset of type
$d_{\Lambda_v}(a^{-1})$.  The definition of $T_g$ gives the
assertion, without any $B$-stability of $\Lambda$.

\emph{Step 2. A lift fixing $L$.}
Put $M=E^{\rm ab}\cap EL_s$.  For every $\lambda\mid v$ in $E$
all completions of $EL_s$ over $\lambda$ equal $E_\lambda$,
since the Galois closure of $L_s/F$ splits at $v$.
Thus $\lambda$ splits completely in the finite abelian extension
$M/E$.  Each local factor of the Artin symbol of $(a,1_{\infty_E})$
therefore acts trivially on $M$.  Since $EL/EL_s$ is purely
inseparable, every element of $EL$ separable over $E$ lies in
$EL_s$, whence $E^{\rm ab}\cap EL=M$.  The extension
$E^{\rm ab}/M$ is Galois, so $E^{\rm ab}$ and $EL$ are linearly
disjoint over $M$.  The prescribed automorphism on $E^{\rm ab}$
and the identity on $EL$ extend together to their compositum
and then to $\overline F$.  This gives the required $\sigma$.
\end{proof}

\needspace{6\baselineskip}
\subsection{Hecke rigidity at a fixed place}

\begin{lemma}
\label{lem:hecke-rigid}
Let $\cK$ be fine and let $Z\subseteq M^r_\cK$ be an irreducible closed
subvariety, defined over a finite extension $L$ of $F$ and Hodge-generic.
There is a finite set $S$ of finite places of $F$ such that for every finite
place $v\notin S$ with $\cK=\cK^{(v)}\times\GL_r(O_v)$ and every non-central
type $d$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $T_{v,d}(Z)$ is irreducible over $L$ and has the dimension of $Z$;
\item if $Z\subseteq T_{v,d}(Z)$, then $Z$ is an irreducible component of
$M^r_\cK$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By Theorem~\ref{thm:O}, applied to the generic Drinfeld module over the
finitely generated field $L(Z)$, the image $\Gamma$ of
$\Gal(L(Z)^{\rm sep}/L(Z))$ in $\GL_r(\Af)$ is open; it is contained in $\cK$
because the level structure is defined over $L(Z)$.  An open subgroup of
$\GL_r(\Af)$ contains $\prod_{w\in S}U_w\times\prod_{w\notin S}\GL_r(O_w)$ for a
finite set $S$ and open subgroups $U_w$.  For $v\notin S$ the group $\Gamma$
contains $\GL_r(O_v)$, placed at $v$.  This group acts transitively on
$\GL_r(O_v)/(\GL_r(O_v)\cap g\GL_r(O_v)g^{-1})$, which is the fibre in
Theorem~\ref{thm:MI}\,(iii) for $g$ of type $d$ at $v$.  The projection of the correspondence space to the first factor is finite
\'etale (Theorem~\ref{thm:MI}\,(iii)), so every irreducible component of the
part above $Z$ dominates $Z$, and these components, over $L$, correspond to
the orbits of $\Gal(L(Z)^{\rm sep}/L(Z))$ on the generic fibre.  There is
one orbit, so the part of the correspondence space of $T_{v,d}$ above $Z$
is irreducible over $L$, and so is its image $T_{v,d}(Z)$.
The two projections of that part onto $Z$ and $T_{v,d}(Z)$
are finite and surjective, so the two images have the same dimension.

(ii) Suppose $Z\subseteq T_{v,d}(Z)$.  Both have the same dimension, so $Z$ is
an irreducible component of $T_{v,d}(Z)$ over $\Ci$.  The components of the
$L$-irreducible $T_{v,d}(Z)$ form one orbit under $\Aut(\overline F/L)$, and
$Z$, being defined over $L$, is fixed; hence $T_{v,d}(Z)=Z$ and
$T_{v,d}(y)\subseteq Z$ for every $y\in Z$.

Let $\widetilde Z\subseteq\Om^r\times\GL_r(\Af)$ be the inverse image of $Z$
under~\eqref{eq:adelic-unif}.  It is invariant under right multiplication by
$\cK$, hence by $U=\GL_r(O_v)$ at $v$, and by the previous paragraph under right
multiplication by $b=\diag(\pi_v^{d_1},\dots,\pi_v^{d_r})$ at $v$.  We show
that it is invariant under right multiplication by $b^{-1}$ at $v$.  Let $w\in
U$ be the permutation matrix of an $r$-cycle.  The product $c=\prod_{k=0}^{r-1}
w^kbw^{-k}$ is the scalar $\pi_v^{\sum d_i}$, and $cb^{-1}=\prod_{k=1}^{r-1}
w^kbw^{-k}$ lies in the semigroup generated by $U$ and $b$.  The centre
$\Af^\times$ acts on $M^r_\cK(\Ci)$ through the finite group
$F^\times\backslash\Af^\times/(\Af^\times\cap\cK)$, because $F^\times$ acts trivially on $\Om^r$, the group
$\Af^\times/F^\times\widehat A^\times$ is the class group of $A$, which is
finite, and $\widehat A^\times\cap\cK$ is open in the compact group
$\widehat A^\times$.  Hence $c^{-1}$ acts as a positive
power of $c$, and $b^{-1}=c^{-1}(cb^{-1})$ acts on $M^r_\cK(\Ci)$ as an element
of the semigroup.  So $\widetilde Z$ is invariant under the group generated by
$U$ and $b$ at $v$.

This group contains $\SL_r(F_v)$.  Indeed, choose $i\neq j$ with $d_i\neq d_j$.
For the elementary matrix $u_{ij}(t)=1+te_{ij}$ one has
$b^nu_{ij}(t)b^{-n}=u_{ij}(\pi_v^{n(d_i-d_j)}t)$, so conjugating $u_{ij}(O_v)\subset
U$ by powers of $b$ and $b^{-1}$ gives $u_{ij}(F_v)$.  Conjugating by permutation
matrices in $U$ gives every root subgroup $u_{kl}(F_v)$, and these generate
$\SL_r(F_v)$.

Fix $(z^0,h)\in\widetilde Z$ and use the chart $z_r=1$.
For $i<r$ put $\gamma_i(t)=u_{ri}(-t)$.  Under the left action
$z\mapsto z\circ\gamma^{-1}$ of \cite[(2.1.1)--(2.1.2)]{Hub13}
we have
\[
 (\gamma_i(t)\cdot z)(a)=z(a)+t a_i z_r
 \qquad(a\in F_\infty^r).
\]
Thus $\gamma_i(t)$ translates coordinate $i$ by $t$ in this chart.
Write $h^{(v)}$ for the part of $h$ away from $v$ and let
\[
 R=\{t\in F:(h^{(v)})^{-1}\gamma_i(t)h^{(v)}\in\cK^{(v)}
                     \text{ for every }i<r\}.
\]
This is an additive subgroup.  There is a finite set $S_1$ of
finite places away from $v$ and open additive subgroups
$U_w\subset F_w$ at $w\in S_1$ such that $R$ contains every
$t\in F$ lying in the $U_w$ there and integral at all other finite
places except $v$.  Indeed $\cK^{(v)}$ contains a product of open
subgroups equal to $\GL_r(O_w)$ almost everywhere, $h_w$ is
integral invertible almost everywhere, and at each exceptional
place we use continuity for the finitely many $i$.
Prescribe also any nonempty open ball at $\infty$.
These conditions give a nonempty open set in the restricted
product over all places except $v$.  Strong approximation
\cite[Lecture~25, Corollary~25.17, p.~10]{Sut21} gives a point of $F$ in it.
Hence $R$ is dense in $F_\infty$.
For $t\in R$ and $\gamma=\gamma_i(t)$ the pair
$(\gamma\cdot z^0,h)$ is equivalent to
$(z^0,h\cdot h^{-1}\gamma^{-1}h)$.  The right multiplier lies in
$\cK^{(v)}$ away from $v$ and in $\SL_r(F_v)$ at $v$.
Hence $(\gamma\cdot z^0,h)\in\widetilde Z$.  The same argument
applies to any starting point over $h$, and the $\gamma_i(t)$
commute, so these translations can be made independently.  Therefore the
closed analytic subvariety $\{z:(z,h)\in\widetilde Z\}$ of $\Om^r$ contains
$z^0+(R\cap D)^{r-1}$ for a small disc $D\ni0$ of $F_\infty$.  Every analytic
function on a polydisc around $z^0$ vanishing on this set vanishes
identically, by the identity theorem in one variable applied successively in
each coordinate, because $R\cap D$ accumulates at $0$.  Hence $\widetilde Z$
contains an open subset of $\Om^r\times\{h\}$, so $\dim Z=r-1$ and $Z$ is an
irreducible component of $M^r_\cK$.
\end{proof}

\needspace{6\baselineskip}
\subsection{Proof of Theorem~\ref{thm:intro-ao}}

\begin{theorem}
\label{thm:ao-hodge}
Let $\cK$ be fine and let $Z\subseteq M^r_\cK$ be an irreducible closed
subvariety that is Hodge-generic.  If the CM points of $Z$ whose CM fields are
inseparable over $F$ are Zariski dense in $Z$, then $Z$ is an irreducible
component of $M^r_\cK$.
\end{theorem}

\begin{proof}
Every CM point is defined over $\overline F$, since it is the image
under $\iota_b$ over its CM field of a point on a zero-dimensional
rank-one modular variety, as in Step~1 of the proof of
Proposition~\ref{prop:cm-conj}.  So $Z$, the Zariski closure of a set
$\Sigma$ of such points, is defined over a finite extension $L\subset\Ci$ of
$F$.  Indeed, $M^r_\cK$ is affine over $F$ \cite[Theorem~2.1.2]{Hub13}, and
in a closed embedding $M^r_\cK\subseteq\Aff^s_F$ the points of $\Sigma$ have
coordinates in $\overline F$.  Let $g\in\Ci[x_1,\dots,x_s]$ vanish on
$\Sigma$, and write $g=\sum_k\kappa_kg_k$ with
$g_k\in\overline F[x_1,\dots,x_s]$ and $\kappa_k\in\Ci$ linearly independent
over $\overline F$.  For $c\in\Sigma$ the values $g_k(c)$ lie in
$\overline F$, so $\sum_k\kappa_kg_k(c)=0$ gives $g_k(c)=0$ for every $k$.
Hence the ideal of $Z$, which consists of the polynomials vanishing on
$\Sigma$, is generated by its elements with coefficients in $\overline F$,
and so by finitely many of them, since $\overline F[x_1,\dots,x_s]$ is
noetherian; their coefficients generate a finite extension $L$ of $F$, and
$Z$ is defined over $L$.  Let $S$ be as in Lemma~\ref{lem:hecke-rigid}.  Write $L_s$ for
the separable closure of $F$ in $L$ and $P$ for its Galois
closure over $F$.  By Chebotarev
\cite[Theorem~3.2 and Corollary~3.3, p.~4]{ConDir}, the places of $F$
splitting completely in $P$ have Dirichlet density $1/[P:F]$,
even if the constant field increases.  There are infinitely many
such places.  Discard $\infty$ and the finitely many finite places
that lie in $S$, fail $\cK=\cK^{(v)}\times\GL_r(O_v)$ or have
$Q_v\le2$.
(The group $\cK$ contains a principal congruence subgroup of some level
$I$, so for $v\nmid I$ it contains $\GL_r(O_v)$, placed at $v$; its image
at $v$ is a compact subgroup of $\GL_r(F_v)$ containing the maximal compact
subgroup $\GL_r(O_v)$, hence equal to it, and therefore
$\cK=\cK^{(v)}\times\GL_r(O_v)$.)  Fix
a finite place $v$ that splits completely and avoids these.

Let $x\in Z$ be a CM point with inseparable CM field $E$ and lattice
$\Lambda\subset E$.  By Lemma~\ref{lem:insep-local} the hypothesis of
Lemma~\ref{lem:displacement} holds at $v$, which gives
$a\in(E\otimes_FF_v)^\times$ of non-central type relative to $\Lambda_v$ with
entries in $[-1,r-1]$; the type of $a^{-1}$ is its $*$, with entries in
$[-(r-1),1]$.  By Proposition~\ref{prop:cm-conj} there are $\sigma$ fixing $L$
and $d\in\mathsf D_r$ with $\sigma(x)\in T_{v,d}(x)$.  Since $Z$ is defined over
$L$, $\sigma(x)\in Z$, and by Theorem~\ref{thm:MI}\,(i), $x\in
T_{v,d^*}(\sigma(x))\subseteq T_{v,d^*}(Z)$.  Thus every such $x$ lies in
\[
  \bigcup_{d\in\mathsf D_r}\bigl(Z\cap T_{v,d}(Z)\bigr),
\]
a finite union of closed subsets of $Z$, because $\mathsf D_r$ is finite and
does not depend on $x$.  Since these points are dense in the irreducible $Z$,
we get $Z\subseteq T_{v,d}(Z)$ for some $d\in\mathsf D_r$, and
Lemma~\ref{lem:hecke-rigid}\,(ii) applies.
\end{proof}

No class-number lower bound, discriminant estimate or uniform openness over
the varying CM points enters this argument.

\begin{theorem}[André--Oort, inseparable CM fields allowed]
\label{thm:ao}
Let $F$ be a global function field with finite field of constants, $\infty$ a
place of $F$, $r\ge1$ and $\cK\subseteq\GL_r(\Af)$ compact open.  The Zariski
closure of any set of CM points of $M^r_\cK$ is a finite union of special
subvarieties; the CM fields of the points, and the extensions $F'/F$ defining
the special subvarieties, may be inseparable over $F$.
\end{theorem}

\begin{proof}
Each irreducible component $Z$ of the Zariski closure of a set $\Sigma$ of CM
points contains $Z\cap\Sigma$ as a dense subset, so it suffices to show that an
irreducible $Z$ with a dense set of CM points is special.

We may assume that $\cK$ is fine.  Indeed, let $\cK'\subseteq\cK$ be fine of
finite index and let $\varpi\colon M^r_{\cK'}\to M^r_\cK$ be the projection,
which is finite and surjective, maps CM points to CM points and special
subvarieties to special subvarieties, and whose inverse image of a CM point
consists of CM points.  (On $\Ci$-points $\varpi$ is $[z,h]\mapsto[z,h]$, so it preserves the
fields $E_x$.  By the formula of Theorem~\ref{thm:MI}\,(iv) and the formula
for $T_g$, for every imaginary $F'/F$ of degree $e\mid r$, every datum $b$
and every $g$ it maps $T_g(\iota_b(M_1))$ at level $\cK'$ into
$T_g(\iota_b(M_2))$ at level $\cK$, where $M_1\to M_2$ is the projection
between the corresponding levels for $F'$.  The latter is equidimensional
of dimension $r/e-1$ (see the paragraph after Definition~\ref{def:special}),
so $\varpi$, being finite, maps each irreducible component of the former
onto a closed irreducible subset of the latter of the same dimension, which
is an irreducible component of it.)  Let $\Sigma'=\varpi^{-1}(\Sigma\cap Z)$.  The
closure of $\Sigma'$ has finitely many irreducible components, and it maps
onto $Z$, because $\varpi$ is finite, hence closed, and $\Sigma\cap Z$ is
dense in $Z$; let $Z'$ be a component that dominates $Z$.  Then $\Sigma'\cap
Z'$ is dense in $Z'$, so $Z'$ is an irreducible subvariety with a dense set
of CM points, and if $Z'$ is special, so is $Z=\varpi(Z')$.

We argue by induction on $r$, for all $(F,A,\infty)$ simultaneously.  For
$r=1$ the variety $M^1_\cK$ is finite, every point is a CM point, and every
irreducible subvariety is a point, which is special.

Let $r>1$.  Partition the dense set of CM points of $Z$ according to whether
the CM field is separable or inseparable over $F$.  Since $Z$ is irreducible,
one of the two parts is dense.  If the separable part is dense, $Z$ is special
by Theorem~\ref{thm:HS} and the identification of special points and reflex
fields that follows it, whether or not $Z$ is Hodge-generic.  Suppose from now
on that the inseparable part is dense.  If $Z$ is Hodge-generic, it is an
irreducible component of $M^r_\cK$ by Theorem~\ref{thm:ao-hodge}, and so
special.

If $Z$ is not Hodge-generic, then $F'=E_Z$ is an imaginary extension of $F$
of degree $e>1$ dividing $r$, and it is the endomorphism field of the generic
Drinfeld module over $Z$ (the paragraph after Theorem~\ref{thm:HS}, Step~3).
By Theorem~\ref{thm:MI}\,(iv) there are an $\Af$-linear isomorphism
$b\colon\Af^r\to(\Af^{F'})^{r/e}$ and an irreducible subvariety $Z'$ of
$M'=M^{r/e}_{F',\cK'_b}$ with $\iota_b(Z')=Z$, in which the points lying over
the CM points of $Z$ are CM points and are dense; no finer level is needed.
The field $F'$ is a global function field with finite field of constants,
$\infty$ has a unique place $\infty'$ above it, and the integral closure $A'$
of $A$ in $F'$ is the ring of elements of $F'$ regular away from $\infty'$;
this holds whether or not $F'/F$ is separable.  By the induction hypothesis
for $(F',A',\infty')$, rank $r/e<r$ and level $\cK'_b$, $Z'$ is special.
Separability of the CM fields is now measured over $F'$, and
Theorem~\ref{thm:HS} is used over $F'$.

It remains to see that $Z=\iota_b(Z')$ is special.  By
Definition~\ref{def:special} and the remark after it, $Z'$ is an irreducible
component of $\iota'(M'')$ for an inclusion morphism
$\iota'=\iota_{b'}\colon M''=M^{r''}_{F'',\cK''}\to M'$, where $F''/F'$ is an
imaginary extension, $b'\colon(\Af^{F'})^{r/e}\to(\Af^{F''})^{r''}$ is an
$\Af^{F'}$-linear isomorphism, and
$\cK''=b'\cK'_bb'^{-1}\cap\GL_{r''}(\Af^{F''})$.  The extension $F''/F$ is
imaginary of degree $r/r''$, and the map $b''=b'\circ b$ is $\Af$-linear.
Moreover $\cK''=b''\cK b''^{-1}\cap\GL_{r''}(\Af^{F''})$: the inclusion
$\subseteq$ holds because $\cK'_b\subseteq b\cK b^{-1}$, and for $g$ on the
right, $b'^{-1}gb'$ lies in $b\cK b^{-1}$ and is $\Af^{F'}$-linear, hence lies
in $\cK'_b$.  Let $\varphi\colon F^r\to F'^{r/e}$ and
$\varphi'\colon F'^{r/e}\to F''^{r''}$ be isomorphisms, $F$-linear and
$F'$-linear respectively.  Applying the formula of Theorem~\ref{thm:MI}\,(iv)
twice gives, for $[z'',h'']\in M''(\Ci)$,
\[
  \iota_b(\iota'([z'',h'']))=[z''\circ\varphi'\circ\varphi,\
  (\varphi'\circ\varphi)^{-1}\circ h''\circ b''].
\]
This is the image of $[z'',h'']$ under the inclusion morphism attached to
$(F'',b'')$, whose source is $M''$
\cite[Proposition~3.2.7 and (3.2.6), p.~24]{Hub13}.
So $\iota_b(\iota'(M''))$ is the image of
that inclusion morphism, which is equidimensional of dimension $r''-1$.  The
set $Z=\iota_b(Z')$ is a closed irreducible subset of it, of dimension
$\dim Z'=r''-1$.  Hence $Z$ is an irreducible component of it, and so $Z$ is
special.
\end{proof}

\begin{remark*}
Theorem~\ref{thm:ao} applies to sets of CM points with inseparable CM fields,
Zariski dense in subvarieties of dimension at least two, to which neither
\cite[Theorems~3.7 and~3.8]{Bre12} nor Theorem~\ref{thm:HS} applies.  Suppose
that $p\ge5$, let $r=p$, and let $\cK\subseteq\GL_r(\widehat A)$ be compact
open, as in \cite{Bre12}; then each point $x$ of $M^r_\cK$ has a Drinfeld
module $\phi_x$, determined by $x$ up to isomorphism \cite[\S2.4]{Bre12}.  Let
$E=F^{1/p}\subset\Ci$.  Then $[E:F]=[F:F^p]=p$, and $E$ is imaginary because
$E\otimes_FF_\infty$ is a field (Section~\ref{subsec:ao-setting}).  Let $B$ be
the integral closure of $A$ in $E$; as in the proof of Theorem~\ref{thm:CM},
it is an $A$-lattice of rank $p$ in $\Ci$.  For $y\in B$ the element $y^p$ of
$F$ is integral over $A$, so $y^p\in A$.  Hence the residue field of every
prime of $B$ above a nonzero prime $\mathfrak p$ of $A$ is purely inseparable
over the finite field $A/\mathfrak p$, and so equal to it.  Thus condition~1
of \cite[Theorem~3.7]{Bre12} (see \cite[Definition~3.6]{Bre12}) holds for
every $\mathfrak p$ at every CM point with CM field $E$, and only condition~2,
on the conductor, can fail.

Since $B\cap F=A$, the module $B/A$ is torsion-free, hence projective, and
$B=A\oplus P$ with $P$ projective of rank $p-1\ge1$.  So
$\mathfrak aB\cap A=\mathfrak a$ for every ideal $\mathfrak a$ of $A$.  For a
nonzero ideal $\mathfrak f$ of $A$ the ring
$\cO=A+\mathfrak fB=A\oplus\mathfrak fP$ is an $A$-lattice of rank $p$.  By
Theorem~\ref{thm:U} its Drinfeld module $\phi$ has
$\End(\phi)=\{c\in\Ci:c\cO\subseteq\cO\}=\cO$, and its CM field is $F\cO=E$.
The conductor $\{y\in B:yB\subseteq\cO\}$ of $\cO$ \cite[\S2.5]{Bre12} is
$\mathfrak fB$.  Indeed, $\mathfrak fB\subseteq\cO$.  Conversely, if
$yB\subseteq\cO$, then $y\in\cO$, so $y=a+w$ with $a\in A$ and
$w\in\mathfrak fB$; then $aB\subseteq\cO$, so $a$ annihilates
$B/\cO\cong P/\mathfrak fP$, and $a\in\mathfrak f$ because $P$ is projective
of positive rank; hence $y\in\mathfrak fB$.

Let $\mathfrak p_1,\mathfrak p_2,\dots$ be the nonzero prime ideals of $A$,
put $\mathfrak f_n=(\mathfrak p_1\cdots\mathfrak p_n)^n$ and
$\cO_n=A+\mathfrak f_nB$, and let $x_n\in M^r_\cK(\Ci)$ be a point whose
Drinfeld module is that of $\cO_n$ (with any level-$\cK$ structure).  The
ideals $\mathfrak f_n$ are pairwise distinct, since $\mathfrak p_n$ divides
$\mathfrak f_n$ but not $\mathfrak f_k$ for $k<n$, and so are the conductors
$\mathfrak f_nB$, since $\mathfrak f_nB\cap A=\mathfrak f_n$; so the orders
$\End(\phi_{x_n})=\cO_n$, which depend only on $x_n$, are pairwise distinct,
and the set $\Sigma$ of the $x_n$ is infinite.  By Theorem~\ref{thm:ao} its
Zariski closure is a finite union of special subvarieties.  As $r=p$ is
prime, these are attached to extensions of degree $1$ or $p$, so by
Definition~\ref{def:special} each is a point or has dimension
$p-1=\dim M^r_\cK$ \cite[Theorem~2.1.2]{Hub13}, and in the second case it is
an irreducible component of $M^r_\cK$.  Since $\Sigma$ is infinite, its closure is not finite, so one of these
special subvarieties is an irreducible component of $M^r_\cK$, and it is
then an irreducible component $Y$ of the closure of $\Sigma$, of dimension
$p-1\ge4$, and $\Sigma\cap Y$ is dense
in $Y$, as in the proof of Theorem~\ref{thm:ao}.  For $\mathfrak p=\mathfrak p_j$ and $m\ge1$,
$\mathfrak p^m$ divides $\mathfrak f_n$, and hence the conductor
$\mathfrak f_nB$ of $\End(\phi_{x_n})$, for every $n\ge\max(j,m)$, and only
finitely many $x_n$ have $n<\max(j,m)$.  So no infinite subset of $\Sigma$ satisfies condition~2 of
\cite[Theorem~3.7]{Bre12}, for any $\mathfrak p$ and $m$; in particular
no Zariski-dense subset of $\Sigma\cap Y$ does, nor any subset of $\Sigma$
that is Zariski dense in an irreducible subvariety of positive dimension,
since such subsets are infinite.  Thus the main assertion of
\cite[Theorem~3.7]{Bre12} cannot exclude components of the closure
of $\Sigma$ of dimension between $2$ and $p-2$, which
Theorem~\ref{thm:ao} excludes.  The last sentence of \cite[Theorem~3.7]{Bre12}, on sets in one Hecke
orbit, does not apply either, with Hecke orbits read as the orbits
$T^\infty(x)$ of points under one Hecke correspondence~$T$
\cite[\S4.4]{Bre12}, as its proof requires: it is deduced from
conditions~1 and~2, using that the prime factors of the conductors along
the orbit form a finite set \cite[\S7.1, last paragraph of the proof of
Theorem~3.7]{Bre12}.  Indeed, there is a finite set $S$ of primes of $A$
such that the lattices of the points of $T^\infty(x)$, suitably scaled,
agree with that of $x$ at every prime outside $S$, and hence so do the
completions of their endomorphism rings and of their conductors.  If
$\mathfrak p_j\notin S$, the conductors $\mathfrak f_nB$ with $n\ge j$ have
pairwise distinct completions at $\mathfrak p_j$, so $T^\infty(x)$
contains at most $j$ of the points $x_n$, and no infinite subset of
$\Sigma$ lies in one such orbit.  (All the $x_n$ have CM field $E$, so the
correspondences $T_g$, $g\in\GL_r(\Af)$, taken together connect any two
of them; along this larger orbit the conductors have infinitely many prime
factors, and the deduction in \cite[\S7.1]{Bre12} does not apply.)
Moreover \cite[Theorem~3.8]{Bre12} concerns curves
and, in its last sentence, rank~$3$, while here $r=p\ge5$; and
Theorem~\ref{thm:HS} needs separable reflex fields, which for CM points
are the CM fields, while $E$ is inseparable over $F$.  (For $r=3$ the
conclusion of Theorem~\ref{thm:ao} for every set of CM points of
$M^3_\cK$ follows from \cite[Theorem~3.8]{Bre12}.)

If instead $\mathfrak f_n=(\mathfrak p_2\cdots\mathfrak p_n)^n$, the same
argument gives an infinite set $\Sigma'$ of CM points with CM field $E$ and
an irreducible component $Y'$ of its closure, of dimension $p-1$, in which
$\Sigma'\cap Y'$ is dense; and \cite[Theorem~3.7]{Bre12} applies to $Y'$ and
$\Sigma'\cap Y'$ with $\mathfrak p=\mathfrak p_1$ and $m=1$, because
$\mathfrak p_1$ does not divide $\mathfrak f_nB$: the ideal
$\mathfrak f_nB\cap A=\mathfrak f_n$ is not contained in
$\mathfrak p_1=\mathfrak p_1B\cap A$.
\end{remark*}

\section{A uniform Bogomolov theorem}
\label{sec:bog}

Throughout this section $A=\Fq[T]$, $p$ is the characteristic, and
$\phi$ is a Drinfeld $A$-module of rank $r$ with $\phi_T=\theta+g_1\tau+\cdots
+g_r\tau^r$.  Put $Q=q^r=p^a$.

\subsection{Heights}
\label{subsec:heights}

A \emph{product-formula field} is a field $K$ with a family $M_K$ of
non-archimedean absolute values $|\cdot|_v$ and weights $w_v>0$ such that for
every $b\in K^\times$ only finitely many $v$ have $|b|_v\neq1$ and
$\sum_vw_v\log|b|_v=0$.  The structure extends to every finite extension of
$K$, with normalized weights, and gives an absolute height
\[
  h(b)=\sum_vw_v\log^+|b|_v\qquad(b\in\overline K)
\]
that does not depend on the finite extension in which it is computed
\cite[1.3.12, Lemma~1.3.13 and Proposition~1.4.2]{BG06}.
For each place we fix a completion $\Om_v$ of an algebraic closure; local
computations at $v$ take place in $\Om_v$, and an expression $\sum_vw_v(\cdots)$
over finitely many algebraic elements is computed in a common finite
extension.  Examples are global function fields, and finitely generated
fields over $\Fq$ with the height attached to an ample class on a normal
projective model.  Elements of $\overline{\mathbb F}_q$ have height $0$.

In this section $K$ is a product-formula field, $\theta\in K$, $h(\theta)>0$,
and $\phi$ is defined over $\overline K$.  Since $h(\theta)>0$, $\theta$ is
transcendental over $\Fq$, so $\phi$ has generic characteristic.

\emph{Normalization.}  Choose $u\in\overline K$ with $u^{Q-1}=g_r$ and replace
$\phi$ by $u\phi u^{-1}$, that is, $x\mapsto ux$ on every coordinate.  This
preserves degrees of subvarieties, translates of algebraic subgroups,
connected $\phi$-submodules and canonical heights (Lemma~\ref{lem:height-facts}),
and makes $P:=\phi_T$ monic:
\[
  P(Z)=Z^Q+\sum_{i=0}^{r-1}c_iZ^{q^i},\qquad c_0=\theta .
\]
We assume this from now on and write $P_j$ for the $j$-fold composite.  Put
\begin{equation}
\label{eq:Hphi}
  s_v=\max\Bigl(0,\ \max_{0\le i<r,\ c_i\neq0}\frac{\log|c_i|_v}{Q-q^i}\Bigr),
  \qquad R_v=e^{s_v},\qquad H(\phi)=\sum_vw_vs_v .
\end{equation}
Two choices of $u$ differ by a root of unity, so $H(\phi)$ is well defined.
Since $\log^+|\theta|_v\le(Q-1)s_v$,
\begin{equation}
\label{eq:h-theta}
  h(\theta)\le(Q-1)H(\phi),\qquad\text{in particular } H(\phi)>0 .
\end{equation}
We write $H=H(\phi)$.  For $x\in\overline K$ and a place $v$ let
\[
  \lambda_v(x)=\lim_{j\to\infty}Q^{-j}\log^+|P_j(x)|_v,\qquad
  \hh_\phi(x)=\sum_vw_v\lambda_v(x),
\]
and for $x=(x_1,\dots,x_g)\in\Ga^g(\overline K)$ with $g\ge1$ put
$\hh_\phi(x)=\max_{1\le i\le g}\hh_\phi(x_i)$.
For $g=0$ we give the unique point $()$ of $\Ga^0$ height
$\hh_\phi(())=0$.

\begin{lemma}
\label{lem:height-facts}
The limit $\lambda_v(x)$ exists, and for $x,y\in\overline K$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item if $|x|_v>R_v$ then $|P(x)|_v=|x|_v^Q$ and $\lambda_v(x)=\log|x|_v$;
\item if $|x|_v\le\rho$ with $\rho\ge R_v$ then $|P(x)|_v\le\rho^Q$; hence
$|x|_v\le R_v$ implies $|P_j(x)|_v\le R_v^{Q^j}$ for all $j$;
\item $\lambda_v(P_j(x))=Q^j\lambda_v(x)$ and $\log^+|P_j(x)|_v\le
s_v+Q^j\lambda_v(x)$;
\item $|\log^+|x|_v-\lambda_v(x)|\le s_v$, hence $|h(x)-\hh_\phi(x)|\le H$;
\item $\lambda_v(x+y)\le\max(\lambda_v(x),\lambda_v(y))$ and $\lambda_v(\alpha x)=
\lambda_v(x)$ for $\alpha\in\Fq^\times$;
\item torsion points have $\lambda_v=0$ at every place, so $\hh_\phi$ is
invariant under translation by torsion points, on $\Ga$ and on $\Ga^g$.
\end{enumerate}
Moreover $\hh_\phi$ is unchanged by the normalization $x\mapsto ux$.
\end{lemma}

\begin{proof}
(a) For $|x|_v>R_v$ and $i<r$, $|c_ix^{q^i}|_v\le R_v^{Q-q^i}|x|_v^{q^i}<|x|_v^Q$, so the
leading term dominates; then $|P(x)|_v>R_v^Q\ge R_v$ and by induction
$\log|P_j(x)|_v=Q^j\log|x|_v$.  (b) For $i<r$,
$|c_i|_v\rho^{q^i}\le R_v^{Q-q^i}\rho^{q^i}\le\rho^Q$.  The existence of the limit
follows: if $|P_{j_0}(x)|_v>R_v$ for some $j_0$, then by (a)
$Q^{-j}\log|P_j(x)|_v$ is constant for $j\ge j_0$; otherwise $\log^+|P_j(x)|_v\le
s_v$ for all $j$ and the limit is $0$.  (c) The first assertion is immediate;
for the second, either $|P_j(x)|_v>R_v$ and (a) applies, or the left side is at
most $s_v$.  (d) If $|x|_v>R_v$ both sides agree by (a); otherwise both
$\log^+|x|_v$ and, by (b), $\lambda_v(x)$ lie in $[0,s_v]$.  Summing over $v$ gives
the height comparison.  (e) $P_j$ is $\Fq$-linear.  (f) A torsion point has a
finite forward orbit under $P$, hence bounded $|P_j(x)|_v$.  Translation
invariance follows from (e) applied to $x+t$ and $(x+t)-t$.  Finally, if
$\phi'=u\phi u^{-1}$ then $\phi'_{T^j}(ux)=u\phi_{T^j}(x)$, and the term
$\log|u|_v$ disappears in the limit.
\end{proof}

\emph{Root bound.}  If $y\in\overline K$ is a root of
$a_nY^n+\cdots+a_0$ with $a_n\neq0$, then at every place
$|y|_v\le\max_{i<n}|a_i/a_n|_v^{1/(n-i)}$, so
$\log^+|y|_v\le\log\max_i|a_i|_v-\log|a_n|_v$; summing with the product
formula gives $h(y)\le h([a_0:\cdots:a_n])$, where
$h([a_0:\cdots:a_n])=\sum_vw_v\log\max_i|a_i|_v$ is the height of a point of
projective space.  We refer to this as the root bound.

For a subvariety $X\subseteq\Ga^g$ and $\eta\ge0$ put
\[
  S_\eta(X)=\{x\in X(\overline K):\ \hh_\phi(x)\le\eta\}.
\]

\subsection{Statement}

\begin{theorem}[Uniform Bogomolov]
\label{thm:bog}
Fix $q$, $r$, $g$ and $\Delta$.  There are $\varepsilon_0>0$ and $N_0$,
depending only on $q,r,g,\Delta$, with the following property.  Let $K$ be a
product-formula field, $\theta\in K$ with $h(\theta)>0$, and $\phi$ a Drinfeld
$\Fq[T]$-module of rank $r$ over $\overline K$ with $\phi_T'(0)=\theta$.  For every
geometrically irreducible subvariety $X\subseteq\Ga^g$ over $\overline K$ of
degree at most $\Delta$,
\[
  \overline{S_{\varepsilon_0H(\phi)}(X)}=\bigcup_{\nu=1}^m(z_\nu+V_\nu),
  \qquad\sum_{\nu=1}^m\deg V_\nu\le N_0,
\]
where each $V_\nu$ is a connected $\phi$-submodule of $\Ga^g$ (possibly zero,
of degree $1$), each $z_\nu+V_\nu$ is contained in $X$, and each $z_\nu$ lies in
$S_{\varepsilon_0H(\phi)}(X)$.
\end{theorem}

\begin{corollary}[Absolute threshold]
\label{cor:bog-absolute}
In the situation of Theorem~\ref{thm:bog}, assume $h(\theta)=1$.  Then the
same conclusion holds with the threshold $\varepsilon_0H(\phi)$ replaced by
$\varepsilon_0/(Q-1)$, with the same $N_0$.
\end{corollary}

\begin{corollary}
\label{cor:bog-consequences}
In the situation of Theorem~\ref{thm:bog}, put $S=S_{\varepsilon_0H(\phi)}(X)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $X$ is not a translate of a connected $\phi$-submodule by any point,
$S$ is not Zariski dense in $X$.
\item Let $X^{\rm free}$ be the complement in $X$ of the union of all $z+V\subseteq
X$ with $V$ a connected $\phi$-submodule of positive dimension and $z$
arbitrary.  Then $\#(S\cap X^{\rm free})\le N_0$.
\end{enumerate}
\end{corollary}

\begin{example}[Torsion translates do not suffice]
\label{ex:translate}
Let $K=\Fq(T)$ with its usual height, $\theta=T$, and $\phi_T=TZ+Z^Q$.  The
point $a=T^2$ satisfies $\deg_TP_j(a)=2Q^j$, so $\hh_\phi(a)=2$ and $a$ is not
torsion.  Choose $b_n$ with $P_n(b_n)=a$; then $\hh_\phi(b_n)=2Q^{-n}$.  The
line $X_n=\{b_n\}\times\Ga\subseteq\Ga^2$ has degree one and contains no torsion
point, so it is not a torsion translate of a connected submodule, but it
contains the Zariski-dense set $\{(b_n,t):t\in\phi_{\rm tor}\}$ of points of
height $2Q^{-n}$.  Hence for every $\varepsilon>0$ some $X_n$ of degree one,
not a torsion translate, has a Zariski-dense set of points of height at most
$\varepsilon$.  The module is fixed.
\end{example}

\begin{example}[Contained submodules must be removed for counting]
\label{ex:count}
The hypersurface $X=\{(x,y,z):z=x^{p+1}\}\subseteq\Ga^3$ is irreducible of
degree $p+1$ and contains the origin, but it is not a subgroup, since
$(x+x')^{p+1}-x^{p+1}-x'^{p+1}=x^px'+xx'^p\neq0$.  It contains the connected
$\phi$-submodule $\{0\}\times\Ga\times\{0\}$ and hence infinitely many torsion
points.  So no bound on $\#S_\eta(X)$ can hold for all varieties that are not
translates of submodules; Corollary~\ref{cor:bog-consequences}\,(ii) counts
only points off the contained translates.
\end{example}

\begin{corollary}[Fixed module]
\label{cor:fixed}
Assume moreover that $K$ has the Northcott property: for all $d$ and $B$ the
set of $x\in\overline K$ with $[K(x):K]\le d$ and $h(x)\le B$ is finite.  Fix
$\phi$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $X=x_0+V$ with $V$ a connected $\phi$-submodule and $X$ contains no
torsion point, then $\inf_{x\in X}\hh_\phi(x)>0$.
\item If $X\subseteq\Ga^g$ is irreducible and not a torsion translate of a
connected $\phi$-submodule, there is $\eta>0$ with $S_\eta(X)$ not Zariski dense
in $X$.
\item If $X\subseteq\Ga^g$ is irreducible of degree at most $\Delta$, there
is $\eta>0$ such that
\[
  \overline{S_\eta(X)}=\bigcup_{i=1}^k(t_i+V_i),\qquad\sum_{i=1}^k\deg V_i\le N_0,
\]
with each $t_i$ a torsion point, each $V_i$ a connected $\phi$-submodule
(possibly zero), and $N_0$ the constant of Theorem~\ref{thm:bog} for
$q,r,g,\Delta$.
\end{enumerate}
\end{corollary}

\subsection{Reduction to one uniform cut}

Call $X\subseteq\Ga^g$ an \emph{additive coset} if it is a translate of a
connected algebraic subgroup, and a \emph{$\phi$-coset} if it is a translate of
a connected $\phi$-submodule; the translating point is arbitrary.

\begin{proposition}[One uniform cut]
\label{prop:cut}
For fixed $q,r,g,\Delta$ there are $\delta>0$ and an integer $B$ such that for
every $K$, $\phi$ as in Theorem~\ref{thm:bog} and every irreducible
$X\subseteq\Ga^g$ of degree at most $\Delta$ that is not a $\phi$-coset,
\[
  \{x\in X:\ \hh_\phi(x)\le\delta H(\phi)\}\subseteq\{F=0\}
\]
for a polynomial $F$ of degree at most $B$ that does not vanish identically
on $X$.
\end{proposition}

The proposition follows from Proposition~\ref{prop:nonadditive} (for $X$ not
an additive coset) and Proposition~\ref{prop:additive} (for an additive coset
that is not a $\phi$-coset), taking the minimum of the two $\delta$ and the
maximum of the two $B$.  Both are proved by contradiction.  If one of them
fails, there are, for $\nu=1,2,\dots$, product-formula fields $K_\nu$, modules
$\phi_\nu$ of rank $r$, with $H_\nu=H(\phi_\nu)$, and irreducible $X_\nu$ of
degree at most $\Delta$ in the relevant class, such that
\begin{equation}
\label{eq:Snu}
  S_\nu=\{x\in X_\nu:\ \hh_{\phi_\nu}(x)\le H_\nu/\nu\}
\end{equation}
is \emph{bounded-degree generic}: every polynomial of degree at most $\nu$ that
vanishes on $S_\nu$ vanishes on $X_\nu$.  We fix such a sequence; passing to
subsequences, we keep fixed any finitely many discrete invariants
($\dim X_\nu$, degrees of auxiliary equations) that take finitely many values.
A sequence of elements $x_\nu\in\overline{K_\nu}$ is \emph{small} if
$\hh_{\phi_\nu}(x_\nu)=o(H_\nu)$ and \emph{bounded} if $h(x_\nu)=O(H_\nu)$; all
implied constants depend only on $q,r,g,\Delta$ and on finitely many auxiliary
integers fixed in advance, never on $\nu$.

\subsection{Inverse images of discs}

Fix a place $v$ with $s=s_v>0$ and drop $v$ from the notation.  Let
\[
  f(t)=\max_{0\le i\le r}\bigl(\log|c_i|+q^it\bigr)\qquad(c_r=1,\ c_i\neq0),
\]
an increasing piecewise-linear bijection of $\mathbb R$ with slopes in
$[1,Q]$, and put $t_n=f^{-n}(s)$.  For $n\ge0$ let
\[
  E_n=\{z\in\Om_v:\ |P_n(z)|\le R\},\qquad W_n=\ker P_n .
\]
Since $P_n'=\theta^n\neq0$, $W_n$ is an $\Fq$-vector space with $Q^n$ elements.

\begin{lemma}
\label{lem:discs}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The supremum of $|P_j|$ on the closed disc $\overline D(0,e^t)$ is
$e^{f^{\circ j}(t)}$.
\item $E_n=\bigcup_{w\in W_n}\overline D(w,e^{t_n})$.  The distinct discs in this
union are the cosets of $\overline D(0,e^{t_n})$ in the group $E_n$; let $M_n$ be
their number.  Then $q^n\le M_n\le Q^n$, and the quotient
$G_n=E_n/\overline D(0,e^{t_n})$ is an $\Fq$-vector space of order $M_n$.
\item If $z\notin E_n$ then $\lambda(z)>Q^{-n}s$.
\item $t_2\le-s/Q$.
\item $s=t_0>t_1>t_2>\cdots$, and $f(s)=Qs$.
\end{enumerate}
\end{lemma}

\begin{proof}
(e) Let $i_0<r$ attain the maximum in the definition of $s$.  Then $f(s)=Qs$,
since every term is at most $(Q-q^i)s+q^is$ and the term $i=r$ equals $Qs$.
Since $Qs>s$, $t_1<t_0$, and inductively $t_{n+1}=f^{-1}(t_n)<f^{-1}(t_{n-1})=t_n$.

(a) The supremum of a polynomial on a closed disc over the algebraically
closed complete field $\Om_v$ is its Gauss norm, and a polynomial maps a closed
disc onto a closed disc; for $P$ the Gauss norm on $\overline D(0,e^t)$ is
$e^{f(t)}$, and induction gives the claim.

(b) Since $P_n$ is monic with simple roots $W_n$, and $P_n(Z+w)=P_n(Z)$ for
$w\in W_n$, for $z\in\Om_v$ and a nearest root $w$ we have
$|P_n(z)|=\prod_{w'}\max(|z-w|,|w-w'|)$, which is the supremum of $|P_n|$ on
$\overline D(0,|z-w|)$, that is $e^{f^{\circ n}(\log|z-w|)}$ by (a).  As $f$ is
increasing, $z\in E_n$ if and only if $|z-w|\le e^{t_n}$.  The discs
$\overline D(w,e^{t_n})$ are cosets of $\overline D(0,e^{t_n})$, and $E_n$ is a
group, stable under $\Fq$.  Each disc contains $Q^n/M_n$ roots, and this
number is the right derivative of $t\mapsto f^{\circ n}(t)=\sum_{w'}\max(t,\log|w'|)$
at $t_n$.  By the chain rule it is the product of the right derivatives of
$f$ at $t_n,\dots,t_1$, all of which are $<s$ by (e).  For $t<s$,
$\log|c_{i_0}|+q^{i_0}t-Qt=(Q-q^{i_0})(s-t)>0$, so the term of slope $Q$ is not
maximal just to the right of $t$ and the right derivative is at most $q^{r-1}$.
Hence $Q^n/M_n\le q^{(r-1)n}$ and $M_n\ge q^n$; trivially $M_n\le Q^n$.

(c) If $|P_n(z)|>R$, then by Lemma~\ref{lem:height-facts}(a),(c)
$Q^n\lambda(z)=\lambda(P_n(z))=\log|P_n(z)|>s$.

(d) $f(0)\ge\log|c_{i_0}|=(Q-q^{i_0})s\ge s$, so $t_1\le0$.  Since $f(t_2)=t_1\le0<
f(0)$, $t_2<0$, and since $f$ has slopes at most $Q$,
$f(0)-f(t_2)\le-Qt_2$; the left side is at least $s-t_1\ge s$.
\end{proof}

\subsection{Tate division on one cell}

For $N\ge1$ put $D=Q^N$, and for $0\le j<D$ with base-$Q$ digits
$j=\sum_{\ell<N}e_\ell Q^\ell$ put
\begin{equation}
\label{eq:digit}
  U_j(Z)=\prod_{\ell=0}^{N-1}P_\ell(Z)^{e_\ell}.
\end{equation}
These are monic of degrees $0,1,\dots,D-1$, a triangular basis of the
polynomials of degree $<D$ with respect to the monomials, with determinant
one.  By Lemma~\ref{lem:height-facts}(c), at every place
\begin{equation}
\label{eq:Uj-bound}
  \log|U_j(z)|\le(Q-1)Ns+D\lambda(z).
\end{equation}

\begin{lemma}
\label{lem:tate}
Fix a place with $s>0$, an integer $n\ge1$ and $0<\eta<1$.  Let $b\ge1$ with
$Q^{-b}\le\eta/8$, let $N\ge n+b$ with $Q^{n+b}\le(\eta/2)Q^N$, and put
$\kappa=\eta/(4Q^n)$.  For every component disc $B$ of $E_n$ there is an
integer $m_B\le(1+\eta)D/M_n$ and, for each $j<D$, a polynomial $R_{j,B}$ of
degree $<m_B$ such that
\[
  |U_j(z)-R_{j,B}(z)|\le\exp\bigl(((Q-1)N-\kappa D)s\bigr)
  \qquad(z\in B\cap E_N).
\]
The conditions on $b$ and $N$ depend only on $n$, $\eta$ and $Q$.
\end{lemma}

\begin{proof}
For $\ell<n$, $|P_\ell|\le R$ on $B\subseteq E_n\subseteq E_\ell$, and for $\ell\ge
n$ the supremum of $|P_\ell|$ on $B$ is $R^{Q^{\ell-n}}$, because $P_n$ maps $B$
onto $\overline D(0,R)$ and $f^{\circ(\ell-n)}(s)=Q^{\ell-n}s$.  Hence
\begin{equation}
\label{eq:Uj-on-B}
  \log\|U_j\|_B\le\bigl((Q-1)n+Q^{N-n}-1\bigr)s .
\end{equation}
Let $L_B=\prod_{\alpha\in W_{n+b}\cap B}(Z-\alpha)$; translation by $W_n$ permutes
the components of $E_n$, so $\deg L_B=Q^{n+b}/M_n$.  The factors $Z-\alpha$ with
$\alpha\in W_{n+b}\setminus B$ have constant absolute value on $B$, so for $z\in
B\cap E_N\subseteq B\cap E_{n+b}$,
\[
  \frac{|L_B(z)|}{\|L_B\|_B}=\frac{|P_{n+b}(z)|}{\|P_{n+b}\|_B}
  \le\frac{R}{R^{Q^b}}=e^{-(Q^b-1)s}.
\]
Put $l=\lceil(1+\eta/2)Q^{N-n-b}\rceil$ and $A_B=L_B^l$.  Its degree $m_B$
satisfies $m_B\le(1+\eta/2)D/M_n+Q^{n+b}/M_n\le(1+\eta)D/M_n$.  Divide:
$U_j=A_BV_j+R_{j,B}$ with $\deg R_{j,B}<m_B$.  Since $A_B$ is monic with all
roots in $B$, long division in the normalized coordinates of $B$ gives
$\|V_j\|_B\le\|U_j\|_B/\|A_B\|_B$.  For $z\in B\cap E_N$ therefore
\[
  \log|U_j(z)-R_{j,B}(z)|\le\log\|U_j\|_B-l(Q^b-1)s .
\]
Now $l(Q^b-1)\ge(1+\eta/2)(1-Q^{-b})Q^{N-n}\ge(1+\eta/2)(1-\eta/8)Q^{N-n}\ge
(1+\eta/4)Q^{N-n}$, so by~\eqref{eq:Uj-on-B} the right side is at most
$((Q-1)n-\tfrac\eta4Q^{N-n})s\le((Q-1)N-\kappa D)s$.
\end{proof}

\subsection{Determinant arrays}

On the places with $s_v>0$ of a finite extension containing all data, define
the probability measure
\begin{equation}
\label{eq:measure}
  \mathfrak m(v)=\frac{w_vs_v}{H}.
\end{equation}

\begin{lemma}[Finite-level discrepancy]
\label{lem:discrepancy}
Let $k\ge1$, $n\ge1$, $0<\eta<1$, and let $N$, $\kappa$ be as in
Lemma~\ref{lem:tate}; put $D=Q^N$.  Let $z_1,\dots,z_{D^k}\in\overline K^k$ be such
that the matrix of values of the monomials $Z^e$, $0\le e_i<D$, at these points
is invertible, and put $\sigma=D^{-k}\sum_u\sum_{i=1}^k\hh_\phi(z_{u,i})$.  For a
place $v$ with $s_v>0$ and a product $B=B_1\times\cdots\times B_k$ of component
discs of $E_{n,v}$ let $\rho_v(B)$ be the fraction of $u$ with $z_u\in B$.  Then
\[
  \int\max_B\Bigl(\rho_v(B)-\frac{(1+\eta)^k}{M_{n,v}^k}\Bigr)_+\,d\mathfrak m(v)
  \le\frac{k(Q-1)N}{\kappa D}+\frac{\sigma}{\kappa H}+\frac{Q^N\sigma}{H}.
\]
\end{lemma}

\begin{proof}
Let $\Det$ be the determinant of the matrix of the functions
$U_{\mathbf j}(\mathbf Z)=\prod_iU_{j_i}(Z_i)$, $0\le j_i<D$, at the $D^k$
points; it equals the monomial determinant, so $\Det\neq0$.  Fix a place $v$
with $s=s_v>0$ and a box $B$, and let $t$ be the number of rows with $z_u\in
B\cap E_{N}^k$.  For such a row, replace each factor $U_{j_i}(z_{u,i})$ by
$R_{j_i,B_i}(z_{u,i})$ from Lemma~\ref{lem:tate}.  The approximating rows lie in
a space of dimension at most $b_*=\prod_im_{B_i}\le((1+\eta)D/M_n)^k$, namely
the span of the coefficient vectors of the products of remainders.  By
\eqref{eq:Uj-bound} and Lemma~\ref{lem:tate}, using
$|R_{j,B}(z)|\le\max(|U_j(z)|,|U_j(z)-R_{j,B}(z)|)$ and the ultrametric
inequality, each entry of an
approximating row has absolute value at most
$\exp(k(Q-1)Ns+D\sum_i\lambda(z_{u,i}))$, and each entry of the difference row at
most $\exp(k(Q-1)Ns+D\sum_i\lambda(z_{u,i})-\kappa Ds)$.  Expanding the determinant
multilinearly in these $t$ rows, every non-zero term uses at least $(t-b_*)_+$
difference rows, so
\[
  \log|\Det|_v\le D^kk(Q-1)Ns+D\sum_{u,i}\lambda_v(z_{u,i})-\kappa Ds\,(t-b_*)_+ .
\]
At every other place the same bound without the last term holds, by
\eqref{eq:Uj-bound}.  Multiplying by $w_v$, summing with the product formula
and dividing by $\kappa D^{k+1}H$ gives
\[
  \int\max_B\Bigl(\frac{t_v(B)}{D^k}-\frac{b_*}{D^k}\Bigr)_+\,d\mathfrak m(v)
  \le\frac{k(Q-1)N}{\kappa D}+\frac{\sigma}{\kappa H}.
\]
Finally, by Lemma~\ref{lem:discs}(c), the fraction of rows not in $E_{N,v}^k$ is
at most $D^{-k}\sum_{u,i}\mathbf 1[\lambda_v(z_{u,i})>Q^{-N}s_v]$, whose
$\mathfrak m$-integral is at most $Q^N\sigma/H$.
\end{proof}

\subsection{A grid bound}

We use the affine degree bounds of Heintz \cite{Hei83} in the form
given by Pardo and Sebastián \cite[arXiv:2012.15296v2, Definition~3,
Propositions~2.9(vi) and~2.12, and Theorem~2.14, pp.~11--12]{PS21}.
Degree is summed over the irreducible components.  If an irreducible
affine variety $Y$ of degree $D_Y$ is not contained in the zero set
of a polynomial $F$ of degree $B_F$, the components of $Y\cap\{F=0\}$
have smaller dimension and their degrees sum to at most $D_YB_F$.
The Zariski closure of the image of an affine variety under a linear
map has degree at most that of the variety.  In both applications the input varieties are closed.

\begin{lemma}
\label{lem:hilbert}
For an irreducible $X\subseteq\Aff^g$ of dimension $d$ and degree at most
$\Delta$ and every $L\ge0$, the space $\overline K[X]_{\le L}$ of restrictions to $X$
of polynomials of degree at most $L$ has dimension at most
$C_1(g,\Delta)(L+1)^d$.
\end{lemma}

\begin{proof}
Choose coordinates $u_1,\dots,u_d$ algebraically independent on $X$.  For each
other coordinate $y_j$, the closure of the projection of $X$ to $(u,y_j)$ is
an irreducible hypersurface of degree at most $\Delta$, with equation
$\sum_{i\le e_j}a_{ji}(u)y_j^i$, $e_j\le\Delta$, $a_{je_j}\neq0$.  Let
$c=\prod_ja_{je_j}^L$, of degree at most $g\Delta L$.  Multiplying a monomial of
degree at most $L$ by $c$ and reducing each power $y_j^\beta$, $\beta\ge e_j$, with
the equation of $y_j$ (each reduction uses one factor $a_{je_j}$ and adds at
most $\Delta$ to the degree in $u$) expresses it on $X$ as a combination of
$u^\gamma\prod_jy_j^{b_j}$ with $b_j<e_j$ and $|\gamma|\le(1+2g\Delta)L$.
Multiplication by $c$ is injective on $\overline K[X]$, so the dimension is at most
$\Delta^{g}\binom{(1+2g\Delta)L+d}{d}$.
\end{proof}

\begin{lemma}[Ultrametric grid]
\label{lem:grid}
Let $X\subseteq\Aff^g$ be irreducible of dimension $d$ and degree at most
$\Delta$, let $v$ be a place with $s_v>0$ and $n\ge1$, and consider the boxes
$B_1\times\cdots\times B_g$ with each $B_i$ a component disc of $E_{n,v}$.  At most
$C_0(g,\Delta)M_{n,v}^d$ of them meet $X(\Om_v)$, where
$C_0=C_1(g,\Delta)g^d$.
\end{lemma}

\begin{proof}
Write $M=M_{n,v}$ and let $a$ run over representatives of the $M$ discs.  Put
$L_a(Z)=\prod_{b\neq a}(Z-b)/(a-b)$.  Since the discs are cosets of a subgroup,
$\prod_{b\neq a}|a-b|$ does not depend on $a$.  On the disc of $a$ each factor is
$1+(z-a)/(a-b)$ with $|(z-a)/(a-b)|<1$, so $L_a\equiv1$ modulo the maximal ideal;
on the disc of $a'\neq a$ one finds $|L_a(z)|=|z-a'|/|a-a'|<1$.  Choose a point
of $X$ in each box meeting $X$.  The matrix of the values of the functions
$\prod_iL_{a_i}(Z_i)$, one for each such box $(a_1,\dots,a_g)$, at these points is
congruent to the identity modulo the maximal ideal, hence invertible.  So the
restrictions of these functions to $X$ are linearly independent, and they
have degree at most $g(M-1)$.  They lie in $\Om_v[X]_{\le g(M-1)}$, whose
dimension over $\Om_v$ equals that of $\overline K[X]_{\le g(M-1)}$ over
$\overline K$, because $X$ is defined over $\overline K$ and extending scalars
preserves dimensions; so Lemma~\ref{lem:hilbert} bounds their number by
$C_1(g(M-1)+1)^d\le C_1g^dM^d$.
\end{proof}

\subsection{Varieties that are not additive cosets}

\begin{proposition}
\label{prop:nonadditive}
For fixed $q,r,g,\Delta$ there are $\delta_1>0$ and $B_1$ such that for all $K$,
$\phi$ as in Theorem~\ref{thm:bog} and every irreducible $X\subseteq\Ga^g$ of degree
at most $\Delta$ that is not an additive coset, the points of $X$ with
$\hh_\phi\le\delta_1H(\phi)$ lie in $\{F=0\}$ for some $F$ of degree at most $B_1$
not vanishing identically on $X$.
\end{proposition}

\begin{proof}
Suppose not, and take a sequence as in~\eqref{eq:Snu} with $X_\nu$ not an
additive coset; pass to a subsequence with $d=\dim X_\nu$ and
$k=\dim\overline{X_\nu-X_\nu}$ fixed.

\emph{The dimension jump.}  For $x\in X_\nu$, $X_\nu-x$ is an irreducible closed
subset of $Y_\nu=\overline{X_\nu-X_\nu}$ of dimension $d$.  If $k=d$, all of them
equal $Y_\nu$, so $X_\nu-x_0$ is closed under differences and is a subgroup,
which is excluded.  Hence $k\ge d+1$.  Choose $k$ coordinates algebraically
independent on $Y_\nu$, with projection $\pi\colon Y_\nu\to\Aff^k$; the map
$\delta(x,x')=\pi(x-x')$ from $X_\nu\times X_\nu$ to $\Aff^k$ is dominant.

\emph{Constants.}  Let $C=C_0(g,\Delta)$ and fix $n$ with $q^n\ge4C\cdot2^g$.  Take
$\eta=1/2$, so $\kappa=1/(8Q^n)$, and put $A_*=1/(CQ^{ng})$.  Fix $N$ satisfying
Lemma~\ref{lem:tate} and $g(Q-1)N/(\kappa Q^N)<A_*/4$; put $D=Q^N$,
$\mu=D^k$ and $L_0=k(D-1)$.  None of these depends on $\nu$.

\emph{Sampling.}  Let $h_0=\dim\overline K_\nu[X_\nu]_{\le L_0}$, which is bounded by
Lemma~\ref{lem:hilbert}.  We choose finite sets $A_\nu\subseteq S_\nu$ with
$|A_\nu|\to\infty$ such that every polynomial of degree at most $L_0$ that is not
identically zero on $X_\nu$ vanishes at no more than $h_0-1$ points of $A_\nu$.
Choose points one at a time so that any $h_0$ of their evaluation functionals on
$\overline K_\nu[X_\nu]_{\le L_0}$ are linearly independent.  At each step the
excluded points lie in the union of finitely many hypersurfaces
$\{f_W=0\}$, one for each span $W$ of $h_0-1$ earlier functionals, where
$f_W\neq0$ in $\overline K_\nu[X_\nu]_{\le L_0}$ is annihilated by $W$.  While
fewer than $h_0-1$ points have been chosen, the new point is required in the
same way to avoid $\{f_W=0\}$ for one non-zero $f_W$ annihilated by the span
$W$ of each subset of the earlier functionals, so that every set of at most
$h_0$ chosen functionals is linearly independent.  For a target
length fixed in advance the product of the $f_W$ has bounded degree and is not
identically zero on $X_\nu$, so by bounded-degree genericity, for $\nu$ large,
$S_\nu$ contains a point outside it.  The target length can be taken to tend
to infinity slowly with $\nu$.

Choose $\mu$ independent uniform pairs $(x_u,x'_u)\in A_\nu\times A_\nu$ and put
$z_u=\delta(x_u,x'_u)$.  The monomial determinant of the $z_u$ is a function on
$X_\nu^{2\mu}$ of degree at most $L_0$ in each of the $2\mu$ points, not
identically zero because $\delta$ is dominant and the monomials are linearly
independent on $\Aff^k$.  The probability that it vanishes at a uniform point of $A_\nu^{2\mu}$ is at
most $2\mu(h_0-1)/|A_\nu|=o(1)$, by induction on the number $m$ of points:
write a non-zero function $\Phi$ on $X_\nu^m$, of degree at most $L_0$ in
each point, as $\sum_\alpha c_\alpha(y_2,\dots,y_m)e_\alpha(y_1)$ for a
basis $(e_\alpha)$ of $\overline K_\nu[X_\nu]_{\le L_0}$.  Some $c_\alpha$
is not identically zero; it vanishes with probability at most
$(m-1)(h_0-1)/|A_\nu|$, by induction, and when it does not vanish,
$\Phi(\cdot,y_2,\dots,y_m)$ is a non-zero element of
$\overline K_\nu[X_\nu]_{\le L_0}$, which vanishes at no more than $h_0-1$
points of $A_\nu$.  Moreover, by Lemma~\ref{lem:height-facts}(e),
$\hh(z_{u,i})\le2H_\nu/\nu$, so $\sigma\le2kH_\nu/\nu$.

\emph{Collisions.}  At a place $v$ with $s_v>0$ let $a_v$ be the fraction of
$A_\nu$ in $E_{n,v}^g$.  By Lemma~\ref{lem:discs}(c),
$\int(1-a_v)\,d\mathfrak m\le gQ^n/\nu$.  The points counted by $a_v$ occupy at
most $CM_{n,v}^d$ boxes (Lemma~\ref{lem:grid}), so by Cauchy--Schwarz a random
pair lies in a common box with probability at least $a_v^2/(CM_{n,v}^d)$; its
difference then lies in the zero box of $E_{n,v}^g$, and its image under $\pi$
in the zero box $0$ of $E_{n,v}^k$, because $E_{n,v}$ is a group and the boxes
are cosets.  With $\rho_v(0)$ the fraction of the $z_u$ in that box and
$A'=\int d\mathfrak m/(CM_{n,v}^d)\ge A_*$,
\[
  \mathbb E\int\rho_v(0)\,d\mathfrak m\ge A'-2gQ^n/\nu .
\]
On the other hand, by Lemma~\ref{lem:discrepancy} for the arrays with
non-vanishing determinant and the trivial bound $\rho_v\le1$ for the others,
\[
  \mathbb E\int\rho_v(0)\,d\mathfrak m\le\int\frac{(3/2)^k}{M_{n,v}^k}\,d\mathfrak m
  +\frac{A_*}4+o(1).
\]
Since $k\le g$, $k\ge d+1$ and $M_{n,v}\ge q^n\ge4C2^g$ (Lemma~\ref{lem:discs}(b)),
$(3/2)^k/M_{n,v}^k\le1/(4CM_{n,v}^d)$, so the right side is at most $A'/2+o(1)$.
This contradicts the lower bound for large $\nu$.
\end{proof}

\subsection{Additive cosets: equations and lifting of branches}

Now let $X_\nu$ in~\eqref{eq:Snu} be additive cosets that are not
$\phi_\nu$-cosets.  Choose $w_\nu\in S_\nu$ and replace $X_\nu$ by the connected
algebraic subgroup $V_\nu=X_\nu-w_\nu$; it is not a $\phi_\nu$-submodule, its
translated small points have height at most $2H_\nu/\nu$, and bounded-degree
genericity is unchanged.  Let $\tau$ denote $Z\mapsto Z^p$ in this subsection
and the next two; $\Om\{\tau\}$ is the ring of additive polynomials over an
algebraically closed field $\Om$, and $\deg_\tau$ the largest exponent of
$\tau$.

Choose $d=\dim V_\nu$ coordinates $x_1,\dots,x_d$ independent on $V_\nu$.  For each
other coordinate $y$, the projection of $V_\nu$ to $(x_1,\dots,x_d,y)$ has an
irreducible hypersurface as closure, with an equation of the form
\begin{equation}
\label{eq:additive-eq}
  \cB(y)=\sum_{i=1}^d\cA_i(x_i),
\end{equation}
where $\cB\neq0$ and $\cA_i$ are additive polynomials of degree at most $\Delta$.
Indeed, let $F$ be an irreducible equation of the projected subgroup with
$F(0)=0$; for $z$ in the subgroup, $F(X+z)$ and $F(X)$ differ by a scalar,
which comparison of homogeneous parts of top degree shows to be $1$.  Then
$F(X+Y)-F(X)-F(Y)$ has degree in $X$ below $\deg F$ and vanishes for $X$ in the
subgroup, hence is $0$; so $F$ is additive, and an additive polynomial is a sum
of univariate additive polynomials, whose exponents are powers of $p$.  The
degree bound is the projection bound above.  No separability is assumed.

\emph{The coefficients are bounded.}  Normalize the leading coefficient of
$\cB$ to $1$.  On the projected hypersurface the monomials $y^{p^i}$ and
$x_l^{p^i}$ of degree at most $\deg F$ (a discrete invariant, fixed along
the subsequence) satisfy a unique linear relation up to scalar,
namely~\eqref{eq:additive-eq}: a relation among them is an additive
polynomial of degree at most $\deg F$ vanishing on the hypersurface, hence a
scalar multiple of the irreducible equation $F$.  By bounded-degree genericity it is
computed from a matrix of their values at translated small points of corank
one, whose entries have height $O(H)$ by Lemma~\ref{lem:height-facts}(d);
bounding at each place the maximum over the boundedly many points by the
sum, the constants $C_v$ of~\eqref{eq:cramer} below can be taken with
$\sum_vw_vC_v=O(H)$.
We use the following interpolation estimate: if $\mathbf Mb=c$ is an invertible
linear system with $L$ rows and every entry of the augmented matrix has
$\log^+|\cdot|_v\le C_v$ at every place, then
\begin{equation}
\label{eq:cramer}
  h\bigl([1:b_1:\cdots:b_L]\bigr)\le L\sum_vw_vC_v ,
\end{equation}
because the homogeneous coordinates can be taken to be minors of the augmented
matrix.  Hence all coefficients of~\eqref{eq:additive-eq} have height $O(H)$.

\emph{A cheap basis.}  For $m\ge0$ write $m=au+b$ with $0\le b<a$ and put
$\cD_m(Z)=P_u(Z)^{p^b}$, monic additive of degree $p^m$.  By
Lemma~\ref{lem:height-facts}(c),
\begin{equation}
\label{eq:Dm}
  \log^+|\cD_m(x)|_v=p^b\log^+|P_u(x)|_v\le p^b\bigl(s_v+Q^u\lambda_v(x)\bigr)
  \le p^{a-1}s_v+p^m\lambda_v(x).
\end{equation}

\begin{lemma}[Lifting all branches]
\label{lem:branch}
Let~\eqref{eq:additive-eq} be one of the equations of $V_\nu$, let
$u_1,\dots,u_d$ be any small sequences and let $y$ be any sequence of solutions
of $\cB(y)=\sum_i\cA_i(u_i)$.  Then $y$ is small.
\end{lemma}

\begin{proof}
The coefficients of $\cB(Y)-\sum\cA_i(u_i)$ have height $O(H)$, so the root bound
gives $h(y)=O(H)$.  Fix $J\ge1$ and divide in $\Om\{\tau\}$: $P_J=\cS_J\cB+\cR_J$
with $\deg_\tau\cR_J<\deg_\tau\cB$.  On the hypersurface~\eqref{eq:additive-eq},
\begin{equation}
\label{eq:division-identity}
  P_J(y)=\sum_i\cS_J\cA_i(x_i)+\cR_J(y),
\end{equation}
and, with $L=\lfloor\log_p\Delta\rfloor$, which bounds $\deg_\tau\cB$ and
every $\deg_\tau\cA_i$, the right side is a linear combination
of the functions $\cD_m(x_i)$, $1\le i\le d$, $m\le aJ+L$, and $y^{p^b}$,
$b<\deg_\tau\cB$; there are $O(J+1)$ of them.  They are linearly independent on
the hypersurface: a relation would be a non-zero polynomial of $y$-degree below
$\deg\cB$ vanishing on the irreducible hypersurface, or a non-zero relation in
the independent $x_i$.  For fixed $J$ and large $\nu$, bounded-degree
genericity provides translated small points at which the matrix of these
functions is invertible, and interpolating $P_J(y)$ there recovers the
coefficients of~\eqref{eq:division-identity}.  At the chosen points the
entries have $\log^+|\cdot|_v$ at most $p^{a-1}s_v+p^{aJ+L}\lambda_v(x_i)$, at most
$\Delta\log^+|y|_v\le\Delta(s_v+\lambda_v(y))$, and at most $s_v+Q^J\lambda_v(y)$
respectively, by~\eqref{eq:Dm} and Lemma~\ref{lem:height-facts}(c),(d).  Bounding
the maximum over the finitely many points of each $\lambda_v$ by their sum, the
sum over $v$ of $w_v$ times the largest of these bounds is $O(H)+o_J(H)$, with
the $O$-constant independent of $J$, because for fixed $J$ the points are small.
By~\eqref{eq:cramer}, with $O(J+1)$ rows, the coefficient vector has height at
most $C(J+1)H+o_J(H)$ with $C$ independent of $J$.  Evaluating
\eqref{eq:division-identity} at the given $(u,y)$ and using~\eqref{eq:Dm} and
$h(y)=O(H)$ gives $h(P_J(y))\le C'(J+1)H+o_J(H)$.  By
Lemma~\ref{lem:height-facts}(c),(d),
\[
  \limsup_\nu\frac{\hh(y)}{H}\le\frac{C'(J+1)+1}{Q^J},
\]
and $J\to\infty$ gives the claim.
\end{proof}

\subsection{Operators in the skew field}
\label{subsec:skew}

Work in $\Om\{\tau\}$, $\tau c=c^p\tau$, and its skew field of fractions, realized
in Laurent series $\sum_{j\ge j_0}b_j\tau^j$; this uses that $\Om$ is perfect.  The
order $\ord_\tau$ (lowest exponent) is additive under products.  All operators
below vary with $\nu$, with bounded $\deg_\tau$ and coefficients of height
$O(H)$.

\begin{lemma}[Common multiples]
\label{lem:common}
If $C,E\neq0$ in $\Om\{\tau\}$ have bounded $\deg_\tau$ and coefficients of height
$O(H)$, there are $U,V\neq0$ with $CU=EV$, $\deg_\tau U\le\deg_\tau E$,
$\deg_\tau V\le\deg_\tau C$ and coefficients of height $O(H)$; and similarly for
left multiples.
\end{lemma}

\begin{proof}
The unknown coefficients outnumber the equations.  For right multiples the
equation for $\tau^k$ is a sum of terms $c_iu_{k-i}^{p^i}$ and $e_iv_{k-i}^{p^i}$;
taking $p^k$-th roots makes it linear in $u_j^{p^{-j}}$ and $v_j^{p^{-j}}$.  A
solution by minors has height $O(H)$, and raising back to fixed powers keeps
$O(H)$.  For left multiples the equations are already linear.  Neither member
of a non-zero solution vanishes, since degrees add.
\end{proof}

A \emph{representation} of a rational operator is $U=\cN\cD^{-1}$ with
$\cN,\cD\in\Om\{\tau\}$, $\cD\neq0$, of bounded degree and coefficients of height
$O(H)$.  It has \emph{property $\cS$} if for every sequence $t$, $\cD(t)$ small
implies $\cN(t)$ small.  For $U_i=\cB^{-1}\cA_i$ from~\eqref{eq:additive-eq},
Lemma~\ref{lem:common} gives $\cB\cN=\cA_i\cD$ (if $\cA_i=0$, take $\cN=0$ and
$\cD=1$), and the representation $\cN\cD^{-1}$
of $U_i$ has property $\cS$ by Lemma~\ref{lem:branch} with $u_i=\cD(t)$ and the
other inputs $0$.  Property $\cS$ is stable under sums, differences and
products of bounded length: if $U=\cN\cD^{-1}$, $U'=\cN'\cD'^{-1}$ and $\cD\cL=\cN'\cR$
by Lemma~\ref{lem:common} (if $\cN'=0$, then $UU'=0\cdot1^{-1}$),
then $UU'=\cN\cL(\cD'\cR)^{-1}$, and $\cD'\cR(t)$ small implies $\cN'\cR(t)=\cD\cL(t)$
small, hence $\cN\cL(t)$ small; for sums take $\cD\cL=\cD'\cL'$ by Lemma~\ref{lem:common}; then
$U+U'=(\cN\cL+\cN'\cL')(\cD\cL)^{-1}$, and if $\cD\cL(t)$ is small, so are
$\cN\cL(t)$ and $\cN'\cL'(t)$, hence their sum, by
Lemma~\ref{lem:height-facts}(e).  The operator $P$ and the
scalars of $\Fq$ have property $\cS$.

\begin{lemma}
\label{lem:non-invariant}
If every $U_i$ arising from every equation~\eqref{eq:additive-eq} of $V_\nu$
commutes with $P$ and with every $\alpha\in\Fq$, then $V_\nu$ is a
$\phi_\nu$-submodule.  Consequently there is a non-zero rational operator $\Xi$
with a representation of property $\cS$, of $\tau$-degrees at most $B_0$
depending only on $\Delta$ and $Q$, with $\ord_\tau\Xi\neq0$.
\end{lemma}

\begin{proof}
Let $L$ be $P$ or $\alpha\in\Fq^\times$, and take a common left multiple $C\cB L=E\cB$.
If $U_iL=LU_i$, then $C\cA_iL=C\cB U_iL=C\cB LU_i=E\cB U_i=E\cA_i$, so on the
hypersurface $C\bigl(\cB L(y)-\sum_i\cA_iL(x_i)\bigr)=0$.  The bracket maps the
irreducible $V_\nu$ into the finite set $\ker C$ and vanishes at $0$, so it
vanishes on $V_\nu$; that is, $L(V_\nu)$ satisfies every projected equation.  The
common zero set $Z$ of these equations is an algebraic subgroup of dimension
$d$, finite over the coordinates $x$, containing $V_\nu$, so $V_\nu=Z^\circ$, and
$\overline{L(V_\nu)+V_\nu}$, irreducible and contained in $Z$, equals $V_\nu$.  Thus
$V_\nu$ is stable under $P$ and $\Fq$, hence under $A$.

Since $V_\nu$ is not a submodule, some $U_i$ fails to commute with $P$ or with
some $\alpha$.  If $\ord_\tau U_i\neq0$ take $\Xi=U_i$; otherwise
$\ord_\tau U_i=0$, the commutator $[P,U_i]$ or $[\alpha,U_i]$ is non-zero, and
its order is positive because the terms of order zero commute.  Take $\Xi$ to
be this commutator.  These choices (the coordinate $y$, the index $i$, and
whether $\Xi$ is $U_i$, $[P,U_i]$ or $[\alpha,U_i]$ for some $\alpha\in\Fq$)
range over a finite set, so after passing to a subsequence we may make the
same choice for every $\nu$.
\end{proof}

\begin{lemma}[Quadratic growth]
\label{lem:quadratic}
For every $n\ge0$ the operators $P^i\Xi^j$, $0\le i,j\le n$, are linearly
independent over $\Fp$.
\end{lemma}

\begin{proof}
Let $c=\ord_\tau\Xi\neq0$ and let $b_j$ be the lowest coefficient of $\Xi^j$, of
order $jc$.  In a non-trivial combination $\sum\gamma_{ij}P^i\Xi^j$,
$\gamma_{ij}\in\Fp$, take the $j$ with $\gamma_{\cdot j}\neq0$ of smallest order $jc$.
The coefficient of $\tau^{jc}$ is $b_j\sum_i\gamma_{ij}\theta^i$, because $P^i$ has
order-zero coefficient $\theta^i$; it is non-zero because $\theta$ is transcendental
over $\Fp$.
\end{proof}

\emph{A common parametrization.}  Write $\Xi=\cN\cD^{-1}$.  For a fixed $n$ there
are non-zero additive polynomials $\Psi_0,\dots,\Psi_n$ with $\Psi_0$ monic,
\begin{equation}
\label{eq:Psi}
  \Xi\Psi_j=\Psi_{j+1}\ (j<n),\qquad \deg_\tau\Psi_j\le nB_0,\qquad
  \Psi_0(t)\text{ small}\Rightarrow\Psi_j(t)\text{ small for all }j,
\end{equation}
and coefficients of height $O_n(H)$.  Start with $\Psi_0=1$; given
$\Psi_0,\dots,\Psi_l$, take $\cD\cL=\Psi_l\cR$ by Lemma~\ref{lem:common}, replace
each $\Psi_j$ by $\Psi_j\cR$ and append $\cN\cL$.  Then $\Xi(\Psi_l\cR)=\cN\cD^{-1}\cD\cL
=\cN\cL$, degrees grow by at most $B_0$ per step, and the implication
in~\eqref{eq:Psi} follows from property $\cS$, because in the final list
$\Psi_j=\cD\cL\cR'$ and $\Psi_{j+1}=\cN\cL\cR'$ for the multipliers $\cL$, $\cR'$ of
the later steps.  Finally precompose all $\Psi_j$ with a scalar of height
$O_n(H)$ to make $\Psi_0$ monic.  Let
\[
  \cF_n=\Span_{\Fp}\{P^i\Psi_j:\ 0\le i,j\le n\}.
\]
Every $F\in\cF_n$ has $\deg_\tau F\le m:=n(a+B_0)$, and $\Psi_0(t)$ small implies
$F(t)$ small.  Since $P^i\Psi_j=P^i\Xi^j\Psi_0$ and $\Om\{\tau\}$ has no zero
divisors, Lemma~\ref{lem:quadratic} gives
\begin{equation}
\label{eq:dim-quadratic}
  \dim_{\Fp}\cF_n=(n+1)^2 .
\end{equation}

\subsection{Leading coefficients and a linear bound}

\begin{lemma}[Leading coefficients]
\label{lem:plateau}
Let $\Psi_0$ be monic of fixed $\tau$-degree $c_0$ with coefficients of height
$O(H)$, and $F\neq0$ of fixed $\tau$-degree $k_F$ with leading coefficient
$\beta$, such that $\Psi_0(t)$ small implies $F(t)$ small for every sequence $t$.
Then $h(\beta)=o(H)$.
\end{lemma}

\begin{proof}
Fix $J\ge0$ so large that $aJ+k_F\ge c_0$; only large $J$ are used below.
The additive polynomial $P_JF$ has degree $p^{aJ+k_F}$ and leading
coefficient $\beta^{Q^J}$.  Use the monic triangular basis $Z^{p^i}$, $i<c_0$,
and $P_u(\Psi_0(Z))^{p^b}$, $c_0+au+b\le aJ+k_F$, $0\le b<a$, of the additive
polynomials of $\tau$-degree at most $aJ+k_F$.  Choose $t_0,\dots,t_{aJ+k_F}$ with
$\Psi_0(t_l)$ $\Fp$-linearly independent torsion points (in $W_{n'}$ for some
$n'$ with $an'\ge aJ+k_F+1$, since $\dim_{\Fp}W_{n'}=an'$);
then the $t_l$ are $\Fp$-independent, and the matrix of the basis at the $t_l$
is a triangular change of an invertible Moore matrix, because a non-zero
additive polynomial of degree at most $p^{aJ+k_F}$ cannot vanish on
$p^{aJ+k_F+1}$ points.  By the root bound the $t_l$ have $\log^+|t_l|_v$ bounded by
a constant multiple of $s_v$ plus $\log^+$ of the coefficients of $\Psi_0$,
uniformly in $l$ and $J$.  The high basis columns are evaluated at torsion
points and have $\log^+|\cdot|_v\le p^{a-1}s_v$; the low columns have integrated
bound $O(H)$; and the values $P_JF(t_l)$ have $\log^+|\cdot|_v\le
s_v+Q^J\lambda_v(F(t_l))$, with $F(t_l)$ small because $\Psi_0(t_l)$ is torsion.
By~\eqref{eq:cramer} the coefficient of the top basis element, which is
$\beta^{Q^J}$, has height at most $C(J+1)H+o_J(H)$ with $C$ independent of $J$
(it may depend on $c_0$, $k_F$ and the implied constant in the heights of the
coefficients of $\Psi_0$, which are fixed).
Hence $Q^Jh(\beta)\le C(J+1)H+o_J(H)$; take $\limsup_\nu$ and then $J\to\infty$.
\end{proof}

Fix $n$, let $m=n(a+B_0)$ and $c_0=\deg_\tau\Psi_0\le nB_0$, choose an integer
$\ell_0=\ell_0(Q)$ with
\begin{equation}
\label{eq:ell0}
  Q^{m'+\ell_0}-1\ge10Q(Q-1)(2m'+\ell_0)\qquad\text{for all }m'\ge0,
\end{equation}
and put $\ell=2m+\ell_0$, $W_\ell=\ker P_\ell$ and $\cT=\Psi_0^{-1}(W_\ell)$, an
$\Fp$-space with $\dim_{\Fp}\cT\le c_0+a\ell$.  For $F\in\cF_n$ and $t\in\cT$,
$F(t)$ is small.  The set $\cF_n\times\cT$ has size bounded independently of
$\nu$, so by Lemma~\ref{lem:plateau}, applied to a violating sequence if
necessary, all leading coefficients $\beta_F$ of non-zero $F\in\cF_n$ have
height $o(H)$, uniformly over $\cF_n$.

\begin{lemma}
\label{lem:good-place}
For large $\nu$ there is a place $v$ with $s_v>0$ such that
\begin{equation}
\label{eq:good-place}
  \log|\theta|_v\ge-4(Q-1)s_v,\qquad
  \log|\beta_F|_v\ge-\frac{s_v}{4Q}\ (0\neq F\in\cF_n),\qquad
  F(t)\in E_{2,v}\ (F\in\cF_n,\ t\in\cT).
\end{equation}
\end{lemma}

\begin{proof}
For the measure~\eqref{eq:measure}, the places violating the first condition
have measure at most $h(\theta^{-1})/(4(Q-1)H)\le1/4$ by the product formula
and~\eqref{eq:h-theta}; those violating the second have measure at most
$4Q\sum_Fh(\beta_F)/H=o(1)$; and by Lemma~\ref{lem:discs}(c) those violating the
third have measure at most $Q^2\sum_{F,t}\hh(F(t))/H=o(1)$.
\end{proof}

\begin{lemma}[Injectivity at one place]
\label{lem:injective}
At a place $v$ as in Lemma~\ref{lem:good-place}, the $\Fp$-linear map
\[
  \cF_n\longrightarrow\Hom_{\Fp}(\cT,G_{2,v}),\qquad F\longmapsto\bigl(t\mapsto
  F(t)\bmod\overline D(0,e^{t_{2,v}})\bigr)
\]
is injective.
\end{lemma}

\begin{proof}
Let $0\neq F$ map to $0$; write $s=s_v$, $\delta_F=\deg F\le p^m$ and
$\delta_0=\deg\Psi_0=p^{c_0}$.  By Lemma~\ref{lem:discs}(d), $|F(t)|_v\le e^{-s/Q}$
for $t\in\cT$.  Let $G(X)=\prod_{\Psi_0(t)=X}F(t)$, the product over the roots with
multiplicity, that is $G(X)=\Res_Z(\Psi_0(Z)-X,F(Z))$.  Computing the resultant
from the roots of $F$ instead shows $\deg G=\delta_F$ and $\lc(G)=\pm\beta_F^{\delta_0}$,
also when $\Psi_0$ is inseparable.  For $x\in W_\ell$ all roots of $\Psi_0(Z)-x$ lie
in $\cT$, so $|G(x)|_v\le e^{-\delta_0s/Q}$.  Write $Q^\ell-1=\ell_1\delta_F+b$ with
$0\le b<\delta_F$.  Then $\ell_1\ge Q^\ell/\delta_F-1\ge Q^{m+\ell_0}-1\ge10Q(Q-1)\ell$ by
\eqref{eq:ell0}.  Let $U_b$ be the digit polynomial~\eqref{eq:digit} with $N=\ell$;
$|U_b(x)|_v\le e^{(Q-1)\ell s}$ for $x\in W_\ell$.  The polynomial $\mathcal J=G^{\ell_1}U_b$ has
degree $Q^\ell-1$ and leading coefficient $\pm\beta_F^{\delta_0\ell_1}$.  Since $P_\ell$ is
monic of degree $Q^\ell$ with simple roots $W_\ell$ and $P_\ell'=\theta^\ell$, Lagrange
interpolation gives $\lc(\mathcal J)=\sum_{x\in W_\ell}\mathcal J(x)/\theta^\ell$.  Hence, by the first
condition of~\eqref{eq:good-place},
\[
  \delta_0\ell_1\log|\beta_F|_v\le\Bigl(5(Q-1)\ell-\frac{\delta_0\ell_1}{Q}\Bigr)s,
  \qquad\text{so}\qquad\log|\beta_F|_v\le\Bigl(\frac{5(Q-1)\ell}{\ell_1}-\frac1Q\Bigr)s\le
  -\frac{s}{2Q},
\]
using $\delta_0\ge1$ in the second inequality and $\ell_1\ge10Q(Q-1)\ell$ in
the third; this contradicts the second condition.
\end{proof}

\begin{proposition}
\label{prop:additive}
For fixed $q,r,g,\Delta$ there are $\delta_2>0$ and $B_2$ such that for all $K$,
$\phi$ as in Theorem~\ref{thm:bog} and every additive coset $X\subseteq\Ga^g$ of
degree at most $\Delta$ that is not a $\phi$-coset, the points of $X$ with
$\hh_\phi\le\delta_2H(\phi)$ lie in $\{F=0\}$ for some $F$ of degree at most $B_2$ not
vanishing identically on $X$.
\end{proposition}

\begin{proof}
Otherwise take the sequence of this subsection.  Since $|G_{2,v}|\le Q^2=p^{2a}$,
Lemma~\ref{lem:injective} gives
\[
  \dim_{\Fp}\cF_n\le2a(c_0+a\ell)\le2a\bigl(nB_0+2an(a+B_0)+a\ell_0\bigr),
\]
which is linear in $n$.  Fix $n$ so large that $(n+1)^2$ exceeds the right
side; for large $\nu$ this contradicts~\eqref{eq:dim-quadratic}.
\end{proof}

\subsection{Proofs of Theorem~\ref{thm:bog} and its corollaries}

\begin{lemma}
\label{lem:torsion-dense}
The torsion points of a connected $\phi$-submodule $V\subseteq\Ga^g$ are Zariski
dense in $V$.
\end{lemma}

\begin{proof}
Choose $d=\dim V$ independent coordinates as in~\eqref{eq:additive-eq}; the
projection $\pi\colon V\to\Ga^d$ is finite, because each other coordinate
satisfies an equation with constant non-zero leading coefficient, and
dominant, hence surjective.  The group $\ker\pi$ is finite and stable under $P$, so its
points have finite forward orbits and are torsion.  A lift to $V$ of a point
of $W_j^d$ has $P_j$-image in $\ker\pi$, so it is torsion.  The union
$\bigcup_jW_j^d$ is Zariski dense in $\Ga^d$, and the closure of its lifts has
dimension $d$, hence equals $V$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bog}]
If $g=0$, take $\varepsilon_0=1$ and $N_0=1$.
Any such $X$ is the unique point $()$ of $\Ga^0$.  It has height
zero by Section~\ref{subsec:heights}, so
$\overline{S_{\varepsilon_0H(\phi)}(X)}=X=z_1+V_1$ with
$z_1=()$ and $V_1=0$.  This zero subgroup is a connected
$\phi$-submodule of degree one.
This proves the assertion for $g=0$.  Henceforth suppose $g\ge1$.
For each $D'$ let $\delta(D')$, $B(D')$ be the constants of
Proposition~\ref{prop:cut} for degree bound $D'$.  Put $\Delta_0=\Delta$,
$\Delta_{j+1}=\Delta_j\max(1,B(\Delta_j))$ for $j<g$, and
\[
  \varepsilon_0=\min_{0\le j<g}\delta(\Delta_j),\qquad N_0=\Delta_g .
\]
Let $S=S_{\varepsilon_0H}(X)$.  Starting from $\{X\}$, at each stage keep the
components that are $\phi$-cosets; replace every other component $Y$, of
degree at most $\Delta_j$, by the irreducible components of $Y\cap\{F=0\}$ for the
$F$ of Proposition~\ref{prop:cut}, which contain $S\cap Y$ because
$\varepsilon_0H\le\delta(\Delta_j)H$; and discard every component, kept or
new, that does not meet $S$.  If $S=\emptyset$, no component remains, and the
assertion holds with $m=0$.  By
the degree inequality above, the total degree stays at most $\Delta_{j+1}$, and
every component that is not kept drops in dimension.  After at most $g$
stages every component is a $\phi$-coset (points are $\phi$-cosets of
$V=0$), so
\[
  S\subseteq\bigcup_{\nu=1}^m(z_\nu+V_\nu)\subseteq X,\qquad\sum_\nu\deg V_\nu\le N_0,
\]
with each $z_\nu+V_\nu$ meeting $S$; choose $z_\nu$ in $S\cap(z_\nu+V_\nu)$.  By
Lemma~\ref{lem:height-facts}(f) and Lemma~\ref{lem:torsion-dense},
$z_\nu+V_{\nu,{\rm tor}}\subseteq S$ is dense in $z_\nu+V_\nu$, so taking closures gives
the asserted equality.
\end{proof}

Corollary~\ref{cor:bog-absolute} does not follow from the statement of
Theorem~\ref{thm:bog} alone, since the closure of a subset of $S$ need not be
a union of cosets; it follows from the proof.

\begin{proof}[Proof of Corollary~\ref{cor:bog-absolute}]
By~\eqref{eq:h-theta}, $\varepsilon_0/(Q-1)\le\varepsilon_0H$.  Run the proof of
Theorem~\ref{thm:bog} with $S'=S_{\varepsilon_0/(Q-1)}(X)$ in place of $S$: at each
stage $S'\cap Y\subseteq S\cap Y\subseteq\{F=0\}$, components not meeting $S'$ are
discarded, the $z_\nu$ are chosen in $S'$, and $z_\nu+V_{\nu,{\rm tor}}\subseteq S'$ by
Lemma~\ref{lem:height-facts}(f).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:bog-consequences}]
(i) If $S$ is dense, $X$ is the union of the cosets, hence equal to one of
them because it is irreducible.  (ii) A point of $S\cap X^{\rm free}$ lies in a
coset $z_\nu+V_\nu$ with $\dim V_\nu=0$, that is, it is one of the points $z_\nu$
with $V_\nu=0$; there are at most $N_0$ of these, since each has degree $1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:fixed}]
First, $\hh_\phi(x)=0$ implies that $x$ is torsion: all $P_j(x)$ lie in the
field generated over $K$ by $x$ and the coefficients of $\phi$, and have height at
most $H$ by Lemma~\ref{lem:height-facts}(d); by the Northcott property they take
finitely many values, so the orbit repeats and $\phi_{T^i-T^j}(x)=0$ for some
$i\neq j$.

(i) Choose $d=\dim V$ independent coordinates and the finite projection
$\pi\colon V\to\Ga^d$ of Lemma~\ref{lem:torsion-dense}, and put $D=\deg V$.
For $v'\in V$ each other coordinate satisfies an equation~\eqref{eq:additive-eq}
for $V$, whose additive polynomials have degree at most $D$, because the closure
of the projection of $V$ to $(x_1,\dots,x_d,y)$ is a hypersurface of degree at
most $\deg V$.  So the root bound gives
$h(v'_j)\le C(V)+D\sum_{i\le d}h(v'_i)$; applying this to $P_n(v')$, dividing
by $Q^n$ and using Lemma~\ref{lem:height-facts}(d),
$\hh(v'_j)\le D\sum_{i\le d}\hh(v'_i)$.  Let $x\in X$ and write $x=b'+v'$ with
$v'\in V$, $\pi(v')=\pi(x)$, so that $b'\in X$ and $\pi(b')=0$.  The points $b'$
with $\pi(b')=0$ differ by elements of the finite group $\ker\pi$, which
consists of torsion points, so their common height $\hh(b')$ does not depend on
$x$; and $\hh(b')\le\hh(x)+D\sum_{i\le d}\hh(x_i)\le(1+dD)\hh(x)$ by
Lemma~\ref{lem:height-facts}(e).  If $\hh(b')=0$, $b'$ is torsion and $X=b'+V$
is a torsion translate, which is excluded.  Hence
$\inf_X\hh\ge\hh(b')/(1+dD)>0$.  No bound on $\deg V$ is assumed, so (i)
applies to every $\phi$-coset, as it is used in (iii).

(ii) If $X$ is a $\phi$-coset, it contains no torsion point, since a
$\phi$-coset through a torsion point $t$ is $t+V$ and $X$ is not a torsion
translate; so (i) gives $\eta>0$ with $S_\eta(X)=\emptyset$.
Otherwise Corollary~\ref{cor:bog-consequences}\,(i) applies with
$\eta=\varepsilon_0H(\phi)$.

(iii) Let $\varepsilon_0$ and $N_0$ be the constants of Theorem~\ref{thm:bog}
for $q,r,g,\Delta$, and put $Z_\eta=\overline{S_\eta(X)}$.  For
$0<\eta\le\varepsilon_0H(\phi)$, run the proof of Theorem~\ref{thm:bog} with
$S_\eta(X)$ in place of $S$, exactly as in the proof of
Corollary~\ref{cor:bog-absolute}: at each stage $S_\eta(X)\cap Y\subseteq
S\cap Y\subseteq\{F=0\}$, components not meeting $S_\eta(X)$ are discarded,
the points $z_\nu$ are chosen in $S_\eta(X)$, and $z_\nu+V_{\nu,{\rm
tor}}\subseteq S_\eta(X)$ by Lemma~\ref{lem:height-facts}(f).  This gives
\begin{equation}
\label{eq:Zeta}
  Z_\eta=\bigcup_{\nu=1}^{m}(z_\nu+V_\nu),\qquad\sum_{\nu=1}^m\deg V_\nu\le N_0,
\end{equation}
with connected $\phi$-submodules $V_\nu$, the decomposition depending on
$\eta$.  The closed sets $Z_\eta$ decrease as $\eta$ decreases.  Since the
closed subsets of $X$ satisfy the descending chain condition, the family
$\{Z_\eta:0<\eta\le\varepsilon_0H(\phi)\}$ has a minimal member $Z_{\eta_1}$,
and then $Z_\eta=Z_{\eta_1}$ for all $0<\eta\le\eta_1$; write $Z$ for this set
and $Z_1,\dots,Z_k$ for its distinct irreducible components.  By
\eqref{eq:Zeta} for $\eta=\eta_1$, each $Z_i$ is contained in one of the
cosets $z_\nu+V_\nu$, which is irreducible and contained in $Z$, hence
contained in some $Z_j$; so $Z_i=Z_j$ and $Z_i=z_{\nu}+V_{\nu}$.  Thus
$Z_i=z_{\nu_i}+V_{\nu_i}$ for pairwise distinct indices $\nu_i$, and
$\sum_i\deg V_{\nu_i}\le N_0$.  Suppose that some $Z_i$ contains no torsion
point.  By (i), $c=\inf_{Z_i}\hh_\phi>0$.  For $0<\eta<\min(c,\eta_1)$ we
have $S_\eta(X)\subseteq Z\setminus Z_i\subseteq\bigcup_{j\neq i}Z_j$, a closed
set, so $Z=Z_\eta\subseteq\bigcup_{j\neq i}Z_j$ and, $Z_i$ being irreducible,
$Z_i\subseteq Z_j$ for some $j\neq i$, which is impossible.  Hence each $Z_i$
contains a torsion point $t_i$, and $Z_i=t_i+V_i$ with $V_i=V_{\nu_i}$.
The assertion holds with $\eta=\eta_1$.
\end{proof}

\section{Standard Zilber--Pink in special characteristic}
\label{sec:zp}

In this section $A=\Fq[T]$, $\Fbar=\overline{\mathbb F}_q$, and $K$ is an
algebraically closed $A$-field of special characteristic; all Drinfeld
modules are over $K$.  Standard special subvarieties are those of
Definition~\ref{def:atypical}.  By definition they are irreducible, and each is
a coset of a connected algebraic subgroup of $\Ga^n$; the image of a coset
under a homomorphism of algebraic groups, for instance a coordinate
projection, is a coset.

\subsection{Isotrivial factors}

\begin{lemma}
\label{lem:isotrivial-torsion}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\psi$ has all its coefficients in $\Fbar$, then $\psi_{\rm tor}=\Fbar$.
\item An isomorphism $x\mapsto ux$ between Drinfeld modules maps torsion to
torsion and connected submodules to connected submodules, so on a product it
maps standard special subvarieties onto standard special subvarieties and
preserves atypical and maximal atypical subvarieties.
\end{enumerate}
In particular, every isotrivial factor of a product may be replaced by an
isomorphic module with coefficients in $\Fbar$, whose torsion is $\Fbar$; and
for $\psi_T=\tau$, which has characteristic $(T)$ and rank one,
$\psi_{\rm tor}=\Fbar$.
\end{lemma}

\begin{proof}
(a) If $a\neq0$, $\psi_a$ is a non-zero additive polynomial with coefficients in
$\Fbar$, so its roots are algebraic over $\Fq$.  Conversely, let $c\in\Fbar$ and let
$\mathbb F_{q^m}$ contain $c$ and the coefficients of $\psi_T$; the orbit
$\{\psi_b(c):b\in A\}$ lies in $\mathbb F_{q^m}$, so $\psi_{T^i}(c)=\psi_{T^j}(c)$ for
some $i>j$ and $\psi_{T^i-T^j}(c)=0$.  (b) If $u_i\phi_{i,a}u_i^{-1}=\psi_{i,a}$ for all $a$ and $i$, the map
$(x_i)\mapsto(u_ix_i)$ is an isomorphism of algebraic groups that commutes
with the actions of $A$; so it maps torsion points to torsion points,
connected submodules to connected submodules and cosets to cosets, and it
preserves dimensions and inclusions, hence atypicality and maximality.  For $\psi_T=\tau$ and
$c\in\mathbb F_{q^m}$ one has directly $\psi_{T^m-1}(c)=c^{q^m}-c=0$.
\end{proof}

\subsection{Counterexamples}

For $q=p$, Brownawell and Masser \cite[p.~4619, after~(1.2)]{BM17} use
$xy=1$ with Frobenius to exhibit infinitely many points satisfying two
independent relations.  We record the maximality calculation and its
extension to the cylinder and to products with two isotrivial factors.
Theorem~\ref{thm:no-torsion} gives the torsion-free construction.

\begin{proposition}[The hyperbola]
\label{prop:hyperbola}
Let $\psi_T=\tau$, in special characteristic.
\begin{enumerate}[label=\textup{(\alph*)}]
\item In $\psi^2$, the hyperbola $X=V(xy-1)$ has the points $P_c=(c,c^{-1})$,
$c\in\Fbar^\times$, as maximal atypical subvarieties; they are infinitely many
and Zariski dense in $X$.
\item In $\psi^3$, $X=V(xy-1)\times\Ga$ has the curves
$S_c=\{c\}\times\{c^{-1}\}\times\Ga$, $c\in\Fbar^\times$, as maximal atypical
subvarieties; each has expected dimension $0$ and actual dimension $1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By Lemma~\ref{lem:isotrivial-torsion}, $P_c$ is a torsion point, so
$\{P_c\}$ is a standard special subvariety, and $\dim(X\cap\{P_c\})=0>1+0-2$.
The curve $X$ is not a coset: if $X+(a,b)=X$, then $(x+a)(x^{-1}+b)=1$ for all
$x\neq0$, that is $bx^2+abx+a=0$ identically, so $a=b=0$; but a
positive-dimensional coset has a positive-dimensional translation stabilizer.
Hence $X$ lies in no proper standard special subvariety: a special curve
containing $X$ would equal $X$.  So the only special containing $X$ is $\psi^2$,
and $X$ is not atypical.  The only irreducible subvariety of $X$ strictly
containing $P_c$ is $X$, so every $P_c$ is maximal atypical.  The set $\Fbar^\times$
is infinite.

(b) $S_c$ is the translate of the connected submodule $0\times0\times\psi$ by
the torsion point $(c,c^{-1},0)$, and $X\cap S_c=S_c$ with $1>2+1-3=0$.  The only
irreducible subvariety of $X$ strictly containing $S_c$ is $X$.  The surface $X$
is not a coset, since its projection to the first two coordinates is the
hyperbola, and so it lies in no proper standard special subvariety; it is not
atypical.
\end{proof}

\begin{proposition}[Two isotrivial factors]
\label{prop:two-isotrivial}
In special characteristic, let $G=I_1\times I_2\times G'$ with $I_1$, $I_2$
isotrivial and $G'$ any product of Drinfeld modules, $\dim G=n\ge2$.  After
replacing $I_1$, $I_2$ by isomorphic modules with coefficients in $\Fbar$, the
hypersurface $X=V(xy-1)\times G'$ has the maximal atypical subvarieties
$S_c=\{c\}\times\{c^{-1}\}\times G'$, $c\in\Fbar^\times$, of dimension $n-2$ and
expected dimension $n-3$.  Hence standard Zilber--Pink fails for $G$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:isotrivial-torsion}, $(c,c^{-1},0)$ is torsion, so $S_c$ is a
standard special subvariety, and $X\cap S_c=S_c$ with $n-2>(n-1)+(n-2)-n$.  The
only irreducible subvariety of $X$ strictly containing $S_c$ is $X$, and $X$ is
not a coset, because its projection to the first two coordinates is the
hyperbola; so $X$ lies in no proper standard special subvariety and is not
atypical.  The isomorphisms of Lemma~\ref{lem:isotrivial-torsion}(b) transport
the conclusion to the original factors.
\end{proof}

\begin{theorem}[A counterexample without torsion points]
\label{thm:no-torsion}
Let $\psi_T=\tau$ over an algebraically closed field $K\supseteq\Fbar$ of
transcendence degree at least $2$ over $\Fbar$.  There is a smooth irreducible
threefold $X\subseteq\psi^5$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $X$ contains no torsion point;
\item $X$ is contained in no proper subvariety of $\Ga^5$ defined over $\Fbar$;
\item $X$ has infinitely many maximal atypical curves, each of expected
dimension zero.
\end{enumerate}
\end{theorem}

\begin{proof}
Here a generic point of an irreducible $Y$ defined over $K$ is a point with
coordinates in an extension of $K$ that generate over $K$ a field of
transcendence degree $\dim Y$; a point of an $\Fbar$-defined variety of
dimension $\ell$ has coordinates generating over $\Fbar$ a field of
transcendence degree at most $\ell$.

Let $t,u\in K$ be algebraically independent over $\Fbar$, put $p=\operatorname{char}K$,
$a=p+1$, $b=2p+1$, and use coordinates $(x,y,z,v,w)$ on $\Ga^5$.  Let
\[
  X:\qquad z=x^a+u(xy-1),\qquad v=tx^b,
\]
the graph of a morphism $\Aff^3\to\Aff^2$ in the coordinates $(x,y,w)$; it is
smooth and irreducible of dimension $3$.

(i) A torsion point has all coordinates in $\Fbar$ (Lemma~\ref{lem:isotrivial-torsion}).
If $x\neq0$ at a point of $X$ then $t=v/x^b$, and if $x=0$ then $z=-u$; neither
lies in $\Fbar$.

(ii) On the open set $x(xy-1)\neq0$ of $X$ one recovers
\begin{equation}
\label{eq:recover}
  t=v/x^b,\qquad u=(z-x^a)/(xy-1).
\end{equation}
So the coordinates of a generic point of $X$ generate over $\Fbar$ a field
containing $t$, $u$ and three elements algebraically independent over
$\overline{\Fbar(t,u)}$, of transcendence degree $5$; no proper $\Fbar$-defined
subvariety contains $X$.

(iii) Every standard special subvariety of $\psi^5$ is defined over $\Fbar$.
Indeed, a connected submodule $H$ satisfies $\tau(H)\subseteq H$ for the
coordinatewise $q$-th power map, which is a bijection onto the variety
$H^{(q)}$ defined by the equations of $H$ with coefficients raised to the $q$-th
power; as $H^{(q)}$ is irreducible of the same dimension, $H^{(q)}=H$.  The space
of equations of $H$ of degree at most $e$ is then stable under the coefficientwise
$q$-th power map, so its reduced row-echelon basis is fixed by it and has
coefficients in $\Fq$.  Translation by a torsion point, which has coordinates in
$\Fbar$, keeps the definition over $\Fbar$.

For $c\in\Fbar^\times$ let $S_c=\{c\}\times\{c^{-1}\}\times\{c^a\}\times\Ga^2$, the
translate of the connected submodule $0^3\times\psi^2$ by a torsion point.  Then
$X\cap S_c=W_c=\{(c,c^{-1},c^a,tc^b,w):w\in K\}$, irreducible of dimension $1$,
whereas $\dim X+\dim S_c-5=3+2-5=0$.  So $W_c$ is atypical.

Suppose that an atypical irreducible $Y\subseteq X$ strictly contains $W_c$.  If
$Y=X$, then $X$ would lie in a proper standard special subvariety, which (ii)
and the previous paragraph exclude.  So $\dim Y=2$, and $Y$ is a component of
$X\cap S$ for a standard special $S$ with $2>3+\dim S-5$, that is $\dim S\le3$.
If $Y\not\subseteq V(x(xy-1))$, then by~\eqref{eq:recover} the coordinates of a
generic point of $Y$ generate over $\Fbar$ a field of transcendence degree at
least $2+\dim Y=4$, which is impossible inside the $\Fbar$-defined $S$ of
dimension at most $3$.  So $Y\subseteq V(x(xy-1))$, and as $x=c\neq0$ on $W_c$,
$Y\subseteq X\cap V(xy-1)=\{(x,x^{-1},x^a,tx^b,w)\}$, which is irreducible of
dimension $2$; hence $Y$ is equal to it.  The smallest $\Fbar$-defined
subvariety containing $Y$ is $C=V(xy-1,\,z-x^a)\times\Ga^2$: it contains $Y$, and
since $t$ is transcendental over $\Fbar$, a generic point of $Y$ has coordinates
of transcendence degree $3=\dim C$ over $\Fbar$.  So $S\supseteq C$, and
$\dim S\le3=\dim C$ forces $S=C$.  But $C$ is not a coset, since its projection to
$(x,y)$ is the hyperbola.  This contradiction shows that every $W_c$ is maximal
atypical, and there are infinitely many.
\end{proof}

\begin{remark*}
Not every maximal atypical subvariety of $X$ is a curve.  On $X$, $x=0$ forces
$v=0$ and $z=-u$, so $X\cap V(x,v)=\{(0,y,-u,0,w)\}$ is irreducible of
dimension $2$, while $V(x,v)$ is a connected submodule of dimension $3$ and
$3+3-5=1<2$.  This surface is atypical, and it is maximal atypical because
$X$ is not atypical.
\end{remark*}

\subsection{Torsion of bounded degree}

Let $N$ be a non-isotrivial Drinfeld module over $K$.  Choose a non-constant
$a\in A$ in the characteristic of $K$ and conjugate $N$ by a scalar so that
\begin{equation}
\label{eq:normalized-f}
  f(X)=N_a(X)=X^{Q}+\sum_{i=e}^{r'-1}b_iX^{q^i},\qquad Q=q^{r'},\quad e\ge1,\
  b_e\neq0 .
\end{equation}
The constant term vanishes because $a$ lies in the characteristic.  Some
$b_i$ is non-zero by Lemma~\ref{lem:normalized}\,(a) below, since $N$ is not
isotrivial; $e$ is the least $i$ with $b_i\neq0$, so $1\le e<r'$.  The proof
of Lemma~\ref{lem:normalized}\,(a) does not use $e$.

\begin{lemma}
\label{lem:normalized}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $N$ is isotrivial if and only if all $b_i$ lie in $\Fbar$.
\item The torsion points of $N$ are exactly the points with finite forward
orbit under $f$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $N$ is isotrivial, write $f=\lambda h\lambda^{-1}$ with $h$ over
$\Fbar$ of leading coefficient $c$.  Monicity of $f$ gives
$1=c\lambda^{1-Q}$, so $\lambda^{Q-1}=c$, $\lambda\in\Fbar$ and all $b_i\in\Fbar$.
Conversely, suppose all $b_i\in\Fbar$, and let $g=\sum_{j\le s}g_j\tau^j$ be the
conjugate of $N_T$, which commutes with $f$.  Comparing the coefficients of
$\tau^{r'+s}$ in $f\circ g=g\circ f$ gives $g_s^Q=g_s$.  Comparing the coefficients
of $\tau^{r'+s-t}$, $t\ge1$, gives $g_{s-t}^Q-g_{s-t}=$ a polynomial expression in the
$b_i$ and $g_{s-t+1},\dots,g_s$.  By induction every $g_j$ is algebraic over
$\Fbar$, hence lies in $\Fbar$, and $N$ is isotrivial.

(b) A torsion point $w$ has finite $A$-orbit, since $\{b\in A:N_b(w)=0\}$ is a
non-zero ideal of finite index.  Conversely, $f^{\circ i}(w)=f^{\circ j}(w)$ with $i>j$
gives $N_{a^i-a^j}(w)=0$, and $a^i\neq a^j$.
\end{proof}

\begin{lemma}[Packing at a bad place]
\label{lem:packing}
Let $R=\Fbar[s_1,\dots,s_h]$, $L=\Frac(R)$, and let $E/L$ be finite of degree $M$.
Let $f$ be as in~\eqref{eq:normalized-f} with coefficients in $E$, integral over
$R$, not all in $\Fbar$.  Then at most $Q^M$ elements of $E$ have finite forward
orbit under $f$.
\end{lemma}

\begin{proof}
On the fraction field of the polynomial ring $R$ put $|0|=0$ and
\[
 |P_1/P_2|=\rho^{\deg P_1-\deg P_2}
 \qquad(P_1P_2\ne0,\ \rho>1),
\]
using total degree.  Degrees add under multiplication and the degree
of a nonzero sum is at most the larger degree.  This gives a
well-defined non-archimedean absolute value on $L$.
Let $\widehat L$ be its completion.  Extend the inclusion of $L$
to an embedding $\overline L\hookrightarrow\overline{\widehat L}$,
possible since the target is algebraically closed.  Give
$\overline{\widehat L}$ the unique extension of the absolute value
of $\widehat L$ \cite[Proposition~1.2.7 and Remark~1.2.8, p.~3]{BG06}
and pull it back along this embedding.  Fix this choice throughout.
Let $E_s$ be the maximal separable subextension of $E/L$ and
$p^c=[E:E_s]$.  Each $L$-embedding of $E_s$ in $\overline L$
extends uniquely to $E$.  Write $\sigma$ for these $M/p^c$
embeddings of $E$.  For $y\in E$ the characteristic polynomial
of multiplication by $y$ over $L$ is
\[
 \prod_\sigma (X-\sigma(y))^{p^c}.
\]
Indeed over $E_s$ the only geometric eigenvalue is $y$, since a
$p$-power of $y$ belongs to $E_s$.  The $E_s$-space has dimension
$p^c$, and extending scalars from $L$ to $\overline L$ splits it
into the summands indexed by the embeddings of $E_s$.
For $y$ integral over $R$ the coefficients lie in $L$ and are
integral over $R$, hence belong to $R$.  In particular
\[
 N_{E/L}(y)\in R,\qquad
 |N_{E/L}(y)|=\prod_\sigma|\sigma(y)|^{p^c}.
\]
Some $\sigma$ is \emph{bad}, meaning $|\sigma(b_i)|>1$ for some $i$.
Otherwise every coefficient of every such characteristic polynomial
for $y=b_i$ has absolute value at most one.  A polynomial in $R$
with this property is zero or constant, so each $b_i$ is algebraic
over $\Fbar$, hence in $\Fbar$.  At a bad $\sigma$ put
$R_\sigma=\max_i|\sigma(b_i)|^{1/(Q-q^i)}>1$.  As in Lemma~\ref{lem:height-facts}(a),
$|z|>R_\sigma$ implies $|f^\sigma(z)|=|z|^Q$, so a point $z=\sigma(y)$ of finite orbit
satisfies $|z|\le R_\sigma$ and $|f^\sigma(z)|\le R_\sigma$.  Such a $z$ lies at distance
less than $1$ from a root of $f^\sigma$.  Otherwise $|z-\lambda|\ge1$ for all roots
$\lambda$, listed with multiplicity, and every coefficient of $f^\sigma(X+z)=
\prod_\lambda(X+z-\lambda)$ has absolute value at most $\prod_\lambda|z-\lambda|=|f^\sigma(z)|\le
R_\sigma$; but $f^\sigma(X+z)=f^\sigma(X)+f^\sigma(z)$ has a coefficient $\sigma(b_i)$ of absolute
value $R_\sigma^{Q-q^i}>R_\sigma$, because $r'>e\ge1$ gives $Q-q^i\ge q^{r'-1}(q-1)\ge2$.
At a good $\sigma$, a point of finite orbit has $|\sigma(y)|\le1$, by the same escape
argument.

Each point $y$ of finite orbit is integral over $R$, as a root of the monic
polynomial $f^{\circ i}-f^{\circ j}$, $i>j$.  If there were more than $Q^M$ such points,
two of them, $y_1\neq y_2$, would have $\sigma(y_1)$ and $\sigma(y_2)$ within distance
less than $1$ of the same root at every bad $\sigma$.  Then $|\sigma(y_1-y_2)|<1$ at the
bad $\sigma$, of which there is at least one, and $\le1$ at the others, so the
non-zero element $N_{E/L}(y_1-y_2)\in R$ has absolute value $<1$, which is
impossible for a non-zero polynomial.
\end{proof}

\begin{corollary}
\label{cor:bounded-degree}
Let $L_0\subseteq K$ be finitely generated over $\Fbar$ and contain the coefficients
of $f$, with $N$ non-isotrivial.  For every $B$ only finitely many torsion points
$w$ of $N$ satisfy $[L_0(w):L_0]\le B$.
\end{corollary}

\begin{proof}
Choose a finitely generated $\Fbar$-subalgebra $R_0$ of $L_0$ containing
all $b_i$ and having fraction field $L_0$.
By Noether normalization \cite[v4.02, Theorem~8.1, p.~34]{MilCA},
$R_0$ is finite over a polynomial ring $R=\Fbar[s_1,\dots,s_h]$, so the $b_i$ are
integral over $R$ and $M_0=[L_0:\Frac R]$ is finite.  If $[L_0(w):L_0]\le B$, the
forward orbit of $w$ lies in $E=L_0(w)$, of degree at most $BM_0$ over $\Frac R$,
and consists of points of finite orbit; by Lemmas~\ref{lem:normalized}(a)
and~\ref{lem:packing} it has at most $Q^{BM_0}$ elements.  Hence
$f^{\circ i}(w)=f^{\circ j}(w)$ for some $j<i\le Q^{BM_0}$, and $w$ is a root of one of
finitely many non-zero polynomials.
\end{proof}

\begin{remark*}
In generic characteristic over a global function field finite over the
fraction field of the coefficient ring, finiteness of rational torsion
follows from Poonen's Mordell--Weil theorem \cite[Theorem~1]{Poo95}.
Wang \cite[abstract]{Wan01} extends Poonen's result to finitely
generated function fields in arbitrary $A$-characteristic.
Ghioca \cite[author's version, \S1, p.~2]{Ghi07} credits Wang with
finiteness of rational torsion for finitely generated extensions
of $\Fq$ of positive transcendence degree.
Over a finite field the set of rational points is finite.
Over fields finitely generated over $\Fbar$
one already has infinite rational torsion for a module with
coefficients in $\Fbar$, by Lemma~\ref{lem:isotrivial-torsion}.
More generally, if multiplication by $u$ carries an isotrivial
module to such a model, its geometric torsion is $u^{-1}\Fbar$.

For non-isotrivial $N$, Corollary~\ref{cor:bounded-degree} also
follows from \cite[author's version, Theorem~4.15(b), p.~13]{Ghi07}.
In either characteristic,
let $\phi$ be a Drinfeld module over a field containing $\Fq$,
let $L$ be a finite extension of that field and let $t$ be a
nonconstant element of the coefficient ring with $\phi_t$ monic.
Put $r=\deg_\tau\phi_t$.  If the bad places $S$ in a good set of
valuations on $L$ form a nonempty set, every torsion point $x\in L$
is killed by $\phi_b$ for some $0\ne b\in\Fq[t]$ with
\[
 \deg_t b\le rN_\phi|S|\le r(r+1)|S|.
\]
Here $N_\phi=r$ except for the Carlitz case $\psi_2$ of
\cite[p.~9, after (14)]{Ghi07}, where $N_\phi=2$ and $r=1$.
Indeed, the span of $x,\phi_t(x),\ldots,\phi_{t^{rN_\phi|S|}}(x)$
consists of torsion points, of local height zero everywhere.
By \cite[Claim~4.20 and the proof of Theorem~4.15(b), pp.~14--15]{Ghi07}
its dimension over $\Fq$ is at most $rN_\phi|S|$, so a nontrivial
linear relation gives the required nonzero $b$.

Take the Drinfeld $\Fq[t]$-module over $L_0$ given by $\phi_t=f$.
The indeterminate $t$ is nonconstant in $\Fq[t]$ although its
image under the characteristic map is zero.  This action is
restriction along $t\mapsto a$ in $A$, so its torsion is precisely
the set of points with finite $f$-orbit, hence $N_{\rm tor}$ by
Lemma~\ref{lem:normalized}\,(b).  Here $r=r'\ge2$.

By Lemma~\ref{lem:normalized}\,(a) choose a coefficient
$b_j\notin\Fbar$.  Extend it to a transcendence basis of
$L_0/\Fbar$.  Use the coherent good set of \cite[\S3]{Ghi07}
obtained by prolonging the prime divisors of projective space for
this basis, with the degrees of (8) there.  The bad set $S_0$
consists exactly of coefficient poles by monicity and
\cite[definition of $S_L$ before Definition~4.2 and Lemma~4.3,
pp.~7--8]{Ghi07}.  It is finite and nonempty, since $b_j$
has valuation $-1$ at infinity on the rational function field.
For $w\in N_{\rm tor}$ with $[L_0(w):L_0]\le B$ take all
prolongations to $L=L_0(w)$, again a coherent good set
\cite[Corollary~2.10]{Ghi07}.  Valuations of base elements are
multiplied by positive ramification indices, so the bad set $S$
consists of precisely the places above $S_0$.  Since the sum of
ramification indices times residue degrees over each base place
is $[L:L_0]$ \cite[Definition~2.5, (1)]{Ghi07}, we have
$1\le |S|\le B|S_0|$, also for inseparable extensions.

Thus $w$ is killed by a nonzero $b$ of degree at most
$(r')^2 B|S_0|$.  There are only finitely many such $b$, and
$\phi_b$ has degree $Q^{\deg_t b}$ in $X$, since the highest iterate
of $f$ has strictly largest degree.  Each has finitely many roots,
which proves the corollary.  Lemma~\ref{lem:packing} gives a
different proof.
\end{remark*}

\needspace{6\baselineskip}
\subsection{Torsion-dense subvarieties and the criterion}

\begin{lemma}
\label{lem:F-defined}
An irreducible closed subvariety of $\Aff^s_K$ in which the points with
coordinates in $\Fbar$ are Zariski dense is defined over $\Fbar$.
\end{lemma}

\begin{proof}
Let $g$ vanish on the dense set $\Sigma$ of $\Fbar$-points and write $g=\sum_k\kappa_kg_k$
with $g_k\in\Fbar[x]$ and $\kappa_k\in K$ linearly independent over $\Fbar$.  For
$c\in\Sigma$, $\sum_k\kappa_kg_k(c)=0$ with $g_k(c)\in\Fbar$, so every $g_k$ vanishes on
$\Sigma$.  Hence the ideal of the variety is generated by polynomials over $\Fbar$.
\end{proof}

\begin{proposition}[Torsion-dense subvarieties]
\label{prop:classification}
Let $N$ be non-isotrivial and $I_1,\dots,I_s$ have coefficients in $\Fbar$, and
let $G=N\times I_1\times\cdots\times I_s$.  An irreducible closed $Z\subseteq G$ has a
Zariski-dense set of torsion points if and only if
\[
  Z=N\times T\qquad\text{or}\qquad Z=\{w\}\times T,\qquad w\in N_{\rm tor},
\]
with $T\subseteq\Aff^s$ irreducible and defined over $\Fbar$.
\end{proposition}

\begin{proof}
The torsion points of $G$ form $N_{\rm tor}\times\Fbar^s$ (Lemma~\ref{lem:isotrivial-torsion}).
The varieties displayed have dense torsion, because $N_{\rm tor}$ is infinite and
the $\Fbar$-points of $T$ are dense in $T$.  Conversely let $Z$ have dense torsion
and let $T$ be the closure of its projection to $\Aff^s$; its $\Fbar$-points are
dense, so $T$ is defined over $\Fbar$ by Lemma~\ref{lem:F-defined}.  If the generic
fibre of $Z\to T$ has dimension one, $Z$ is a closed irreducible subset of
$N\times T$ of the same dimension, so $Z=N\times T$.  Otherwise $Z\to T$ is generically
finite.  Let $L_0$ be finitely generated over $\Fbar$, containing the coefficients
of $f$ and of equations of $Z$.  The ideal of $Z$ contains a polynomial
$\sum_{k\le n}c_k(y)x^k$ with $n\ge1$, $c_k\in L_0[y]$ and $c_n$ not identically zero on
$T$, where $x$ is the coordinate of $N$ and $y$ those of the $I_j$.  At a torsion
point $(w,c)\in Z$ with $c_n(c)\neq0$, $c\in\Fbar^s\subseteq L_0^s$, so
$[L_0(w):L_0]\le n$, and by Corollary~\ref{cor:bounded-degree} only finitely many
$w$ occur.  The torsion points with $c_n(c)=0$ lie in a proper closed subset of
$Z$.  By density and irreducibility, $x$ is constant on $Z$, equal to some
$w\in N_{\rm tor}$, and $Z=\{w\}\times T$.
\end{proof}

\begin{theorem}
\label{thm:criterion}
Let $K$ be an algebraically closed field of special characteristic, let
$I_1,\dots,I_s$ be isotrivial Drinfeld $\Fq[T]$-modules over $K$, and let $G$ be
$I_1\times\cdots\times I_s$ or $N\times I_1\times\cdots\times I_s$ with $N$ a non-isotrivial Drinfeld
module over $K$.  Standard Zilber--Pink holds for $G$ if and only if $s\le1$.
\end{theorem}

\begin{proof}
If $s\ge2$, Proposition~\ref{prop:two-isotrivial} applies.  Let $s\le1$.  By
Lemma~\ref{lem:isotrivial-torsion}(b) we may assume $I_1$ has coefficients in
$\Fbar$ and $N$ is normalized as in~\eqref{eq:normalized-f}.  If $\dim G\le1$,
every irreducible subvariety is a point or $G$; a point has at most one atypical
subvariety, itself, and $G$ has none, since a component $W$ of $G\cap S=S$ never
satisfies $\dim W>\dim S$.

Let $G=N\times I_1$.  By Proposition~\ref{prop:classification} with $s=1$, the
irreducible curves in
$G$ with infinitely many torsion points are $N\times\{\zeta\}$, $\zeta\in\Fbar$, and
$\{w\}\times I_1$, $w\in N_{\rm tor}$, which are translates of $N\times0$ and $0\times I_1$ by
torsion points, hence standard special.  Let $X\subseteq G$ be irreducible.  If $X$
is a point or $G$, we argued above.  If $X$ is a special curve, $X$ itself is
atypical ($1>1+1-2$) and contains every atypical subvariety of $X$, so it is the
unique maximal one.  If $X$ is a curve that is not special, an atypical $W\subseteq
X$ is a component of $X\cap S$ with $\dim W>\dim S-1$: if $\dim W=1$ then $W=X\subseteq S$
with $\dim S\le1$, so $S=X$ would be special; hence $W$ is a point, $\dim S=0$,
and $W=S$ is a torsion point of $X$.  As $X$ is not special, it has only finitely
many torsion points: an irreducible curve with infinitely many torsion points
has a Zariski-dense set of them, so it is one of the special curves listed
above, by Proposition~\ref{prop:classification}.  Hence $X$ has only finitely
many atypical subvarieties.
\end{proof}

\section{Fixed products in generic characteristic: two conditional theorems}
\label{sec:generic}

\subsection{Setting}

Let $\Om$ be an algebraically closed field of generic characteristic, with
$\iota(T)=\theta$, and let $\phi_1,\dots,\phi_b$ be pairwise non-isogenous Drinfeld
$\Fq[T]$-modules over $\Om$, all with this characteristic map, of ranks $r_i$
with $v_p(r_i)$ independent of $i$.  We call
\[
  G=\prod_{i=1}^b\phi_i^{n_i},\qquad n=\sum_in_i,\qquad
  n_{\rm rep}=\sum_{i:\ n_i\ge2}n_i,
\]
a \emph{normalized product}; a power of a single module is one.  Special
subvarieties are the standard ones (Definition~\ref{def:atypical}).  The
condition that $v_p(r_i)$ be independent of $i$ is not used in the arguments
of this section; it belongs to the setting in which the hypotheses (H1)--(H3)
below are formulated, and the theorems are stated in that setting.  We use
the following standard description of submodules.

\begin{theorem}[Connected submodules]
\label{thm:blocks}
Every connected submodule $H$ of $G$ is a product $\prod_iH_i$ of connected
submodules $H_i\subseteq\phi_i^{n_i}$; with $a_i=\dim H_i$, there is a surjective
homomorphism $\pi_H\colon G\to G_H=\prod_i\phi_i^{n_i-a_i}$, given by matrices over the
rings $\End(\phi_i)$, with $(\ker\pi_H)^\circ=H$; more precisely,
$\pi_H=\prod_i\pi_{H,i}$ is block diagonal, with
$\pi_{H,i}\colon\phi_i^{n_i}\to\phi_i^{n_i-a_i}$ given by a matrix over
$\End(\phi_i)$ and $(\ker\pi_{H,i})^\circ=H_i$.  Necessarily
$H_i=H\cap\phi_i^{n_i}$, with $\phi_i^{n_i}$ the $i$-th factor of $G$.  If all $\phi_i$ are defined over a subfield
$K\subseteq\Om$, that is, $\phi_{i,T}\in K\{\tau\}$ for all $i$, every element of $\End(\phi_i)$, and hence every entry of
$\pi_H$, has coefficients in the algebraic closure $\overline K$ of $K$ in $\Om$;
in particular $H$ is defined over $\overline K$.
\end{theorem}

Brownawell \cite{Bro96} gives an analytic classification of
connected reduced algebraic submodules of products of powers
of pairwise non-isogenous Drinfeld modules.  See also the
quotient and isogeny-class splitting in Goel's
concurrent preprint \cite[Proposition~2.4]{Goe26BH}.  For powers of pairwise
non-isogenous simple $T$-modules, Dion \cite[Lemme~3, p.~76]{Dio00}
attributes the decomposition to Denis.
In the analytic setting, Thiery proves Waldschmidt's formulation
for a power of one Drinfeld module
\cite[Appendice, pp.~32--33]{Thi95}.  The connected submodules
correspond to subspaces of the Lie algebra rational over the
multiplier ring of the lattice.  See also
\cite[Theorem~2.9]{Dem16}.  We give a self-contained algebraic proof.

Here, for Drinfeld modules $\psi,\psi'$ over $\Om$,
$\Hom(\psi,\psi')=\{u\in\Om\{\tau\}:u\psi_T=\psi'_Tu\}$ and
$\End(\psi)=\Hom(\psi,\psi)$; the modules are isogenous if $\Hom(\psi,\psi')\neq0$.
A homomorphism between products of Drinfeld modules, or between connected
submodules of such products, is a morphism of algebraic groups commuting with
the action of $A$; a matrix $(u_{lj})$ with
$u_{lj}\in\Hom(\psi_j,\psi'_l)$ defines one.  We identify $\Fq$ with $\iota(\Fq)$,
so that $\psi_\lambda$ is multiplication by $\lambda$ for $\lambda\in\Fq$.  Since
$\iota$ is injective, $\theta$ is transcendental over $\Fq$, and therefore
\[
  \theta^{q^k}\neq\theta\qquad(k\ge1).\tag{GC}
\]
We use affine algebraic groups over the algebraically closed field
$\Om$.  In arguments with subvarieties we take the reduced structures
on kernels, intersections and inverse images of subgroups.
Reduction preserves dimension, the underlying components and
$\Om$-points.  It gives a subgroup because $\Om$ is perfect
\cite[Corollary~1.39]{Mil22}.  Every reduced group here is smooth
\cite[Proposition~1.26]{Mil22}.
The identity component $X^\circ$ is an irreducible subgroup
of finite index \cite[Proposition~1.34 and Corollary~1.35]{Mil22}.
For a homomorphism $f\colon X\to Y$ the image is closed, and
\[
 \dim X=\dim\ker f+\dim f(X)
\]
by \cite[Proposition~1.68 and the proof of Proposition~1.63,
(5)]{Mil22}, applied to the surjection onto its image.
Indeed all nonempty geometric fibres are translates of the kernel.
The closed connected subgroup $f(X^\circ)$ has finite index in
$f(X)$, so its finitely many cosets are open as well as closed,
and $f(X^\circ)=f(X)^\circ$.  Likewise
$(X\times Y)^\circ=X^\circ\times Y^\circ$, since the right hand
side is closed of finite index and connected
\cite[Corollary~1.32]{Mil22}.  A proper irreducible closed subset
of an irreducible variety has smaller dimension, by extending
a chain of irreducible closed subsets by the ambient variety.
The closed
connected reduced subgroups of $\Ga$ are $0$ and $\Ga$.  In $\Om\{\tau\}$ the leading
terms multiply, $c\tau^m\cdot c'\tau^{m'}=cc'^{q^m}\tau^{m+m'}$, so there are no
zero divisors; and there is right division: for $g,f\in\Om\{\tau\}$ with
$f\neq0$ there are $h,s$ with $g=hf+s$ and $\deg_\tau s<\deg_\tau f$, since the
leading term $g_m\tau^m$ is removed by subtracting
$g_mf_e^{-q^{m-e}}\tau^{m-e}f$, where $f_e\tau^e$ is the leading term of $f$.

\begin{proof}
\emph{Step 1: one-dimensional submodules.}  Let $\psi,\psi'$ be Drinfeld modules
over $\Om$ with characteristic map $\iota$, and let $D\subseteq\psi\times\psi'$ be a
connected submodule of dimension one whose first projection has finite kernel.
We show that there are $b\in A\smallsetminus\{0\}$ and $u\in\Hom(\psi,\psi')$ with
$\psi'_b(z)=u(w)$ for all $(w,z)\in D$.

By the definition of a connected submodule, $D$ is reduced.
It is therefore a smooth connected affine group of dimension
one over $\Om$.  By \cite[Corollary~16.16, p.~329]{Mil22} it is
isomorphic over $\Om$ to $\Ga$ or $\mathbb G_m$, since $\Om$
is algebraically closed.  The group $D(\Om)\subseteq\Ga^2(\Om)$
is killed by $p$, whereas $x^p=1$ in $\Om^\times$ only for $x=1$.
Thus $D\simeq\Ga$ as an algebraic group.  Fix an
isomorphism $\alpha=(\alpha_1,\alpha_2)\colon\Ga\to D$.  The $\alpha_i$ are additive
polynomials, so $\alpha_i=\sum_kc_{ik}x^{p^k}$.  As $\alpha$ is an isomorphism, $\alpha^*\colon\Om[D]\to\Om[x]$ is onto and
$x\in\Om[\alpha_1,\alpha_2]$, so $c_{10}\neq0$ or $c_{20}\neq0$.  For
$\lambda\in\Fq^\times$, multiplication by $\lambda$ preserves $D$, and
$\alpha^{-1}\circ\lambda\circ\alpha$ is an automorphism of the algebraic group $\Ga$,
hence of the form $x\mapsto\mu_\lambda x$.  Then $\alpha_i(\mu_\lambda x)=\lambda\alpha_i(x)$, that
is $c_{ik}(\mu_\lambda^{p^k}-\lambda)=0$ for all $i,k$; so $\mu_\lambda=\lambda$, and $c_{ik}=0$
unless $p^k$ is a power of $q$.  Thus $\alpha_1,\alpha_2\in\Om\{\tau\}$, and in the same
way $\rho_a=\alpha^{-1}\circ(\psi_a\times\psi'_a)|_D\circ\alpha$ lies in $\Om\{\tau\}$ for
every $a\in A$.  This defines a ring homomorphism $\rho\colon A\to\Om\{\tau\}$ with
\[
  \alpha_1\rho_a=\psi_a\alpha_1,\qquad\alpha_2\rho_a=\psi'_a\alpha_2\qquad(a\in A).
  \tag{$\ast$}
\]
Comparing constant terms in $(\ast)$ for $a=T$, with $c_{10}\neq0$ or
$c_{20}\neq0$, shows that $\rho_T$ has constant term $\theta$.  Now
$\alpha_1\neq0$, because the first projection has finite kernel on the infinite
group $D$.  If $c\tau^k$ is the
lowest term of $\alpha_1$, the $\tau^k$-coefficients of the first identity in
$(\ast)$ for $a=T$ give $c\theta^{q^k}=\theta c$, so $k=0$ by (GC).  Hence the
derivative of the polynomial $\alpha_1(x)$ is a nonzero constant, and $\ker\alpha_1$
has exactly $q^d$ elements, where $d=\deg_\tau\alpha_1$.  By $(\ast)$, $\ker\alpha_1$ is a
finite $A$-module under $\rho$, so $\rho_b(\ker\alpha_1)=0$ for some
$b\in A\smallsetminus\{0\}$.  Write $\rho_b=h\alpha_1+s$ with $\deg_\tau s<d$.  The
polynomial $s$ has degree less than $q^d$ and vanishes on $\ker\alpha_1$, so $s=0$
and $\rho_b=h\alpha_1$.  Then
$h\psi_T\alpha_1=h\alpha_1\rho_T=\rho_b\rho_T=\rho_T\rho_b=\rho_Th\alpha_1$, so
$h\psi_T=\rho_Th$, and $u:=\alpha_2h$ satisfies $u\psi_T=\alpha_2\rho_Th=\psi'_T\alpha_2h=
\psi'_Tu$, that is, $u\in\Hom(\psi,\psi')$.  Finally, for $(w,z)=\alpha(x)\in D$ we
have $u(w)=\alpha_2h\alpha_1(x)=\alpha_2\rho_b(x)=\psi'_b\alpha_2(x)=\psi'_b(z)$.

\emph{Step 2: a coordinate set.}  Write $G=\psi_1\times\cdots\times\psi_n$ with
$\psi_l=\phi_{i(l)}$, so that $\{1,\dots,n\}$ is the disjoint union of the blocks
$B_i=\{l:i(l)=i\}$, $|B_i|=n_i$.  For $L\subseteq\{1,\dots,n\}$ let
$p_L\colon G\to\Ga^L=\prod_{l\in L}\psi_l$ be the coordinate projection, and for
$j\in L$ let $\cA_j\subseteq\Ga^L$ be the $j$-th coordinate axis.  Let $H$ be a
connected submodule of dimension $a$.  We choose $J$ with $|J|=a$ and
$p_J(H)=\Ga^J$.  Start with $J=\emptyset$.  If $p_J(H)=\Ga^J$ and $|J|<a$, then
$N=(\ker p_J|_H)^\circ$ has dimension $a-|J|>0$ and its $J$-coordinates vanish,
so $p_l(N)\neq0$ for some $l\notin J$; then $p_l(N)=\Ga$, so $p_{J\cup\{l\}}(H)$ contains $0\times\Ga$ and maps
onto $\Ga^J$, hence equals $\Ga^{J\cup\{l\}}$, and we replace $J$ by $J\cup\{l\}$.
For the final $J$ the map $p_J|_H\colon H\to\Ga^J$ is onto with finite kernel.

\emph{Step 3: one coordinate at a time.}  Fix $l\notin J$ and let
$C_l=p_{J\cup\{l\}}(H)$, a connected submodule of $\Ga^J\times\psi_l$ of dimension at
most $a$.  Its projection $\varpi\colon C_l\to\Ga^J$ is onto, so $\dim C_l=a$ and
$\ker\varpi$ is finite.  For $j\in J$ let
$D_{jl}=(\varpi^{-1}(\cA_j))^\circ\subseteq\cA_j\times\psi_l$.  Since $\varpi$ maps
$\varpi^{-1}(\cA_j)$ onto $\cA_j$ with finite kernel, $D_{jl}$ is a connected
submodule of dimension one, $\varpi(D_{jl})=\cA_j$, and its first projection has
finite kernel.  The sum $\sum_{j\in J}D_{jl}$ is a closed connected subgroup of
$C_l$, being the image of $\prod_jD_{jl}$ under addition; its image under $\varpi$
contains every axis, so it has dimension at least $a=\dim C_l$, and therefore
$C_l=\sum_{j\in J}D_{jl}$.  (If $J=\emptyset$, both sides are $0$.)

\emph{Step 4: equations.}  By Step~1 there are $b_{jl}\in A\smallsetminus\{0\}$ and
$u_{jl}\in\Hom(\psi_j,\psi_l)$ with $\psi_{l,b_{jl}}(z)=u_{jl}(w)$ on $D_{jl}$, and
$u_{jl}=0$ unless $i(j)=i(l)$, because $\phi_{i(j)}$ and $\phi_{i(l)}$ are not
isogenous otherwise.  Put $e_l=\prod_{j\in J}b_{jl}$ and
$f_{jl}=\psi_{l,e_l/b_{jl}}\circ u_{jl}$.  For $x\in H$ write
$(x_J,x_l)=\sum_j(w^{(j)},z^{(j)})$ with $(w^{(j)},z^{(j)})\in D_{jl}$; then $w^{(j)}$ is
$x_j$ placed on the $j$-th axis, and
\[
  \psi_{l,e_l}(x_l)=\sum_{j\in J}\psi_{l,e_l/b_{jl}}\bigl(\psi_{l,b_{jl}}(z^{(j)})\bigr)
  =\sum_{j\in J\cap B_{i(l)}}f_{jl}(x_j).
\]
So $H\subseteq Z:=\ker P$ for the homomorphism $P\colon G\to\prod_{l\notin J}\psi_l$,
$P(x)_l=\psi_{l,e_l}(x_l)-\sum_{j\in J\cap B_{i(l)}}f_{jl}(x_j)$.  The fibres of
$p_J|_Z$ are products of cosets of the finite groups $\psi_l[e_l]$, so
$\dim Z\le a$.  As $H$ is connected and contains $0$, $H\subseteq Z^\circ$, and
both are irreducible of dimension $a$, so $H=Z^\circ$.  The map $P$ is onto: given $y$, take $x_J=0$ and $x_l$ with
$\psi_{l,e_l}(x_l)=y_l$, which exists since $\psi_{l,e_l}$ is a nonzero scalar or a
nonconstant polynomial.

\emph{Step 5: blocks.}  The equation indexed by $l$ involves only coordinates
in $B_{i(l)}$.  With $a_i=|J\cap B_i|$, let $P_i\colon\phi_i^{n_i}\to\phi_i^{n_i-a_i}$
collect the equations with $l\in B_i\smallsetminus J$; its entries
$\phi_{i,e_l}$ and $f_{jl}$ lie in $\End(\phi_i)$.  Then $P=\prod_iP_i$,
$Z=\prod_i\ker P_i$, and $H=Z^\circ=\prod_iH_i$ with $H_i=(\ker P_i)^\circ$, a
connected submodule of $\phi_i^{n_i}$.  Since $\ker P_i$ is finite over the $a_i$
coordinates in $J\cap B_i$, $\dim H_i\le a_i$, and $\sum_i\dim H_i=a=\sum_ia_i$
forces $\dim H_i=a_i$.  Clearly $H_i=H\cap\phi_i^{n_i}$.  The map $\pi_H=P$, with
target $\prod_i\phi_i^{n_i-a_i}$ and blocks $\pi_{H,i}=P_i$, has the stated properties.
In fact the scheme kernels of $P$ and of the $P_i$ are smooth.
In the columns indexed by $l\notin J$ the differential of $P$
at zero has a diagonal minor with entries $\iota(e_l)\ne0$,
since $e_l\ne0$ and the characteristic is generic.
The same holds blockwise, so the differentials are surjective,
also for a zero target.  Apply \cite[Proposition~1.63]{Mil22}
to these surjections.  Thus the asserted identity components
are unchanged even with scheme kernels.

\emph{Step 6: fields of definition.}  Let $\phi$ be one of the $\phi_i$, of rank
$r$, with coefficients in $K$, and fix $d\ge0$.  Choose $N$ with $rN>d$.  The
group $\phi[T^N]$ has exactly $q^{rN}$ points, as $\phi_{T^N}$ has constant term
$\theta^N\neq0$, and every $u\in\End(\phi)$ maps it to itself.  An endomorphism
of $\tau$-degree at most $d$ that kills $\phi[T^N]$ is $0$, since $q^d<q^{rN}$; so
restriction to $\phi[T^N]$ is injective on the group of endomorphisms of
$\tau$-degree at most $d$, which is therefore finite.  They are the
$\Om$-points of the affine $K$-scheme in $\Aff^{d+1}$ cut out by the
coefficients of $u\phi_T-\phi_Tu$, $u=\sum_{k\le d}u_k\tau^k$; as $\Om$ is
algebraically closed, this scheme therefore
has dimension $0$, and its points have coordinates algebraic over $K$.  The
entries of $\pi_H$ are built from such endomorphisms and the $\phi_{i,e}$.  So
$\ker\pi_H$ is cut out by polynomials over $\overline K$, and since $\overline K$
is algebraically closed its irreducible components, $H$ among them, are
defined over $\overline K$.
\end{proof}

For each normalized product $G'$ and each connected submodule $H$ of $G'$ we
fix one map $\pi_H$ as in Theorem~\ref{thm:blocks}; the rest of this section
refers to this choice.

The vector $a_\bullet=(a_i)$ is the \emph{type} of $H$.  For a tuple $m_\bullet$
with $0\le a_i,m_i\le n_i$ put
\[
  R_-(a_\bullet,m_\bullet)=\sum_i\max(0,a_i-m_i),\qquad
  R_+(a_\bullet,m_\bullet)=\sum_i\min(a_i,n_i-m_i).
\]
Checking the two cases (if $a_i\le m_i$, the $i$-th term of $R_+-R_-$ is
$\min(a_i,n_i-m_i)$; if $a_i>m_i$, it is
$\min(a_i,n_i-m_i)-(a_i-m_i)=\min(m_i,n_i-a_i)$) gives
\begin{equation}
\label{eq:Rdiff}
  R_+-R_-=\sum_i\min(a_i,n_i-a_i,m_i,n_i-m_i)\le\sum_i\lfloor n_i/2\rfloor .
\end{equation}

\begin{lemma}
\label{lem:special-closure}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every irreducible component of an intersection of standard special
subvarieties of $G$ is standard special.  Hence every irreducible $Y\subseteq G$
lies in a smallest standard special subvariety $\langle Y\rangle=t+S_Y$, with
$S_Y$ a connected submodule.
\item For a homomorphism $\pi=\pi_H$ as in Theorem~\ref{thm:blocks}, images of
standard special subvarieties are standard special, irreducible components of
inverse images of standard special subvarieties are standard special, and
$\langle\pi(x)\rangle=\pi(\langle x\rangle)$ for every point $x$.
\item If $S$ and $H$ are connected submodules of types $m_\bullet$ and $a_\bullet$, then
$\dim H-\dim(H\cap S)^\circ\le R_+(a_\bullet,m_\bullet)$.
\end{enumerate}
\end{lemma}

\begin{proof}
First, let $\pi\colon G_1\to G_2$ be a surjective homomorphism between connected
submodules of products of Drinfeld modules, and let $\pi(x)=y$ be torsion.  Then
the coset $x+(\ker\pi)^\circ$ contains a torsion point: if $\phi_c(y)=0$ then
$\phi_c(x)\in\ker\pi$; some $\phi_{c'}$, $c'\neq0$, maps the finite $A$-module
$\ker\pi/(\ker\pi)^\circ$ to $0$; and $\phi_{cc'}$, with $\ker\phi_{cc'}$ finite, is surjective on
the connected group $(\ker\pi)^\circ$, so there is $z\in(\ker\pi)^\circ$ with
$\phi_{cc'}(z)=\phi_{cc'}(x)$, and $x-z$ is torsion.

(a) If $(t+H)\cap(t'+H')\neq\emptyset$, it is a coset of $H\cap H'$, whose components
are cosets of $(H\cap H')^\circ$.  The pairs $(h,h')\in H\times H'$ with $h-h'=t'-t$ form a
fibre of the surjection $H\times H'\to H+H'$, $(h,h')\mapsto h-h'$, with $\ker$ equal to the
diagonal copy of $H\cap H'$; by the first paragraph each coset of the
identity component of that subgroup in the fibre contains a torsion pair
$(h_0,h_0')$, and then $t+h_0$ is a torsion point of the corresponding component.
Intersections of finitely many specials suffice by Noetherianity.

(b) The image of $t+S$ is $\pi(t)+\pi(S)$.  Let $C$ be a component of
$\pi^{-1}(t'+S')$, so $C=x+\pi^{-1}(S')^\circ$ for any $x\in C$.  As $\pi$ is surjective
and $S'$ connected, $\pi(\pi^{-1}(S')^\circ)=S'$, so there is $\tilde s\in\pi^{-1}(S')^\circ$ with
$\pi(x-\tilde s)=t'$; by the first paragraph $(x-\tilde s)+H$ contains a torsion
point, and $H=(\ker\pi)^\circ\subseteq\pi^{-1}(S')^\circ$, so it lies in $C$.  Now
$\pi(\langle x\rangle)$ is special and
contains $\pi(x)$, so $\langle\pi(x)\rangle\subseteq\pi(\langle x\rangle)$; conversely the
component through $x$ of $\langle x\rangle\cap\pi^{-1}(\langle\pi(x)\rangle)$ is special by (a)
and contains $x$, hence equals $\langle x\rangle$, and $\pi(\langle x\rangle)\subseteq
\langle\pi(x)\rangle$.

(c) Blockwise, $\dim(H_i\cap S_i)\ge a_i+m_i-n_i$, so $\dim H-\dim(H\cap S)^\circ\le
\sum_i\bigl(a_i-\max(0,a_i+m_i-n_i)\bigr)=R_+$.
\end{proof}

For irreducible $Y\subseteq G$ put $\delta(Y)=\dim\langle Y\rangle-\dim Y$.  For a point $x$ the
\emph{special type} $m_\bullet(x)$ is the type of $S_x$, and $m(x)=\sum_im_i(x)=\delta(x)$.
An irreducible $V\subseteq X$ is \emph{optimal in $X$} if $\delta(V')>\delta(V)$ for
every irreducible $V'$ with $V\subsetneq V'\subseteq X$; a point is optimal if
$\{x\}$ is.  A sequence $(x_j)$ of points of an irreducible $W$ is \emph{generic
in $W$} if every proper closed subset of $W$ contains only finitely many $x_j$.
Every infinite set of points contains a sequence of distinct points generic in
an irreducible closed $W$: choose an infinite subset whose Zariski closure is
minimal among the closures of infinite subsets; that closure is irreducible
and has the required property.  If $x$ is optimal in $X$ and $x\in W\subseteq X$, then
$x$ is optimal in $W$.

\begin{lemma}
\label{lem:atypical-optimal}
A maximal atypical subvariety of an irreducible $X\subseteq G$ is optimal in $X$.
\end{lemma}

\begin{proof}
Let $V$ be a component of $X\cap S$ with $\dim V>\dim X+\dim S-n$, so that
$\delta(V)<n-\dim X$.  If $V\subsetneq V'\subseteq X$ with $\delta(V')\le\delta(V)$, then
$\dim V'>\dim X+\dim\langle V'\rangle-n$, so the component of $X\cap\langle V'\rangle$
containing $V'$ is atypical and strictly contains $V$, contradicting maximality.
\end{proof}

\subsection{Hypotheses}
\label{subsec:hypotheses}

For a finitely generated extension $K$ of $\Fq(\theta)$ we fix a transcendence
basis $\theta,u_1,\dots,u_s$ and the product-formula structure on
$\Fq(\theta,u_1,\dots,u_s)$ given by the prime divisors of $\mathbb P^{s+1}_{\Fq}$,
weighted by their degrees, extended to $\overline K$ as in
Section~\ref{subsec:heights}; a tuple $x$ gets the height $h(x)=h([1:x_1:\cdots:x_n])$.

We consider three hypotheses on a normalized product $G=\prod_i\phi_i^{n_i}$.
In (H2) and (H3), $G'$ denotes any product $\prod_i\phi_i^{n'_i}$ with $0\le n'_i\le
n_i$, again a normalized product, and the hypothesis is required for every
such $G'$.  The hypotheses are not proved in this paper.

\begin{description}[leftmargin=2.2em,style=nextline]
\item[(H1)] \emph{Reduction to points.}  If some irreducible subvariety of $G$
has infinitely many optimal subvarieties, then there are integers $n'_i\le n_i$
such that some irreducible subvariety of $G'=\prod_i\phi_i^{n'_i}$ has
infinitely many optimal points.
\item[(H2)] \emph{Two strict ranks.}  Let $W\subseteq G'$ be irreducible and let
$(x_j)$ be a sequence of distinct points of $W$, optimal in $W$, generic in $W$,
with constant special type $m_\bullet$.  Then, after passing to a subsequence,
there is a connected submodule $H$ of $G'$ of some type $a_\bullet$ such that the
integers
\[
  f=\dim W-\dim\overline{\pi_H(W)},\qquad r=\dim H-\dim(H\cap S_{x_j})^\circ
\]
($r$ constant along the subsequence) satisfy $R_-(a_\bullet,m_\bullet)<f<r$.
\item[(H3)] \emph{Relative finiteness.}  Let $K$ be finitely generated over
$\Fq(\theta)$, with the $\phi_i$ defined over $K$, let $W\subseteq G'$ be irreducible and
defined over $\overline K$, let $H$ be a connected submodule of $G'$ and
$Y=\overline{\pi_H(W)}$.
For every $B$, the set of $x\in W(\overline K)$ that are optimal in $W$, satisfy
$(H\cap S_x)^\circ=0$, have $\pi_H(x)$ isolated in $Y\cap\langle\pi_H(x)\rangle$, and satisfy
$h(\pi_H(x))\le B$, is finite.
\end{description}

By Lemma~\ref{lem:special-closure}(c), the integer $r$ in (H2) is at most
$R_+(a_\bullet,m_\bullet)$, so (H2) implies $R_+-R_-\ge2$.

\begin{remark*}
Let $G'=\prod_i\phi_i^{n'_i}$ with $\sum_i\lfloor n'_i/2\rfloor\le1$.  The
conclusion of (H2) can never hold for $G'$, since it would give
$2\le R_+-R_-\le\sum_i\lfloor n'_i/2\rfloor\le1$, by~\eqref{eq:Rdiff} applied
to $G'$.  So (H2) for $G'$ says exactly that no irreducible $W\subseteq G'$
contains a sequence of distinct points that are optimal in $W$, generic in
$W$ and of constant special type; equivalently, every irreducible subvariety
of $G'$ has only finitely many optimal points.  (If an irreducible
$X\subseteq G'$ had infinitely many optimal points, infinitely many of them
would have the same special type, since there are finitely many types, and
these would contain a sequence of distinct points generic in an irreducible
closed $W\subseteq X$; such points are optimal in $W$.)  The content of
Theorem~\ref{thm:nrep-cond} beyond (H1) and (H2) therefore lies in the two
profiles $\{4\}$ and $\{2,2\}$ of sizes of repeated blocks that occur in
Step~2 of its proof, where (H3) is used.
\end{remark*}

\subsection{Three lemmas}

In this subsection $(x_j)$ is a sequence of distinct points of an irreducible
$W\subseteq G$, optimal in $W$, generic in $W$, with constant special type $m_\bullet$;
$H$ is a connected submodule, $\pi=\pi_H$, $Y=\overline{\pi(W)}$, $y_j=\pi(x_j)$, and
$f$, $r$ are as in (H2).

\begin{lemma}[Isolation]
\label{lem:isolation}
If $r=f+1$, then for all but finitely many $j$ the point $y_j$ is isolated in
$Y\cap\langle y_j\rangle$.
\end{lemma}

\begin{proof}
By generic flatness there is a dense open $U\subseteq Y$ over which $W\to Y$ is flat,
with fibres of pure dimension $f$; by genericity $y_j\in U$ for almost all $j$.
Suppose an irreducible curve $C\subseteq Y\cap\langle y_j\rangle$ passes through $y_j$;
let $V$ be the closure in $W$ of any irreducible component through $x_j$
of $W\cap\pi^{-1}(C\cap U)$.  The part of that component away from the other
components is open in the inverse image and has open image in $C\cap U$ by
flatness.  Thus the component dominates $C\cap U$ and has dimension at least
$f+1$, which is also a lower bound for $\dim V$.  By
Lemma~\ref{lem:special-closure}(b), $V$ lies in a component of
$\pi^{-1}(\langle y_j\rangle)=\pi^{-1}(\pi(\langle x_j\rangle))$, a special subvariety whose
direction is $S_{x_j}+H$, of dimension $m+r$ (here $m=\sum m_i$).  The defect
of $V$ is therefore at most $m+r-(f+1)=m=\delta(x_j)$, contradicting the
optimality of $x_j$.
\end{proof}

\begin{lemma}[Removing a fixed direction]
\label{lem:remove-fixed}
Suppose a connected submodule $J\neq0$ satisfies $J\subseteq S_{x_j}$ for all $j$.  Let
$\pi_J\colon G\to G_J$ be as in Theorem~\ref{thm:blocks} and $W'=\overline{\pi_J(W)}$.
Then $\pi_J|_W$ is generically finite, and after passing to a subsequence the
points $\pi_J(x_j)$ are distinct, generic in $W'$, optimal in $W'$, of special type
$m_i-\dim J_i$.
\end{lemma}

\begin{proof}
If the generic fibre of $\pi_J|_W$ had positive dimension, every irreducible
component of every nonempty fibre would have positive dimension, and any
component through $x_j$ of $W\cap(x_j+J)$, which lies in
$\langle x_j\rangle+J=\langle x_j\rangle$, would have defect less than $\delta(x_j)$.
Hence $\pi_J|_W$ is generically finite, finite and flat over a dense open
$U\subseteq W'$.  Images of a generic sequence under a dominant map are generic,
and the finite fibres over $U$ give infinitely many distinct images.  By
Lemma~\ref{lem:special-closure}(b), $\langle\pi_J(x_j)\rangle=\pi_J(\langle x_j\rangle)$ has
direction $\pi_J(S_{x_j})$, of type $m_i-\dim J_i$ and dimension $\delta(x_j)-\dim J$.
If $V'\subseteq W'$ is irreducible, strictly contains $\pi_J(x_j)\in U$, and has
$\delta(V')\le\delta(x_j)-\dim J$, let $V$ be the closure in $W$ of any
irreducible component through $x_j$ of $W\cap\pi_J^{-1}(V'\cap U)$.
On the finite flat open, that component dominates $V'\cap U$ and has its
dimension.  Thus $V$ dominates $V'$ and has its dimension, so
$V\supsetneq\{x_j\}$, and $\langle V\rangle$ lies in
a component of $\pi_J^{-1}(\langle V'\rangle)$, of dimension $\dim\langle V'\rangle+\dim J$.  Then
$\delta(V)\le\delta(V')+\dim J\le\delta(x_j)$, contradicting optimality.
\end{proof}

\begin{lemma}
\label{lem:three-conditions}
Assume (H3).  Fix a finitely generated extension $K/\Fq(\theta)$ over
which the modules are defined and with $W$ defined over $\overline K$,
and use its height from Section~\ref{subsec:hypotheses}.  It is impossible
that $r=\dim H$, $r=f+1$ and $h(y_j)$ is bounded along a subsequence.
\end{lemma}

\begin{proof}
The fixed varieties and maps are defined over $\overline K$ by the choice
of $K$ and Theorem~\ref{thm:blocks}.  An optimal
point $x_j$ is an isolated point of $W\cap\langle x_j\rangle$, since a positive-dimensional
component through it would have smaller
defect.  The special subvariety $\langle x_j\rangle$ is defined over
$\overline K$: its translating point is torsion, hence algebraic over $K$,
and its direction is $(\ker\pi)^\circ$ for a homomorphism $\pi$ given by
matrices over the rings $\End(\phi_i)$ (Theorem~\ref{thm:blocks}), whose
elements are defined over $\overline K$.  So $x_j$, an isolated point of the
intersection of two subvarieties defined over $\overline K$, lies in
$W(\overline K)$.  The
condition $r=\dim H$ means $(H\cap S_{x_j})^\circ=0$.  By Lemma~\ref{lem:isolation},
almost all $y_j$ are isolated in $Y\cap\langle y_j\rangle$.  So infinitely many distinct
$x_j$ belong to the set of (H3) for a suitable $B$, which is finite.
\end{proof}

\subsection{The conditional theorems}

\begin{theorem}
\label{thm:curves-cond}
Let $G$ be a normalized product in generic characteristic, with a common
characteristic map, and assume (H2) and (H3).  Every irreducible curve
$X\subseteq G$ has only finitely many optimal points of special dimension at most
two.
\end{theorem}

\begin{proof}
Suppose not, and take a sequence of distinct optimal points of $X$ of special
dimension $m\le2$, generic in $X$ (a curve) and with constant type $m_\bullet$.  By
(H2) there is $H$ with $R_-<f<r\le R_+$, so $R_+-R_-\ge2$ and, by~\eqref{eq:Rdiff},
$m=\sum_im_i\ge2$; hence $m=2$.  As $\dim X=1$, $f\in\{0,1\}$, so $f=1$, $R_-=0$
(that is, $a_i\le m_i$ for all $i$), and $r\ge2$.  Since $r\le\dim H=\sum a_i\le m=2$, we
get $r=\dim H=2=f+1$.  Fix $K/\Fq(\theta)$ as in
Lemma~\ref{lem:three-conditions}, with $X$ defined over $\overline K$, and
use its height.  The algebraicity argument in that lemma gives
$x_j\in X(\overline K)$.  Moreover $f=1=\dim X$ means that $\pi_H(X)$ is a point,
so $h(y_j)$ is constant.  This contradicts Lemma~\ref{lem:three-conditions}.
\end{proof}

\begin{remark*}
For curves in the cube of the Carlitz module, Theorem~\ref{thm:curves-cond}
holds without (H2) and (H3) under the hypothesis of Brownawell and Masser.
Let $q=p$ and let $C$ be the Carlitz module over $\Om$, $C_T=\theta+\tau$;
then $C^3$ is a normalized product.  Its endomorphisms are the $C_a$,
$a\in\Fq[T]$: if $u=\sum_{i\le k}u_i\tau^i\in\End(C)$ with $u_k\neq0$, the
coefficients of $\tau^{k+1}$ in $uC_T=C_Tu$ give $u_k=u_k^p$, so
$u_k\in\Fp$, and $u-u_kC_{T^k}$ is an endomorphism of smaller degree,
because $C_{T^k}$ has leading coefficient $1$; induction on the degree
gives $u=C_a$ for some $a$.  In particular $\End(C)\cong\Fq[T]$ is
commutative and has no zero divisors.  So the forms
$\ell(x)=\ell_1(x_1)+\ell_2(x_2)+\ell_3(x_3)$ with $\ell_i\in\End(C)$ are the
forms over the ring $\Fp[C]$ of \cite[\S1]{BM22}, whose parameter is our
$\theta$ and whose ground field may be any algebraically closed field
containing $\Fp(\theta)$, such as $\Om$.  Let
$X\subseteq C^3$ be an irreducible curve on which no nonzero such form
vanishes identically.  We show that $X$ has only finitely many optimal
points.

Suppose that $\langle X\rangle=t+H$ with $H\neq C^3$, so that $\dim H<3$.
The map $\pi_H\colon C^3\to C^{3-\dim H}$ of Theorem~\ref{thm:blocks} then
has at least one row $\ell\in\End(C)^3$, which is nonzero because $\pi_H$ is
surjective.  Since $H\subseteq\ker\pi_H$, the form
$\ell$ is constant on $X\subseteq t+H$, with the torsion value $\ell(t)$; if
$c\neq0$ satisfies $C_c(\ell(t))=0$, the nonzero form $C_c\circ\ell$ vanishes
on $X$, which is excluded.  Hence $\langle X\rangle=C^3$ and $\delta(X)=2$.
The only irreducible subvariety of $X$ that strictly contains a point is $X$,
so a point $x$ of $X$ is optimal if and only if $m(x)<2$.  For such $x$
write $\langle x\rangle=t_x+S_x$.  The map
$\pi_{S_x}\colon C^3\to C^{3-m(x)}$ has at least two rows.  They are
linearly independent over $\End(C)$, since a relation
$\sum_kc_k\ell_k=0$ with $c_k\in\End(C)$ not all zero would put the image of
$\pi_{S_x}$ in the proper subgroup $\{y:\sum_kc_k(y_k)=0\}$; and they take
torsion values at $x$, since $x-t_x\in S_x\subseteq\ker\pi_{S_x}$.
Composing two of them with some $C_c$, $c\neq0$, that kills these values
gives two forms over $\End(C)$ that vanish at $x$; they are still linearly
independent, because $\End(C)$ is commutative and has no zero divisors.  By
\cite[\S1, Theorem, p.~4]{BM22} only finitely many points of $X$ satisfy two
such relations.  So $X$ has only finitely many optimal points, and in
particular only finitely many of special dimension at most two.
\end{remark*}

\begin{theorem}
\label{thm:nrep-cond}
Let $G=\prod_i\phi_i^{n_i}$ be a normalized product in generic characteristic: the
$\phi_i$ are pairwise non-isogenous Drinfeld $\Fq[T]$-modules with a common
characteristic map $T\mapsto\theta$, $\theta$ transcendental, and with $v_p(\operatorname{rank}\phi_i)$
independent of $i$; special subvarieties are the torsion translates of
connected submodules.  Assume (H1), (H2) and (H3), and $n_{\rm rep}\le4$.  Then
every irreducible subvariety of $G$ has only finitely many optimal
subvarieties, and in particular only finitely many maximal atypical
subvarieties.
\end{theorem}

\begin{proof}
\emph{Step 1: reduction to points.}  Suppose an irreducible subvariety has
infinitely many optimal subvarieties.  By (H1), for some $n'_i\le n_i$ an
irreducible subvariety of $G'=\prod_i\phi_i^{n'_i}$ has infinitely many optimal
points, and $n'_{\rm rep}\le n_{\rm rep}\le4$, because lowering a multiplicity never
raises $n_{\rm rep}$.  Choose a sequence of distinct such points, generic in an
irreducible $W$ and of constant special type.  While some connected
$J\neq0$ lies in $S_{x_j}$ for infinitely many $j$, pass to that subsequence and
apply Lemma~\ref{lem:remove-fixed}; the multiplicities, hence $n_{\rm rep}$, do not
increase, and the dimension of the ambient product drops by $\dim J$, so
this stops.  Now no connected $J\neq0$ lies
in $S_{x_j}$ for infinitely many $j$.  In particular $m_i=0$ for every block with
$n'_i=1$, since $m_i=1$ there would give $J=\phi_i$; here we use that $S_{x_j}$ is a
product of block submodules (Theorem~\ref{thm:blocks}).

\emph{Step 2: the two profiles.}  By (H2) and~\eqref{eq:Rdiff},
$2\le R_+-R_-\le\sum_i\lfloor n'_i/2\rfloor$.  With $n'_{\rm rep}\le4$ the blocks of size at
least two have sizes $\{4\}$ or $\{2,2\}$, the other possibilities giving a sum at
most $1$.  In the case $\{4\}$ the inequality forces $a_i=m_i=2$ on that block, and
in the case $\{2,2\}$ it forces $a_i=m_i=1$ on both blocks; singleton blocks
contribute $0$ to~\eqref{eq:Rdiff}.  Hence $m=2$, $R_+-R_-=2$ exactly, and the
strict inequalities $R_-<f<r\le R_+$ give $f=R_-+1$ and $r=R_+=f+1$.  Moreover
$R_+=\dim H$: on the repeated blocks $\min(a_i,n'_i-m_i)=a_i$, and on a singleton
block $m_i=0$ and $\min(a_i,1)=a_i$.  So $r=\dim H$.

\emph{Step 3: bounded projected height.}  Fix $K/\Fq(\theta)$ as in
Lemma~\ref{lem:three-conditions} for the product and $W$ after the last
quotient.  The algebraicity argument there gives $x_j\in W(\overline K)$.
Use the height from this same $K$ throughout.  Let $\pi=\pi_H$,
$Y=\overline{\pi(W)}$ and $y_j=\pi(x_j)$.  By Lemma~\ref{lem:isolation} almost all $y_j$ are isolated in
$Y\cap\langle y_j\rangle$.  The direction $\pi(S_{x_j})$ of $\langle y_j\rangle$
(Lemma~\ref{lem:special-closure}(b)) has dimension $m-\dim(H\cap S_{x_j})^\circ=2$ and
lies in the repeated part $G'_{\rm rep}=\prod_{n'_i\ge2}\phi_i^{n'_i-a_i}$ of $G'_H$,
which has dimension $4-2=2$ in both profiles; so it equals $G'_{\rm rep}$.  Let
$\rho\colon G'_H\to\prod_{n'_i=1}\phi_i^{1-a_i}$ be the projection onto the remaining
coordinates.  Then $\langle y_j\rangle=y_j+G'_{\rm rep}=\rho^{-1}(\rho(y_j))$ and $\rho(y_j)$ is
torsion.  If there are no remaining coordinates, isolation says that $Y$ is a
point.  Otherwise $y_j$ is isolated in the fibre of $\rho|_Y$ through it; since
every fibre of $\rho|_Y$ has, at each of its points, dimension at least
$\dim Y-\dim\overline{\rho(Y)}$, the map $\rho|_Y$ is generically finite.  Each
coordinate function of $G'_H$ satisfies on $Y$ a polynomial equation over the
function field of $\overline{\rho(Y)}$; on a dense open subset of $Y$, which contains
almost all $y_j$ by genericity, the leading coefficients and denominators do not
vanish, and the root bound gives $h(y_j)\le C(1+h(\rho(y_j)))$.  In detail,
after clearing denominators the equation of the $k$th coordinate reads
$\sum_{i\le e}a_{ki}(z)y_k^i=0$, where $z$ are the coordinates of the target
of $\rho$ and the $a_{ki}$ are polynomials of degree at most $D$ whose
coefficients $\alpha$ lie in $\overline K$ and do not depend on $j$.  Since all
places are non-archimedean, at every place $v$
\[
  \log\max_i|a_{ki}(z)|_v\le\log\max_\alpha|\alpha|_v+D\log^+\max_l|z_l|_v .
\]
With $z=\rho(y_j)$, the root bound and summation over $v$ give
$h(y_{j,k})\le C_k+D\,h(\rho(y_j))$ for the $k$th coordinate $y_{j,k}$ of
$y_j$, with $C_k$ independent of $j$; and $h(y_j)\le\sum_kh(y_{j,k})$.  The torsion
point $\rho(y_j)$ of a product of fixed Drinfeld modules has bounded height: after conjugating each factor by a scalar $u_i$ as in
Section~\ref{subsec:heights}, which changes heights by at most
$h(u_i)+h(u_i^{-1})$, its coordinates have canonical height $0$
(Lemma~\ref{lem:height-facts}(f)), hence height at most $H(\phi_i)$
(Lemma~\ref{lem:height-facts}(d)).  So $h(y_j)$ is bounded.

Steps 2 and 3 contradict Lemma~\ref{lem:three-conditions}.  The last assertion
follows from Lemma~\ref{lem:atypical-optimal}.
\end{proof}

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, drafting, manuscript
organization, citation checking and language editing.  The author reviewed
and approved the final manuscript and accepts full responsibility for its
contents.

\raggedright

\end{document}